\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ve}{\varepsilon}
\newcommand{\bL}{\overline L}

\newcommand{\ep}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathbf 1}

\newcommand{\cH}{\mathcal H}

\newcommand{\Bell}{\operatorname{Bell}}
\newcommand{\HS}{\mathrm{HS}}
\definecolor{sea}{HTML}{147A78}
\definecolor{clay}{HTML}{B64927}
\hypersetup{pdftitle={Sewing operators and the genus of critical percolation states},pdfauthor={Yan Ru Pei},pdfkeywords={percolation, sewing, Virasoro algebra, Riemann surfaces, topology}}
\title{\bfseries Sewing operators and the genus of \\critical percolation states}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25773159}{\nolinkurl{https://doi.org/10.5281/zenodo.25773159}}}
\date{December 2026\releaseDOI}
\begin{document}
\maketitle
\begin{abstract}
Which observations on the circles of a cut determine the cluster densities after sewing? For critical triangular site percolation, we construct real analytic operators for inserting parametrized annuli. Their derivatives realize the Virasoro modes between positive collars. We then show how to close a handle using separate disk observations that include local crossing events and wired terminals. With ordinary marks alone we obtain a genus hierarchy. For each positive genus we exhibit two fixed surfaces of that genus. For any prescribed finite cutoff, finite real combinations of ordinary tests on these surfaces can be chosen to vanish through that order against all partners of lower genus while retaining a nonzero mutual coefficient. We bound the required number of handles from below as a function of the order and give exact thresholds for a separate model of observations on finite crossing records.
\end{abstract}

\section{Cutting, testing and closing}

A cluster on a torus can leave a cylinder and enter it again.
Cutting the torus across the cylinder gives two boundary circles.
One might try to test each circle with a separate disk and then
compute the answer on the original torus. The outcome depends on
what those disk measurements are allowed to record.

For example, take a mark at each end of a long tube and ask for the
two marks to be in the same cluster. The connection can pass
through the handle that will be created upon closure. Testing
the two ends separately with this demand kept private can lose the
connection. Indeed, the example in \cite[Section~9]{Hidden} gives
convergence to zero of all the corresponding operators preserving
shared names, while closing the surface gives a positive limiting
density. We will show that a richer collection of separate disk
observations suffices. We will also quantify how many handles a
testing surface may need if it uses ordinary marked points.

\subsection{Conventions}

Use the intrinsic law of \cite[Section~1 and Appendix~A]{Surface}.
On the triangular meshes, sites are independently open with
probability $1/2$. For a partition of marked points without
singleton blocks, require that the marks be open and that the
partition into open clusters be exactly the one specified.
Divide by the plane one-arm probability $\pi_\delta(1)$ once
per mark at mesh $\delta$. In a prescribed coordinate $z$ with
flat mesh chart $w$, include a factor $|dw/dz|^{5/48}$ at that
mark. The law assigns density one to the empty test. We take the
mesh limit at fixed geometry before degeneration or variation.

We follow \cite[Sections~1--3 and 8]{Hidden}. A diagram has a
closed, possibly disconnected, Riemann surface with $k$ numbered
coordinate disks. The disks extend past the closed unit disks,
stay disjoint and avoid the marks. A rim has a positive length
offset $a_i$ and an angle $u_i$. Gluing to a second rim with
data $b_j,v_j$ at extra length $t\ge0$ and twist $\theta$
uses the identification
\[
 z_i y_j=\exp(-a_i-b_j-t+\ii(u_i+v_j+\theta)).
\]
A diagram may specify private blocks of at least two marks and
$r$ ordered shared names with at least one mark each. In the
bilinear pairing $K$, all matching rims are sewn and equal
names form single blocks. Different demands must stay distinct.
A mismatch in shared counts gives zero.

The Banach spaces $B(k,r)$ of \cite[Section~8]{Hidden} carry
these pairings and continuous partial closures. Write $S$ for
length shifts and $R$ for rotations. At orders $\rho_j$ and
spins $\ell_j$, the finite joint grades have the convention
\[
 H_j=\rho_j I+N_j,\qquad J_j=\ell_j I,\qquad
 S(t)R(\theta)=\prod_j \exp(-t_j H_j+\ii\theta_j J_j),
\]
where the $N_j$ are commuting nilpotents. The spaces of
\cite[Sections~2 and 3]{Hidden} also give a Hilbert realization.
We specify the completion for each result.

\paragraph{Can we change the parametrization?}
In Sections~\ref{sec:collar}--\ref{sec:modespace}, inserting an
annulus is a contraction on $B(k,r)$. A norm that also tests
Taylor coefficients of annuli makes the insertion real analytic
in operator norm. This gives bounds for the Virasoro modes with
positive lengths on either side. We give a compatible Hilbert
realization in which transformations with a positive buffer on
every input rim are trace class. Analyticity throughout concerns
families with room to extend the coordinates.

\paragraph{Can separate disks determine a closure?}
In Sections~\ref{sec:observe} and \ref{sec:partial} we keep the
marks as individual labels until after observing the partition.
Each disk may use local crossing conditions and wired terminals
with independently averaged radii. We reconstruct the closure at
positive extra length. The inversion acts only on the clusters
crossing the observation bands. Its cost is uniform in the number
of spectator labels. The trace is defined on each finite joint block of the physical
observation space.

\paragraph{How much genus can ordinary marks detect?}
Write $p_h$ for the fewest cyclic terminals whose partition can
require genus $h$ for a disjoint drawing. We prove
$p_h=2h+O(\sqrt h)$. Put $a(m)=((2m)^2-1)/12$.
At order $a(2p_h)$ two fixed surfaces of genus $h$ can detect
each other even if both pass undetected by every surface of
smaller genus. The finite combinations of ordinary marked diagrams
may depend on the prescribed finite order through which cancellation
is required. The one-sided example has order $a(p_h)$. Distinguishing
all ordinary coefficients through order $L$ can therefore require
at least $(\sqrt3/2-o(1))\sqrt L$ handles.
Sections~\ref{sec:genus} and \ref{sec:capacity} prove these
claims and give multiplicity bounds. Section~\ref{sec:packets}
gives matching upper estimates in a separate problem where one can
test each finite crossing record. We do not know whether ordinary
marks provide all those tests.
\section{Varying several collars in a closed surface}\label{sec:collar}

A change of parametrization at one rim can be made by inserting an
annulus. We first describe the resulting operator for a fixed annulus.
To differentiate it in norm we will need bounds for closed tests in
which arbitrarily many other annuli also vary. The main estimate,
Theorem~\ref{collar:cost}, assigns a separate cost to each variation.
The key is to keep all the dependence on a variable annulus between
two cuts in fixed exterior charts.

\subsection{Insertion at one rim}

For planar modes and their estimates on a collar see
\cite[Theorem~8.3 and (8.1)]{Gand}. For comparison with
differentiation of annulus operators in Liouville theory
see \cite[Theorems~1.1--1.2]{BGKR}. We start with the partial
closures on arbitrary surfaces in \cite[Section~8]{Hidden}.

A \emph{collar} $A$ is an unmarked sphere with two ordered end disks
in coordinates $z_1,z_2$, positive offsets $a_1,a_2$ and real angles
$u_1,u_2$. The closed unit disks have disjoint extensions.
This description includes a compact analytic annulus with analytic
boundary parametrizations extending across the rims and compatible
with the holomorphic cap orientations. Use coordinates
$y_i$ with $|y_i|=1$ on the rims and modulus increasing into the
annulus. Cap in these coordinates. For sufficiently small $a_i>0$
the disks $|y_i|\le\ep^{a_i}$ in the resulting sphere still have
disjoint extensions. Take $z_i=\ep^{-a_i}y_i$ and offsets $a_i$,
with angles zero. In a sewing at end $i$ the factor $\ep^{-a_i}$
cancels, so the parametrization at $|y_i|=1$ is the prescribed one.

On a diagram $X$ with $k\ge1$ rims, let $U_i(A)X$ sew the first
end of $A$ to rim $i$ with zero additional time and twist, retaining
the second end in position $i$. For instance, a sphere with charts
$\zeta,c/\zeta$, $c>1$, gives
\begin{equation}\label{collar:round}
 U_i(A)=S_i(a_1+a_2+\log c)\,R_i(u_1+u_2).
\end{equation}
Indeed, eliminating $\zeta$ multiplies the two sewing parameters
and divides by $c$.

\begin{proposition}\label{collar:real}
Each $U_i(A)$ is contractive on $B(k,r)$ and on the $\ell^1$ sum
over $r$. Its transpose for $K$ reverses the ends of $A$.
Successive insertions $U_i(A')U_i(A)$ insert the collar obtained by
sewing the second end of $A$ to the first of $A'$. Insertions commute
with sewings on disjoint rims up to the indicated permutations.
Inserting a collar on every rim gives a nuclear operator.
\end{proposition}

\begin{proof}
In the norm of \cite[\S8.2]{Hidden} the unmarked diagram $A$ has
weight one. Take its disjoint union with $X$, then apply partial
closure, both contractions by \cite[Theorem~8.1]{Hidden}.
Testing the result on ordinary diagrams gives the stated identities
by the sewing equations. They extend by density. The two remaining
ends in the composition lie on a sphere and retain their extensions.
For simultaneous insertion, shorten each first offset by a strictly
smaller positive length and apply the missing shifts to the input
first. Their product is nuclear by the same theorem, also on the
sum over $r$.
\end{proof}

\subsection{The coefficient estimate}

Let $A(p)$ be a real analytic family of collars at $p=0$ in finitely
many real variables. We require common room for the extended disks
locally, with analytic variation of the embeddings, offsets and
angles. Angular parameters use local lifts. An ordinary vertex can
be any fixed diagram with disjoint extended end disks and disjoint
framed mark disks clear of them.

Consider a finite closed graph of ordinary vertices and distinguished
vertices $A(p_A)$, with a separate parameter list for each occurrence,
even for copies of the same family. Allow disconnected graphs,
loops and parallel edges. An edge joins two ends with their given
positive offsets and angles and adds a fixed nonnegative time and
real twist. The marks have a prescribed exact partition without
singletons, and $F$ denotes its intrinsic density. We always take
the mesh limit at fixed real data before differentiating or taking
a radial limit.

On a set $J$ of edges we also allow errors $E_n=I-P_n$ of the
smooth windows of \cite[\S\S8.1, 8.3]{Sewing}. These windows use
the random intervals of \cite[\S\S3--4]{Products}, the contour and
Taylor operations of \cite[\S\S13.2, 13.4--13.5]{Sphere} and the
choices in \cite[\S7.1]{Disk}. With length $\tau$ and twist $\theta$,
the rule for $P_n$ is
\begin{equation}\label{collar:jet}
 \ep^{-\lambda\tau+\ii m\theta}\tau^l
 \quad\longmapsto\quad
 \ep^{\ii m\theta}(-\partial_\lambda)^l
       [\ep^{-\lambda\tau}m_n(\lambda)] .
\end{equation}
For integers $n\ge256$ the multiplier is one through
$\lfloor n/\log^2 n\rfloor-2$ on the nonnegative axis and zero
from $2n$ on. The derivative in \eqref{collar:jet} acts on the
multiplier as well as on the exponential. Put $d_j=2^{-j}$ for
integers $j\ge0$. For $e\in J$ prescribe $n_e\ge256$ and $j_e\ge0$
with \emph{extra} time at least $d_{j_e}$.

\begin{theorem}[Simultaneous coefficients]\label{collar:cost}
There are absolute positive constants $A_*$ and $A_j$,
$j\ge0$, with $A_j$ nondecreasing, and constants $C_A,R_A>0$
for each local collar family, such that
\begin{equation}\label{collar:estimate}
 \left|\left(\prod_A [p_A^{\nu_A}]\right)
       \left(\prod_{e\in J} E_{e,n_e}\right)F\right|
 \le D\prod_{e\in J} w_{j_e}(n_e)
          \prod_A C_A R_A^{-|\nu_A|},
\end{equation}
where $l_b$ is the radius of the disk in the frame of mark $b$ and
\[
 D=\prod_b (A_* l_b^{-5/48}),\qquad
 w_j(n)=A_j\exp\!\left(-\frac{n}{A_j\log n}\right).
\]
The brackets take ordinary Taylor coefficients at zero in the
indicated real coordinates. In fact the filtered scalar extends
holomorphically to a neighborhood of the product of the closed
polydisks of radii $R_A$ and there satisfies the same bound with
all $\nu_A=0$. The operations in distinct variables commute.
The constants are independent of the rest of the graph, including
its size, genera and remaining positive clearances.
\end{theorem}

Without distinguished vertices this is the estimate of
\cite[Lemma~8.2]{Hidden}. With them, analyticity of each fixed
closed density \cite[Theorem~4.1]{Hidden} still leaves the dependence
of its Taylor bounds on the closing test to be determined.
We work first with a single variable middle between two exposed
ends. We then explain how to place all the middles, including
adjacent ones, in the same exposure.

\subsection{A variable middle between two fixed disks}

Fix $0<h_i<a_i(0)$ for $i=1,2$. We leave these lengths to the
exterior. In two fixed exterior disks with coordinates $y_i$ attach
the middle $A(p)$ by
\begin{equation}\label{collar:variable}
 y_i z_i(p)=q_i(p),\qquad
 q_i(p)=\exp(-a_i(p)+h_i+\ii u_i(p)).
\end{equation}
On a smaller real box choose
\[
 \max_i\sup_p |q_i(p)|< b < r_0 < v_* < v < u < R < 1.
\]
All choices have slack. At each end cut near $|y_i|=r_0$.
Through a band extending from just below $b$ to just above $r_0$
the coordinate $y_i=q_i(p)/z_i(p)$ is a development to prescribe
on the middle. Its preimage lies strictly inside the corresponding
end disk and away from its center. In particular the two bands
are disjoint on the sphere.

For any finite list of real parameters we can therefore use one
exterior mesh with both prescribed disks, and a matching middle for
each value, by \cite[Lemma~2.1]{Surface}. The two developments are
separate. Their planar images may overlap, and each matches its
own exterior grid in scale and phase. Cut along simple lattice
circuits in the overlaps, sampling each identified site only once.
Different sheets of a development retain their own sites.
The adaptive exploration of \cite[Lemma~7.2]{Sewing} starts at
radius $R$, stops first at $u$ and, in reducing small gaps, keeps
$|y_i|\le v_*$ free. It uses the continued grid inside a cut only
for the geometry of a disk. Thus all its queries, including those
in components left behind, can be made once for the whole list.

Each remaining rim bounds a simply connected domain $\Omega_i$
after filling towards the center in $y_i$. Call this domain the cap.
Use $w_i=f_i(y_i)$ onto the unit disk, normalized at zero with
positive derivative. Keep the cyclic switches in the $w_i$ circle,
the colors of the runs between them and their labels. A constant
color is recorded even with no switches. Each open run gives one
terminal wired to all incident open faces. For the mesh comparison
move each switch to the midpoint of the following edge. Its single
free face already sees both colors, so contacts are unchanged and
the angular displacement is uniformly $o(1)$ by
\cite[proof of Lemma~7.2]{Sewing}.
Given the exposure, the law still to be computed is the
partition of the open terminals through the free annulus. Its
continuum version uses the round cylinder of period $2\pi$ and
height $M$ for the annulus with the indicated caps and middle.
We use increasing angles, so $w_1=\ep^{\ii x}$ at the lower rim
and $w_2=\ep^{-\ii x}$ at the upper rim. This reverses the second
list, carrying all colors and labels along. The two maps to cylinder
angles are denoted by $G^-,G^+$, with a common rotation free.

\begin{lemma}\label{collar:middle}
At fixed count cutoff and positive lower bound on gaps in the
cap angles, the conditional partition law converges in total
variation to the corresponding round law, uniformly over retained
records and a fixed finite list of real parameters. The limits
are mesh first and chart error second.

For each fixed record with $N_0$ switches in all, the round
probability of any specified terminal partition admits a holomorphic
continuation in the complexified parameters $p$ near zero.
For every $\eta>0$ a common neighborhood can be chosen with bound
\begin{equation}\label{collar:small}
 C_\eta \exp(\eta N_0^2).
\end{equation}
Here the neighborhood and constant are independent of the record,
the number of switches and their gaps.
\end{lemma}

\begin{proof}
\emph{Protection and compactness.}
We will also need the geometry after short independent radial
evolutions in the caps. Fix $r_0<v'<v_*$ and
$v'/v_*<s_0<s_1<1$. By Schwarz's lemma $|y_i|\le v'$ starts
inside $|w_i|\le s_0$. For any convex combination of the radial
velocities in \cite[\S6.2]{Sewing},
\[
 |\dot w|\le |w|(1+|w|)/(1-|w|).
\]
Choose $0<S\le1$ with
$s_0\exp(S(1+s_1)/(1-s_1))<s_1$. This protects the disk of radius
$v'$ through time $S$, including all changes of the active list and
earlier stops. In particular we can fix slightly enlarged overlaps
on both sides of the cuts.

The normalized inverse maps of the resulting caps have compact
closure for locally uniform convergence on the unit disk. They
are bounded, and the radius $v'$ gives a positive lower bound on
the derivative at zero, so each limit is univalent. On
$|y_i|\le b'<v'$ the direct maps have modulus at most $b'/v'$.
Consequently the inverse identities pass to the limit on protected
overlaps. Both directions there have uniform smooth bounds on
smaller bands and derivatives bounded away from zero.

At $p=0$ identify the abstract closed annuli along a convergent
subsequence using the $w_i$ charts through the rims and the middle
charts in the rest. On the protected overlaps the two identifications
differ by maps tending smoothly to the identity. Interpolating with
a cutoff inside each overlap gives smoothly converging complex
structures on a fixed annulus. As in the proof of
\cite[Lemma~7.3]{Sewing}, solve for a harmonic function $U$ of
boundary values $0,1$. If $E$ is its Dirichlet energy, the height
is $M=2\pi/E$, since $MU$ has conjugate of period of magnitude
$2\pi$. Elliptic boundary estimates give smooth convergence of the
solutions, with positive finite limiting energy. The round maps
converge after fixing one phase. Their boundary speeds are positive
by the Hopf lemma. Reflection in the $w_i$ collars gives convergence
on smaller strips. Compactness thus gives a compact interval of
positive heights, a common strip for the two lifts with bounded
periodic displacements, positive lower bounds on their real
derivatives and common inverse collars. The middle and the chosen
compact overlaps stay a positive distance from the cylinder rims.

\emph{Comparison with the mesh.}
The same convergence argument applies for a fixed real $p$ and at
each fixed chart accuracy. Here we use the actual middle at that
accuracy. We spell out why the proof of
\cite[Proposition~3.1, \S\S3.2--3.3]{Sewing} applies to this
attachment. The comparison at one rim is made in a disk temporarily
filled with closed faces across an interior cut. The faces just
outside that cut are kept as named contacts. Their relation to
each other and to the rim terminals suffices for any subsequent
attachment, by splitting paths at the cut. They are in a compact
subdisk in the $w_i$ chart by the protection above. Thus the
inset construction of \cite[Lemma~3.2]{Sewing} applies separately
at both ends. The common collar and inverse bounds allow the insets
and their truncated crossing tests to be placed in the same round
coordinates for both presentations of the limiting annulus.

The remaining comparison of interior crossings there uses only
regular compact patches of the intervening surface and the
exceptional-point condition of \cite[\S3.1]{Sewing}. At this
accuracy there are finitely many possible cone points off the
regular collars. Around each, closed circuits in arbitrarily many
disjoint separated bands exclude paths entering a smaller
neighborhood with arbitrarily small error, by the mesh criterion
of \cite[Appendix~A]{Surface}. Make this exclusion first. On the
regular patches the common joint crossing comparison of
\cite[Lemma~A.5]{Surface} applies, with the insets just described.
This gives the round law for the actual middle. The overlaps
converge smoothly as chart error decreases, so the Dirichlet
argument now gives the prescribed round data.

Indeed any persistent error at fixed count and gap cutoffs would
give, at successive accuracies, limiting caps witnessing the error
after the mesh limit. Pass again to a convergent subsequence of
these caps and lists. Actual and prescribed data have the same
limit, and the switches stay distinct. Continuity in
\cite[Proposition~3.1]{Sewing} contradicts the error. The finite
partition sets at bounded counts give uniformity in total variation,
and the parameter list is finite. This argument does not require
convergence of the physical rim curves or a common bound on the
number of cones as the charts improve.

\emph{Analytic chart bounds.}
We claim that the terminal heights and maps for fixed evolved
caps extend holomorphically on a common complex neighborhood.
First identify the middle fibers with the central sphere, using
the prescribed end coordinates alone throughout slightly enlarged
end disks. One may use the construction in the proof of
\cite[Lemma~4.3]{Hidden}. In a finite atlas take a smooth partition
of unity on the central sphere and, at a central point $x$, set
the weighted sum of the coordinate differences from $x$ to its
image equal to zero, each difference pulled back by the inverse
central derivative at $x$. The derivative in the image variable
at the central identification is the identity. The local solutions
agree by uniqueness and depend real analytically on the parameters
in any required fixed smooth norm, by the implicit function theorem
in the charts and compactness. Using just the end chart there
identifies equal end coordinates. The maps are diffeomorphisms
for small real parameters by $C^1$ closeness and degree one.

Keep $w_i$ unchanged on the caps away from the overlaps.
In the fixed middle coordinate $z=z_i(0)$ the identification
coming from fixed $y_i$ has target coordinate $q_i(p)z/q_i(0)$.
Interpolate by using
\[
 z\left[1+\chi_i(z)\big(q_i(p)/q_i(0)-1\big)\right]
\]
in the moving end chart, with $\chi_i$ fixed, one towards the cap
and zero towards the middle. This places the cutoff in the fixed
coordinate. Only holomorphic end maps on protected subannuli are
evaluated at moving points. The smooth bounds above, using for
instance eight derivatives with slack, now give a Beltrami
coefficient $\mu$ on the central round cylinder which is zero
in fixed neighborhoods of both rims and analytic in $p$ in $H^5$.
Its norm is $O(|p|)$ on a common complexification. In particular
the pullback involves division only by derivatives bounded away
from zero at the center.

Double by reflection across the rims of the cylinder with
coordinate $Y$ and height $M$ at $p=0$. Reflect the coefficients
for real parameters and continue these real analytic data, so the
reflected coefficients too are holomorphic in the complexified
variables. As in \cite[proof of Lemma~6.3]{Sewing}, seek a new
coordinate $T(Y)=Y+\lambda\Im Y+v(Y)$ by solving
\begin{equation}\label{collar:torus}
 \bar\partial(\lambda\Im Y+v)
   =\mu\big(1+\partial(\lambda\Im Y+v)\big)
\end{equation}
with $v$ periodic of mean zero for periods $2\pi,2\ii M$.
The inverse of the left side from $H^5$ to $\C\times H^6$ is
uniformly bounded. The mean fixes $\lambda$ since
$\bar\partial\Im Y=\ii/2$. The other Fourier symbols have moduli
$\tfrac12(m^2+\pi^2 n^2/M^2)^{1/2}$ at frequency $(m,n)$, and
$M$ stays in the compact interval above. Sobolev multiplication
and the Neumann series give a unique small analytic solution.
For real parameters conjugate reflection gives
$\lambda=-\bar\lambda$ and $v(\bar Y)=\overline{v(Y)}$.
The map is then a diffeomorphism onto the new cylinder by
closeness to the identity and the period normalization. The
continued height is
\begin{equation}\label{collar:height}
 M(p)=M(1-\ii\lambda),
\end{equation}
equal to $M(1+\Im\lambda)$ for real $p$.

On fixed rim strips the correction in $T$ is holomorphic in $Y$
even for complex parameters, since $\mu$ vanishes there. Compose
$T$ with $G^-(x)$ below and $G^+(x)+\ii M$ above, subtracting
$\ii M(p)$ above. Sobolev embedding and the strip margins give
holomorphic variation of both new angular lifts in the uniform
norm on a common narrower strip. By decreasing the parameter
neighborhood they stay uniformly close to the original compact
family. This supplies the chart bounds also for all histories of
the short radial evolutions.

\emph{The clock identity.}
We check that replacing the middle leaves the independent-clock
argument of \cite[Lemma~6.3]{Sewing} valid. In each cap, independently,
with $k'$ current switches at angles $\alpha_j$, evolve
\[
 \begin{aligned}
 \dd\alpha_j&=\sqrt{6/k'}\,\dd B_j+
   \frac{1}{k'}\sum_{l\ne j}\cot\frac{\alpha_j-\alpha_l}{2}\,\dd s,
 \\
 V_{\rm d}(z)&=\frac{1}{k'}\sum_l\cot\frac{z-\alpha_l}{2}.
 \end{aligned}
\]
Here the $B_j$ are independent Brownian motions and $V_{\rm d}$
is the velocity of the disk log coordinate. At collision delete
the adjacent pair and restart. A vanishing open run is restored
as isolated in the test, and a vanishing closed run joins its
open neighbors. These rules apply before exterior joins. On
exhaustion keep the surviving color and freeze this disk.
The dynamics and the reductions of a fixed partition test are
independent of $p$.

For clarity fix real $p$ and use $M,Y$ now for the current
height and cylinder coordinate between collisions. Write
$\mathcal G(z)$ for the map from the appropriate log cap chart,
including the upper height translation, and put
$Y_j=\mathcal G(\alpha_j)$ and
$\omega_j=\mathcal G'(\alpha_j)^2/k'$, using the count on its rim.
The cylinder field in \cite[\S6.2]{Sewing} is
\[
 \begin{aligned}
 P_M(z)&=\cot(z/2)+4\sum_{l\ge1}\frac{\sin(lz)}{\ep^{2lM}-1},\\
 V(Y)&=\sum_j\omega_j P_M(Y-Y_j)
                 -\ii\sum_{j\ {\rm upper}}\omega_j .
 \end{aligned}
\]
For an increment $\Delta s$ take the trial coordinate
$Y+\Delta s\,V(Y)$ on the unchanged core, using its current
uniformization. On a new cap chart take
\[
 \mathcal G(z)+\Delta s\,
 \big(V(\mathcal G(z))-\mathcal G'(z)V_{\rm d}(z)\big).
\]
The poles at each driver cancel, both residues being
$2\mathcal G'(\alpha_j)/k'$. The imaginary velocity is zero
on the lower rim and $-\sum_j\omega_j$ on the upper one by the
values of $P_M$ on the opposite rim. On protected overlaps the
disk coordinate changes by $\Delta s\,V_{\rm d}+o(\Delta s)$
in every fixed smooth norm by the radial equation on a larger
overlap. The trial coordinates thus agree to $o(\Delta s)$ there.
Interpolation in these overlaps gives a degree-one local
diffeomorphism onto the trial cylinder. Its interior error in
complex structure is $o(\Delta s)$ in $H^5$, so
\eqref{collar:torus} corrects the maps through two derivatives
and the height by $o(\Delta s)$. Hence, up to common rotation,
\[
 \dot M=-\sum_j\omega_j,\qquad
 \dot{\mathcal G}=V\circ\mathcal G-\mathcal G' V_{\rm d}.
\]
The transition geometry inside the fixed core entered only
through $Y$.

At $\alpha_j$ the finite parts of the two self terms sum to
$-3\mathcal G''(\alpha_j)/k'$, canceling the It\^o correction.
Indeed $P_M(z)=2/z+O(z)$ gives $-\mathcal G''(\alpha_j)/k'$
in the first term and the product with $V_{\rm d}$ contributes
the other $-2\mathcal G''(\alpha_j)/k'$. The chart has finite
variation on stopped intervals of distinct switches, and the
angular quadratic variation rates are $6\omega_j$ with zero
cross terms.
The other disk cotangents cancel the drift in $\alpha_j$.
Thus the drift of a round partition expectation is the sum,
with weights $\omega_j$, of the individual switch equations of
\cite[Proposition~4.1]{Sewing}, hence zero. A common rotation
does not affect it. Stop first away from collisions. By
\cite[Lemma~6.2]{Sewing} the deletions are isolated and their
times atomless, so independence excludes simultaneous deletions.
The charts vary continuously through deletion by the overlap
argument. Bounded convergence and the isolated collision rule
\cite[Proposition~4.4]{Sewing} allow each restart, at most
$N_0/2$ in all. For the original test probability $f(p)$ we get
\begin{equation}\label{collar:clock}
 f(p)=\mathbb E\,F_{J_S}\big(M_S(p),G_S(p)\alpha(S)\big),
\end{equation}
where $F_{J_S}$ is the round expectation of the reduced test.
The cap histories before this final evaluation have a law
independent of $p$.

\emph{Integration and the quadratic cost.}
Let $N$ be the total surviving count, and use the angular weights
of \cite[\S5]{Sewing} on the product of the two ordered chambers,
\[
 W=\sum_{j<l\ {\rm on\ the\ same\ rim}}
     \log|\ep^{\ii\alpha_j}-\ep^{\ii\alpha_l}|,\qquad
 h=\ep^{-W/3},\qquad \dd\nu=\ep^{4W/3}\dd^N\alpha .
\]
An exhausted disk contributes unit mass. For each history of
deletion slots the angular marginal has form $h g\,\dd\nu$,
with $\sum\|g\|_2\le C\exp(CN_0^2/S)$ by
\cite[Lemma~6.2 and \S6.3]{Sewing}. This includes the possible
interleavings, at cost at most $2^{N_0/2}$ absorbed in the bound.

For the compact family of terminal charts above,
\cite[Proposition~5.1]{Sewing} gives holomorphic continuation of
$h(\alpha)F_{J_S}(z,G\alpha)$ along our parameter maps, with
simultaneous agreement at real evaluations off one $\nu$-null set.
On a fixed patch in $(z,G)$ the pointwise supremum has a majorant
$B(\alpha)$ with $\|B\|_2\le C\exp(CN^2)$. At $N=0$ use
\cite[Lemma~4.5]{Sewing}, which for two open rims uses the free
crossing formula of Sun, Xu and Zhuang \cite[Theorem~1.1]{SXZ}.
Cover the compact data by finitely many smaller patches and for
each sample choose the first containing its data at zero. This
is measurable by evaluations on a countable dense set in a
narrower strip. Our common analytic bounds keep the data in the
corresponding larger patch on one parameter polydisk.

The charts can be correlated with $\alpha$. On the part of a
history assigned to one patch its angular measure is dominated
by $h g\,\dd\nu$. Dividing the continued function by $h$ in
\eqref{collar:clock}, we therefore pay at most
$\int B g\,\dd\nu\le\|B\|_2\|g\|_2$. The common null set is
harmless under this restriction. Summation and Cauchy's formula
under the integral give holomorphy and a bound $C\exp(CN_0^2)$.

Finally $|f|\le1$ on the real slice \emph{after} this averaging.
Restrict through a real center $x$ to $x+\zeta e$ with any real
unit vector $e$, on a disk of fixed radius inside the neighborhood.
In each half-disk $\log|f|$ is at most $(\log C+CN_0^2)$ times
the harmonic measure of the semicircle. This measure tends to zero
at the center of the diameter. Taking $x=\Re p$ and $e$ along
$\Im p$ proves \eqref{collar:small} on a smaller polydisk.
\end{proof}

\subsection{Separating the annuli and summing the records}

\begin{proof}[Proof of Theorem~\ref{collar:cost}]
\emph{One sphere at each incidence.}
At each end $i$ of a distinguished vertex insert an ordinary
unmarked sphere with charts $\zeta,c/\zeta$ and $\log c=h_i/2$.
Join its first disk to the distinguished end by
$\zeta z_i(p)=q_i(p)$ of \eqref{collar:variable}. The positive
length $a_i(p)-h_i$ can be split between these two ends, giving
the sphere a small fixed positive share. On the old edge use
the sphere's second disk with offset $h_i/2$ and angle zero in
place of the distinguished end. Keep the extra time and twist
on that edge. Eliminating this sphere restores the original
factor since
\[
 q_i(p)\,\ep^{-h_i/2}/c=\exp(-a_i(p)+\ii u_i(p)).
\]
Use distinct spheres for both incidences even when the same edge
returns to the same distinguished vertex.

The replacement also preserves a filter on the old edge. Indeed
translation by $s$ in \eqref{collar:jet} expands $(\tau+s)^l$
with exactly the terms in the product rule for
$(-\partial_\lambda)^l$ on
$\ep^{-\lambda s}\ep^{-\lambda\tau}m_n(\lambda)$.
Twists add their phases. The identity holds at every real
parameter and with filters in the other variables by
\cite[\S\S8.2--8.4]{Sewing}. Absorb all remaining ordinary edges
outside $J$ into the exterior. This preserves the real functions
of the remaining variables, hence also their window operations.
We now have distinct fixed exterior disks for each of the two
ends of every annulus to be sampled. Such an annulus either has
a variable middle or is an ordinary edge in $J$. In the latter
case its physical length $\tau_e$ is still at least $d_{j_e}$.
All mark disks are intact.

\emph{Exposure.}
For each ordinary edge take a compact range or a late range of
depths as in \cite[\S7.2]{Sewing}, using its own $d_{j_e}$.
On a compact range put one buffered band at each end. On a late
range put $m_e$ disjoint bands of fixed radius ratio at each end,
choosing the onset of that range last. Use one buffered band
between $u$ and $R$ at each end of a variable middle.
For a finite list of real tuples use the matching developments
above and those of \cite[\S7.2]{Sewing} on one exterior.
Expose first the exterior through the neighboring layer of
each free disk. Require an open arm from each mark to a fixed
fraction of its mark radius. This is necessary since every
mark must reach another. These tests use disjoint boxes. The
one-arm ratio \cite[Lemma~A.4]{Surface}, including the frame
normalization of \cite[Theorem~A.1]{Surface}, bounds the mass
of the resulting positive measure by $D$ in the limiting
estimates, as in \cite[Lemma~8.2]{Hidden}. For no marks its
initial mass is one. This also proves the estimate when no
annuli remain.

Index the remaining annuli by $a$. Let $N_a^0$ be the total
count at the two ends of $a$ after the first peeling and before
any small-gap restarts. For $N_a^0\ge k_a>0$ one end has at
least $k_a/2$ switches. The disjoint trees of
\cite[Lemma~7.2]{Sewing} force at least $k_a/4$ disjoint open
crossings of every designated band at that end. Conditional
on the initial exterior, these necessary events use disjoint
fresh sites across annuli for each choice of ends. Sum over
the two choices at each positive threshold. This gives the
joint tail before any reductions or discards. Now perform
the restarts and restrict to the retained histories.
The resulting measure $\mu$ and final counts $N_a$ satisfy
\begin{equation}\label{collar:tail}
 \mu\{N_a\ge k_a\ \text{for all }a\}
       \le D\prod_a \big(C_a'\ep^{-\gamma_a k_a^2}\big).
\end{equation}
Indeed $N_a\le N_a^0$ and discards decrease mass. We allow
$k_a=0$. For compact ordinary edges $\gamma_a>0$ depends only
on $j_e$, for a variable middle only on its band choices, and
on a late edge $\gamma_a=\beta m_e$ with $\beta>0$ independent
of $m_e$. For bounded counts these estimates need only be
imposed through finitely many thresholds on sufficiently fine
meshes, as in \cite[\S7.2]{Sewing}.

Keep the entire exposed open relation $P_\omega$ on marks and
open runs, including joins through components no longer on a
rim. A wholly open rim gives one terminal and a closed one none.
Given the adaptive transcript $\omega$, the unqueried sites
still have their independent fair law. Distinct remaining annuli
are disjoint with no adjacency. Write $p_{a,\omega}(\pi_a)$
for their ideal round probabilities of terminal partitions.
If $I$ is the mark set and $\Pi$ its required partition, use
the approximant
\begin{equation}\label{collar:mixture}
 \int\sum_{(\pi_a)}
 \id\!\left\{\left.(P_\omega\vee\bigvee_a\pi_a)\right|_I=\Pi\right\}
 \prod_a p_{a,\omega}(\pi_a)\,\dd\mu(\omega).
\end{equation}
Here the join takes equivalence closure after extending each
relation by singleton classes at missing labels. This is the
test of \cite[\S7.2]{Sewing}. Splitting an open path at each
entry and exit gives a chain of joins, and conversely witnesses
for such a chain concatenate through connected runs. A path
revisiting an annulus uses the same partition each time. Thus
all the exterior constraints, including required separations,
cost a single indicator of modulus at most one.

\emph{Summation.}
For $N$ switches there are at most $\Bell(N/2+2)$ terminal
partitions, bounded by $C_\eta\exp(\eta N^2)$ for every $\eta>0$.
For each compact or varying annulus choose $2\eta<\gamma_a$.
Lemma~\ref{collar:middle} and \cite[Proposition~6.1(i)]{Sewing}
give another $C_\eta\exp(\eta N^2)$ per partition after narrowing
the corresponding neighborhood. On a late edge use
\cite[Proposition~6.1(ii)]{Sewing}, with $Y=\Im\tau_e$, to get
\[
 C_{m_e}\exp(C_*N^2)(2+|Y|)^{N/2+1}.
\]
Here $C_*$ is fixed before choosing $m_e$. Take
$\beta m_e>C_*+\eta+1$ on that edge. Bound the mass at each
tuple of exact counts by \eqref{collar:tail}. Each compact or
varying factor gives a convergent Gaussian sum, and the late
sum apart from its constant is bounded by
\[
 \sum_{N\ge0}\ep^{-N^2+(N/2+1)\log(2+|Y|)}
 \le C\exp\!\big(C\log^2(2+|Y|)\big).
\]
All constants here are per annulus.

Fix $0<b_0<1$. Set $z_e=\tau_e-d_{j_e}$. As in
\cite[Proposition~7.1]{Sewing}, use for each $e\in J$, $j=j_e$,
the domains
\[
 \begin{aligned}
 z_e&\in\{z:\operatorname{dist}(z,[0,\infty))<\ve_j\}
       \cup\{z:\Re z>U_j+V_j|\Im z|^{b_0}\},\\
 |\Im\theta_e|&<\sigma_j.
 \end{aligned}
\]
The second region lies in the late domain by choosing $U_j,V_j$
large enough to dominate its logarithmic threshold. A thin
neighborhood of a compact real interval from zero to beyond
$U_j+2$ covers the remaining part of the ray with overlap.
With these domains and fixed small polydisks at all variable
middles, the resulting estimate for the continued density is
\begin{equation}\label{collar:product}
 |F|\le D\prod_A C_A
 \prod_{e\in J}\Big[C_{j_e}
     \exp\!\big(C_{j_e}\log^2(2+|\Im z_e|)\big)\Big].
\end{equation}

To justify passage from \eqref{collar:mixture} to this assertion,
fix an assignment of compact and late ranges. Take growing finite
initial lists of a dense sequence of real tuples. At each step
bound the first counts using \eqref{collar:tail} before discards,
then choose the minimum gap small by \cite[Lemma~7.2]{Sewing}.
The discarded mass can thus be made arbitrarily small in mesh
limsup. With these cutoffs fixed, Lemma~\ref{collar:middle} and
\cite[Lemma~7.3]{Sewing} bound the replacement error on the list
by the sum of the variation errors integrated against the retained
measure. Take the mesh limit at fixed chart accuracy, then improve
the charts, using \cite[Lemma~2.1 and Theorem~A.1]{Surface} for
the physical density. A diagonal choice gives finite approximants
converging on the dense list. All cutoffs and mesh tolerances
may depend on the graph.

The bound just proved for the approximants gives normality on
each product. Any limit agrees with the density on the real
product by continuity \cite[Theorem~4.1]{Hidden}. Uniqueness
from a real box follows by applying the identity theorem in
each variable. The overlaps are connected, since shrinking
imaginary parts to zero preserves both depth regions and their
real intersection is an interval. Hence the limits glue, also
in the twist lifts. This proves \eqref{collar:product} without
summing over assignments of ranges.

\emph{Filters and coefficients.}
Apply \cite[Lemma~8.1 and \S8.2]{Sewing} in one translated
depth at a time. The other factors of \eqref{collar:product}
supply a constant majorant on that slice. For sufficiently
large $n$ depending on $j$, the error operation replaces its
own factor by $C_j'\exp(-c_j n/\log n)$ on the real ray and
preserves all other domains. The extension to the finitely many
remaining $n\ge256$ is exactly the slice argument in
\cite[proof of Lemma~8.2]{Hidden}. In detail the Taylor circle
$|\zeta|=1/2$ uses
\[
 s=t+v_n+v_n^{-1}\log(1-(1-1/\log n)\zeta),
 \qquad v_n=\sqrt{\log\log n},\qquad t\ge0.
\]
Here $\Re s\ge-1$ and $|\Im s|\le1$. For contour orders
$q=n,\lfloor n/\log^2 n\rfloor$ the first contour bound of
\cite[proof of Lemma~8.1]{Sewing} suffices on bounded intervals.
At large $h=\Re s$ the second bounds the difference from the
slice function by a constant times
$\ep^{2h}(C_1\ep^{-h})^q$ times the other factors. Both orders
exceed two and the slice function itself is bounded there
relative to these factors. Cauchy's formula therefore bounds
the finite Taylor operation uniformly in $t$ at each fixed $j,n$.
Enlarge $A_j$ and take successive maxima to give $w_j(n)$.

The contour integrals are locally dominated with the other
parameters present. At real collar parameters their identification
with \eqref{collar:jet} follows from \cite[\S\S8.3--8.4]{Sewing}
and \cite[\S8.1]{Hidden}. Thus any real sewing identity for
these filtered functions persists by uniqueness. Taking Cauchy
coefficients on strictly smaller polydisks of radii $R_A$
gives \eqref{collar:estimate}, in either order with the filters.
\end{proof}

The choices $C_A,R_A$ can be made common for families with the
same central collar, parameter dimension, overlap margins and
uniform analytic bounds in the smooth norms used above on a
common complexification. Indeed one first fixes the bands, clock
time and compact central cylinder data, then uses the common
smallness in \eqref{collar:torus} to choose the angular patches
and parameter radius. The count and partition sums then have
the same bounds. Section~\ref{sec:analytic} uses these choices
to put the Taylor series in a norm on states.
\section{Analytic collar operators and Laurent flows}\label{sec:analytic}

A bound for the variation of each closed surface gives scalar
derivatives. To differentiate a collar as a state we need a norm in
which those derivatives exist before choosing the opposite surface.
We use the simultaneous estimate of Section~\ref{sec:collar} to put
the Taylor coefficients themselves in a generating set. The main
issue is then to recover density of the original diagrams.

\begin{theorem}[Analytic collar insertions]\label{analytic:operators}
For the intrinsic critical triangular site densities with the exact
partition convention, there are complex Banach spaces $B^a(k,r)$
densely spanned by ordinary diagrams with positive offsets. The
pairing $K$ is nondegenerate, symmetric bilinear and of norm at most
one. The products with prescribed name matchings, shifts and partial
closures are contractions, with the geometric sewing identities.
Here $B^a(0,0)=\C$ and $B^a(0,r)=0$ for $r>0$.

For $k\ge1$ these spaces have the joint blocks, nilpotents and
coefficient pairings of \cite[Theorems~2.1 and~3.1]{Hidden}. The
blocks span densely and their projections separate. The shifts are
strongly continuous up to zero time. On a rim with extra time
$t\ge d>0$, the operator norm error for the smooth window $m_n$ in
a shift or closure is at most $C_d\exp(-c_dn/\log n)$, uniformly
in twist. With all times positive the simultaneous shift is nuclear,
and independent windows converge to it in nuclear norm, uniformly
when all times are at least $d$.

Let $A(p)$ be a local real analytic family of parametrized collars
as in Section~\ref{sec:collar}, with common slack and positive
offsets on both legs. Then $A(p)$ is real analytic in $B^a(2,0)$.
Insertion $U_i(A(p))$ is real analytic in operator norm even when
every other rim stays fixed. Simultaneous insertions on all rims
are real analytic in nuclear norm. The assertions for shifts, blocks
and insertions also hold on
\[
 \mathcal B^a_k=\bigoplus_{r\ge0}^{\ell^1}B^a(k,r).
\]
\end{theorem}

The proof adapts the closing tests and recovery of projections in
\cite[\S8]{Hidden}. The additional generators affect both steps.
In particular, ordinary tests will become separating only after
we have used the norm expansion of the collar.

\subsection{The generators and the closing tests}

Allow finite graphs of the preceding section with $k$ ordered free
rims. Prescribe the $r$ ordered shared names and the private blocks
on the entire graph. Each incidence has a positive offset. A free
rim may have an additional nonnegative time and an additional twist,
so translating it leaves any prescribed family unchanged.
At selected two-ended spheres use a coefficient $[p_A^{\nu_A}]A(p_A)$
with an independent parameter list at each occurrence. On selected
internal edges use the error $E_n=I-P_n$ of the smooth window, with
$n\ge256$ and extra time at least $d_j=2^{-j}$, $j\ge0$.
These instructions are interpreted upon closing the graph.

For such a generator $G$ take weight
\begin{equation}\label{analytic:weight}
 W(G)=D(G)\prod_e w_{j_e}(n_e)
            \prod_A C_A R_A^{-|\nu_A|}.
\end{equation}
Here $D$ is the product of the mark costs, $w_j(n)=
A_j\exp(-n/(A_j\log n))$, and the products are over the indicated
edges and coefficient occurrences. Use the constants of
Section~\ref{sec:collar}. Record with each occurrence its local
choices of margins, polydisk and bound. We allow all choices from
that construction, so a collection of families with common controls
can use the corresponding common $C_A,R_A$.

Pair two generators by closing corresponding rims, matching their
shared names in order, and carrying out all coefficient and error
operations. Different counts of names give zero. Every required
block in the closed test has at least two marks. The simultaneous
estimate gives
\[
 |K(G,G')|\le W(G)W(G').
\]
Take the free weighted $\ell^1$ space and divide by the closed
subspace pairing to zero against every generator. This defines
$B^a(k,r)$. Continuity and symmetry give the claimed bilinear
bound and separation by generator tests. Two choices for the same
coefficient or the same edge operation agree in the quotient,
since they give equal values on every test. At $k=0$ disjoint
closed pieces are independent, and a name required to connect
across the pair is impossible. This gives the two assertions at
$k=0$, using the empty diagram of weight and value one.

\paragraph{Products and real closures.}
The weights multiply under a disjoint union $X\boxtimes Y$ with a
partial matching of shared names. A matched pair may remain shared
as one name or become private. To test the union against $Z$, take
$Y$ and $Z$ together with their mutual rims sewn, and expose to $X$
exactly the blocks meeting $X$ and this test. A block meeting all
three occurs once in the test. Any newly private block there has
a mark in each of $Y$ and $Z$. The final partition is unchanged
and each coefficient operation stays on a single vertex. This
proves descent through the radical in the first argument, and the
same retesting works in the second. The quotient norm gives the
bilinear contraction. Permutations transpose to their inverses.
Translations $S_i(t,\theta)=S_i(t)R_i(\theta)$ preserve weights and
transpose to the identical translations because times and twists
add.

A real partial closure $C_{ij}(t,\theta)$ adds an edge with extra
time $t\ge0$ and twist $\theta$ at no cost. For $t>0$ its transpose
adds a sphere with charts $\zeta,c/\zeta$, $0<\log c<t$, to the
opposite test. Give it two positive offsets of sum $t-\log c$ and
angles of sum $\theta$. Eliminating the sphere adds $\log c$ to
the two lengths and realizes the required closure. This identity
persists with errors on other edges and with all the coefficient
operations by Section~\ref{sec:collar}.

At $t=0$ the original two offsets still give positive clearance.
For fixed generators and real family parameters, keep a positive
share of the physical length of this edge in the variable to
which we add $t$. The internal filters leave this variable
continuous at $t=0$ by \cite[Proposition~7.1 and \S8.2]{Sewing}.
The common complex neighborhoods and bounds of
Section~\ref{sec:collar} hold throughout this limit. Every normal
limit agrees on the real box with the value at zero extra time.
Uniqueness and Cauchy's formula give convergence after the indicated
coefficient extractions. Against each fixed test the uniform weight
bound extends this convergence by approximation to the whole free
space. Thus a vector in the radical is still sent into the radical
at $t=0$. This proves contractivity for all $t\ge0$. Retesting also
shows that disjoint closures commute and that
\begin{equation}\label{analytic:move}
 C_{ij}(t,\theta)=C_{ij}(0,0)S_i(t,\theta)
                 =C_{ij}(0,0)S_j(t,\theta).
\end{equation}

\paragraph{Errors on a closure or a shift.}
The window acts on the whole polynomial, by
\cite[\S8.4]{Sewing} and \cite[\S8.1]{Hidden}. On a monomial it gives
\begin{equation}\label{analytic:jets}
 e^{-\lambda t+\ii m\theta}t^p
 \quad\longmapsto\quad
 e^{\ii m\theta}(-\partial_\lambda)^p
        [e^{-\lambda t}m_n(\lambda)].
\end{equation}
The product rule applied to $e^{-\lambda s}e^{-\lambda t}m_n(\lambda)$
shows that the operation translates with the total length $s+t$.
We use this also in the presence of the other operations.

For $t\ge d_j$ a closure with $E_n$ appended costs at most $w_j(n)$.
To prove descent, add to the opposite test two spheres with
$\log c=t/8$ on each. Give \emph{each} of their four ends offset
$t/8$. Join one end of each sphere to the other sphere by an
$E_n$ edge with extra time $t/4$ and twist $\theta$. All other
angles are zero. The internal length is $t/2$, and elimination
adds $2(t/8)$ from the spheres and $2(t/8)$ from their free ends.
This gives the same filtered test by \eqref{analytic:jets}.
The index on the transposed edge can be increased so that
$d_{j'}\le t/4$. Only equality of the two tests is needed for
descent.

For an error on one rim, join it to a sphere with $\log c=t/4$,
both offsets $t/4$ and both angles zero. Use extra time $t/4$
and twist $\theta$ on the joining edge carrying $E_n$. The
elimination adds time $t$ in all and transposes the error to the
identical error on the opposite rim. Subtract it from
$S_i(t,\theta)$ to obtain the window $T_{i,n}(t,\theta)$. We have
\begin{equation}\label{analytic:error}
 \|S_i(t,\theta)-T_{i,n}(t,\theta)\|\le w_j(n)
                  \qquad(t\ge4d_j).
\end{equation}
The extra time in this bound allows for the positive offset at the
new incidence.

\subsection{The norm expansion and ordinary density}

For a single distinguished sphere let $A_\nu$ be the generator
with coefficient index $\nu$. By construction
\begin{equation}\label{analytic:series}
 A(p)=\sum_\nu p^\nu A_\nu,\qquad
 \|A_\nu\|_{B^a(2,0)}\le C_A R_A^{-|\nu|}.
\end{equation}
Indeed the series on the right converges absolutely on smaller
polydisks. Against every generator the simultaneous estimate gives
the Taylor series of the scalar test, including its other coefficient
and error operations. Thus on the real box the series is the ordinary
state of $A(p)$ by the definition of the quotient. In particular
the real differences
\[
 \frac{1}{h^{|\nu|}\nu!}
   \sum_{0\le\mu\le\nu}(-1)^{|\nu|-|\mu|}
        \binom{\nu}{\mu} A(h\mu)
   \ \longrightarrow\ A_\nu\qquad(h\downarrow0)
\]
converge in norm. Thus $A_\nu$ lies in the closed span of ordinary
two-rim states. We can apply this to each occurrence in a graph.
Take products with the other vertices and close the required pairs,
keeping the positive extra time on each error edge. All these maps
are bounded by the preceding arguments. A block on several pieces
is carried as one shared name until its last occurrence. This leaves
only the edge errors to deal with in proving ordinary density.

\paragraph{Recovering single-rim coefficients.}
Fix one rim and omit its index. For $\beta=(\lambda,m)$ the possible
orders, spins and degree bounds at this rim belong to a common list,
finite through any fixed order. For ordinary tests this is the list
of \cite[\S\S4.1--4.3]{Surface} in the physical variables, as in
\cite[Lemma~3.2 and \S8.3]{Hidden}. In the two-hole construction
one halves the simultaneous order and spin since the depth and angle
enter twice, with the constant length absorbed by translation.
Reality and nonnegativity of the active orders follow from
\cite[Theorem~1.1]{Sewing}. Expanding internal errors as $I-P_n$
preserves this list and its degree bounds by the mixed formula of
\cite[\S8.4]{Sewing}.

For fixed $n$ the scalar tests of $T_n(t,\theta)$ at real values
of all the collar parameters therefore lie in the span of
\[
 e^{-\lambda t+\ii m\theta}t^p,\qquad
 \lambda\le2n,\quad 0\le p\le p_\beta ,
\]
where $p_\beta$ is the indicated degree bound. Indeed $m_n$ is
zero from $2n$ on and equals one through
$\lfloor n/\log^2 n\rfloor-2$ by \cite[(7.8)]{Disk}. There is
an invertible evaluation matrix on this list at finitely many
positive times and real twists. Fourier separation reduces
independence to the one-variable exponential polynomials, where
powers of $\partial_t+\lambda'$ kill the terms at unwanted rates
$\lambda'$ and act invertibly on the remaining polynomial at the
chosen rate. The interpolation identity at any other $(t,\theta)$
continues in the collar parameters by Section~\ref{sec:collar}.
Taking their Taylor coefficients gives the same identity on all
generator tests. Inverting on the sampled operators thus gives
bounded coefficient operators, each taking generators to finite
linear combinations of generators.

Use a window equal to one near $\lambda$ on the nonnegative ray to
get the coefficient $B_{\beta,p}$ of $e^{-\lambda t+\ii m\theta}t^p$.
Its value is independent of that window by \eqref{analytic:jets}
on real family values and the same continuation. With absent
coefficients taken as zero, we obtain
\begin{equation}\label{analytic:window}
 T_n(t,\theta)=\sum_{\beta,p} e^{\ii m\theta} B_{\beta,p}
                 (-\partial_\lambda)^p[e^{-\lambda t}m_n(\lambda)] .
\end{equation}
Translation on either side by $S(s,\phi)$ gives
$T_n(s+t,\phi+\theta)$. Taking a coefficient on the plateau gives
\begin{equation}\label{analytic:translate}
 S(s,\phi) B_{\beta,p}
 =e^{-\lambda s+\ii m\phi}\sum_{q\ge0}
        \binom{p+q}{p}s^q B_{\beta,p+q}.
\end{equation}
Since the image of a generator is still a finite combination of
generators, a second plateau extraction applies to the left side
in the variables $(s,\phi)$. Comparing with the right side yields
\[
 B_{\gamma,q} B_{\beta,p}
   =\id_{\{\gamma=\beta\}}\binom{p+q}{p} B_{\beta,p+q}.
\]
Thus $\Pi_\beta=B_{\beta,0}$ are disjoint projections and, on
their ranges, $N_\beta=-B_{\beta,1}$ is nilpotent with
$B_{\beta,p}=(-N_\beta)^p\Pi_\beta/p!$ on the full space.
The operators transpose to themselves for $K$. At distinct rims
they commute by the mixed operations and interpolation.

\paragraph{Removing the errors.}
We recall the large-translation argument of
\cite[Lemma~8.3]{Hidden}, since it avoids assuming density for
the new norm. To recover a chosen $B_{\beta,p}$ fix $L>\lambda$
and $h>0$. Choose $n$ with $2n>L$ so large that
\eqref{analytic:error} at $h$ is less than $e^{-hL}$. On the
invariant range of
\[
 Q=I-\sum_{\gamma=(\lambda',m'),\ \lambda'\le2n}\Pi_\gamma
\]
the whole window $T_n(h,0)$ vanishes. Hence the restriction of
$S(h,0)$ there has norm at most $e^{-hL}$. Taking powers and using
contractivity gives
\begin{equation}\label{analytic:tail}
 \|S(t,\theta)Q\|\le\|Q\|e^{-hL\lfloor t/h\rfloor}.
\end{equation}
Keep $Q$ fixed. On $I-Q$, interpolate $S(R+s,\phi)$ at fixed
samples with $0<s<1$ for this finite list. By
\eqref{analytic:translate} with $p=0$ the coefficient at $(\beta,q)$
in the translated variables is
\[
 e^{-\lambda R}\sum_{p\ge q}\binom pq R^{p-q}B_{\beta,p}.
\]
Undo polynomial translation by $-R$ and multiply by $e^{\lambda R}$.
Applying the resulting linear combination to the full shifts gives
$B_{\beta,p}$ up to an error bounded by a fixed polynomial in $R$
times $e^{\lambda R}\|Q\|e^{-hL\lfloor R/h\rfloor}$. This tends to
zero. In particular each $B_{\beta,p}$, and hence each $T_n$,
preserves the closed span of ordinary diagrams.

On an edge with extra time $t>0$, the error closure is
\[
 C_{ij}(t,\theta)-C_{ij}(t/2,0)T_{i,n}(t/2,\theta)
\]
by \eqref{analytic:jets}. Thus it preserves the ordinary spans
between the appropriate spaces. Open every error edge of a
generator into two rims and reclose with these maps, using the
given positive extra times. Together with \eqref{analytic:series}
and ordinary sewing this puts every generator in the closed span
of ordinary diagrams. Ordinary columns now separate.

The finite formula \eqref{analytic:window} and the uniform
approximation \eqref{analytic:error} imply norm continuity of
$S_i(t,\theta)$ for $t>0$. Shortening the $i$th offset of an
ordinary diagram by half represents it as a strictly positive
shift of another ordinary diagram. This gives continuity at zero
on ordinary diagrams, hence strong continuity everywhere by
density and contraction. Equation~\eqref{analytic:move} gives the
same positive-time window estimate for closures.

\subsection{Joint blocks and nuclear convergence}

Let $\Pi_\alpha=\prod_i\Pi_{i,(\rho_i,\ell_i)}$ for a joint label
$\alpha=(\rho,\ell)$. In the Hilbert realization of
\cite[Theorems~2.1 and~3.1]{Hidden} denote the corresponding
projection by $\Pi_\alpha^H$, the rows by $i(X)$ and the columns
by $f(Y)$. For ordinary diagrams,
\begin{equation}\label{analytic:blocks}
 K(\Pi_\alpha X,Y)=f(Y)\Pi_\alpha^H i(X).
\end{equation}
Indeed, insert a window on a plateau at each specified order and
extract the constant polynomial coefficient in the extra lengths
at the given orders and spins, retaining the original offsets and
angles. Equation~\eqref{analytic:window} gives the left side.
The same scalar test is the filtered graph density, whose full
polynomial before filtering is identified in
\cite[Lemma~3.2]{Hidden} with
$f(Y)\exp(-\sum_i t_iN_i^H)\Pi_\alpha^H i(X)$. This gives the right
side and also identifies all powers of the nilpotents.

By separation on both sides, \eqref{analytic:blocks} identifies
the spans of projected ordinary rows. The Hilbert span is dense
in a finite-dimensional block, hence equals that block. The
corresponding Banach span is therefore finite dimensional and
closed, and likewise equals its block. Transposition of the
projections identifies the bilinear pairings. In particular on
each joint block
\[
 \begin{aligned}
 S_i(t,\theta)&=e^{\ii\ell_i\theta}e^{-tH_i},
     \qquad H_i=\rho_i I+N_i,\\
 T_{i,n}(t,\theta)&=S_i(t,\theta)
       \sum_{q\ge0}\frac{m_n^{(q)}(\rho_i)}{q!}N_i^q.
 \end{aligned}
\]
Products of the windows converge in operator norm to simultaneous
positive shifts by \eqref{analytic:error}. These products have
range in finite sums of joint blocks and kill every vector killed
by all joint projections. Letting the times decrease to zero gives
both density of the blocks and separation by the projections.
The uniform estimates and common interpolation list apply on
$\mathcal B^a_k$ as well, with strong continuity obtained by
truncation in $r$.

We need summability over all name counts, including for the
Hilbert norm in Section~\ref{sec:modespace}. By the block
identification and \cite[Lemma~8.4]{Hidden},
\begin{equation}\label{analytic:rank}
 \sum_{\alpha:\,\sum_i\rho_i\le L}
      \dim\Pi_\alpha\mathcal B^a_k
   \le\exp\!\big(C_k\sqrt{1+L}\log^2(2+L)\big).
\end{equation}
For a Banach operator $Z$, the nuclear norm is the infimum of
$\sum_j\|u_j\|\|g_j\|$ over representations
$Zx=\sum_j g_j(x)u_j$ by continuous functionals and vectors.
A rank-$b$ operator satisfies $\|Z\|_{\rm nuc}\le b\|Z\|$.
Choose a basis of its range maximizing absolute determinant in
fixed coordinates among $b$ vectors of norm at most one. Replacing
one vector shows that each coordinate functional has norm at most
one on the range. Compose these functionals with $Z$.

Fix $t_i\ge d>0$ and telescope independently at each rim, starting
at $T_{i,n_0}$ for $n_0\ge256$ and using $T_{i,2n}-T_{i,n}$ for
$n=2^a n_0$, $a\ge0$. A product with differences in slots $J$ has
norm bounded by
\[
 C_{k,d}\prod_{i\in J}\exp(-c_d n_i/\log n_i)
\]
and range in the blocks through total order $4\sum_i n_i$, setting
$n_i=n_0$ in the other slots. For $M=\max_i n_i$ the logarithm of
the rank bound in \eqref{analytic:rank} is $o(M/\log M)$.
If $M>n_0$, a difference at $M$ supplies the corresponding
exponential decay. At each maximum there are at most
$O_k((1+\log M)^k)$ products. The nuclear bounds therefore sum,
even when we first sum the nuclear norms over $r$, since the ranks
add and the operator bounds are uniform. Rectangular sums telescope
to the simultaneous shift in operator norm.

For arbitrary terminal indices $N_i\ge n_0$ stop at the dyadic
$n_i\le N_i<2n_i$ and append $T_{i,N_i}-T_{i,n_i}$. The same
bounds apply with one additional choice per slot. Every omitted or
appended product has a difference at index at least $\min_i N_i/2$,
so the nuclear norm of the error tends to zero uniformly. This
argument groups the terms by smooth windows throughout.

\paragraph{Inserting a family.}
Take the product with \eqref{analytic:series} and close the first
leg against rim $i$, retaining the second in its place. The
coefficient operators have norms at most $C_A R_A^{-|\nu|}$,
uniformly in the spectator rims and shared names. Real insertions
are contractions because an ordinary unmarked sphere has weight
one. Their transposes interchange the legs. Composition and
commutation with closures on disjoint rims follow by testing the
sewn diagrams and using density.

For simultaneous insertions shorten each incoming offset by a fixed
positive amount smaller than that offset throughout a local box.
The shortened insertions are still analytic in operator norm.
The omitted lengths supply a fixed nuclear shift on the right,
so the original product is analytic in nuclear norm. Indeed
multiplication by a bounded map on either side of a nuclear map
multiplies the nuclear bound by at most the corresponding operator
norm. This proves Theorem~\ref{analytic:operators}. The same
factorization works for a finite sewing network acting linearly
on one joint input, with other factors fixed or norm analytic
and a positive length reserved on every input rim.

\subsection{Taylor coefficients of an actual flow}

Fix a rim $i$ and suppress its index. Write $x$ for its outward
coordinate and $y$ for the opposing outward coordinate as in
\cite[\S5.2]{Hidden}. Thus if the end chart is $z$ and the leg
factor is $\gamma$, then $x=\gamma/z$. Given $a,b>0$, place the
flow of $\xi^{n+1}\partial_\xi$ between two round lengths by setting
\begin{equation}\label{analytic:flow}
 \begin{gathered}
 \xi=e^{-a}x,\qquad X=f_n(t)(\xi),\qquad y=e^b/X,\\
 f_n(t)(\xi)=
 \begin{cases}
 e^t\xi & n=0,\\
 \xi(1-nt\xi^n)^{-1/n} & n\ne0 .
 \end{cases}
 \end{gathered}
\end{equation}
Use the branch through the identity. Denote this insertion by
$U_n(t)$, so $U_n(0)=S(a+b)$. For a legitimate collar choose
$e^{-a}<r_0<1<R_0<e^b$. The charts $\xi/r_0$ and $R_0/X$ with
leg factors $e^{-a}/r_0$ and $R_0e^{-b}$ give exactly
\eqref{analytic:flow}. Place the transition on a ring about the
unit circle between the two disks. For small complex $t$ the
inverse $f_n(-t)$ exists on an enlarged overlap. The change can be
realized on a fixed sphere by interpolating between $f_n(t)$ and
the identity with a smooth cutoff inside the ring, as in
\cite[\S5.5]{Hidden}. The interpolation is a diffeomorphism by
$C^1$ closeness and degree one. Its Beltrami coefficient is real
analytic in the two real parameters and vanishes on the end
disks with slack.

\begin{theorem}[Buffered modes]\label{analytic:modes}
On $\mathcal B^a_k$ the insertion \eqref{analytic:flow} has the
following absolutely convergent expansion in operator norm for
small $|t|$,
\begin{equation}\label{analytic:powers}
 U_n(t)=\sum_{p,q\ge0}\frac{t^p\overline t^{\,q}}{p!\,q!}
            S(b)L_n^p\bL_n^q S(a).
\end{equation}
Each coefficient denotes the bounded extension of the displayed
operator on the algebraic sum of joint blocks. More generally, a
word in the two chiralities between the shifts is the corresponding
mixed derivative of nested transitions, with the outermost letter
on the left. For $M_n=L_n$ or $\bL_n$, $n_\pm=\max(\pm n,0)$ and
$0<\delta<\min(a,b)$ one has
\begin{equation}\label{analytic:decay}
 \|S(b)M_n S(a)\|
 \le C(a,b,\delta)
       \exp\!\big(-(a-\delta)n_+-(b-\delta)n_-\big).
\end{equation}
With fixed positive input shifts on every other rim the series
also converges in nuclear norm and the bound holds in that norm
with a constant allowed to depend on $k$ and those shifts.
\end{theorem}

\begin{proof}
Theorem~\ref{analytic:operators} gives real analyticity of $U_n(t)$
in operator norm. Write $\partial^+=\partial_t$ and
$\partial^-=\partial_{\overline t}$ for the Wirtinger derivatives
and $M_n^+=L_n$, $M_n^-=\bL_n$. On a joint label
$\alpha=(\rho,\ell)$ set
$\alpha'=(\rho-ne_i,\ell-\sigma ne_i)$ for $\sigma=\pm1$.
The grading and transfer rule of \cite[Theorem~5.1 and
\S\S5.2--5.4]{Hidden} give
\begin{equation}\label{analytic:grade}
 \Pi_{\alpha'}\partial^\sigma U_n(0)u
    = S(b)M_n^\sigma \Pi_\alpha S(a)u.
\end{equation}
Indeed, for an ordinary row the outward coordinate after the
first shift is $\xi$. Move the transition slightly inside its
unit circle in the free part supplied by $a>0$. Continuation
of the map and its inverse across this empty ring preserves all
marked charts. We now have exactly the deformed row of that
transfer rule, followed by the shift $b$. The projected coefficient
is the same by \eqref{analytic:blocks}. For each output grade the
source grade in this formula is unique, with a missing source
contributing zero. Both sides are continuous in $u$, since the
mode on the right acts on a fixed finite-dimensional block.
Ordinary density extends the formula to all inputs. Joint
separation now identifies the derivatives on finite sums of
blocks. For example $f_0(t)$ decreases the length by $\Re t$ and
increases the twist by $\Im t$. The two derivatives on a block
therefore insert $(H_i+J_i)/2$ and $(H_i-J_i)/2$, respectively,
with the positive sign of $N_i$ in $H_i=\rho_i I+N_i$.

For a finite word choose successive disjoint rings with room on
both sides of each transition and shrink the parameter boxes.
The maps continue across the intervening empty annuli and their
composite has the outer map on the left. The projected word rule
of \cite[\S5.4]{Hidden} applies to this shifted row. In detail,
hold the inner parameters fixed and differentiate the outer
transition at the chosen output grade. Its source projection is
that of the deformed inner row. The resulting fixed linear map
on that finite-dimensional source passes through the remaining
derivatives. Iteration, then density and separation as above, give
the asserted word in the two shifts. For $p+q$ copies of the same
flow the composite is the flow at the sum of the parameters.
Differentiate once in each parameter, $p$ times in the first
chirality and $q$ in the second. This gives
$\partial_t^p\partial_{\overline t}^q U_n(0)$ with no factorial.
The Taylor formula now gives \eqref{analytic:powers}, absolutely
on a smaller disk by complexifying the two real coordinates.

\paragraph{One bound for all modes.}
We first prove, for fixed $a,b>0$ and every $\ve>0$,
\begin{equation}\label{analytic:rough}
 \|S(b)M_n S(a)\|\le C(a,b,\ve)e^{\ve|n|}.
\end{equation}
Decrease $\ve$ first if necessary, so the ring
$\big|\log|\xi|\big|<2\ve/3$ fits strictly between the two end disks for
fixed $r_0,R_0$. A bound for this smaller $\ve$ suffices.
Make the interpolation in $\big|\log|\xi|\big|<\ve/3$, with fixed slack,
and put $t=u e^{-\ve|n|}$. On the larger ring, for $n\ne0$,
\[
 |nt\xi^n|\le |u|\,|n|e^{-\ve|n|/3}.
\]
The right side is uniformly small for small $|u|$. Taking the
logarithm in \eqref{analytic:flow} on the branch near one gives
uniform closeness to the identity for both $f_n(t)$ and $f_n(-t)$.
The reflected maps have the same bound with the conjugate
parameter. On complexifying the real and imaginary parts of $u$,
the two parameter combinations remain small on a fixed polydisk.
Cauchy estimates on the spare width give uniform bounds through
order eight and smallness of the perturbations in these norms.
The zero mode has the same controls by dilation.

The central sphere at $u=0$ and both end charts are independent
of $n$. Thus the fixed caps, the unperturbed cylinders, the
angular neighborhoods and the count bounds of
Section~\ref{sec:collar} can be chosen once. The smallness just
proved on the support of the cutoff gives the common Beltrami
bound there. Consequently \eqref{analytic:series} uses common
$C_A,R_A$ in the two real coordinates of $u$. The first derivatives
in $u,\overline u$ are uniformly bounded. Undoing the rescaling
gives \eqref{analytic:rough}.

On the algebraic sum the zero-mode brackets of
\cite[Theorem~5.1]{Hidden} give
$H_i M_n-M_n H_i=-nM_n$. In particular the nilpotent parts at
source and target intertwine. Exponentiating on these blocks gives
\begin{equation}\label{analytic:slide}
 S(b+s)M_n S(a-s)=e^{ns}S(b)M_nS(a)
                  \qquad(-b<s<a).
\end{equation}
Both buffered operators are bounded, so the identity extends by
density. For $n>0$ take $s=a-\delta/2$ and for $n<0$ take
$s=-b+\delta/2$. Applying \eqref{analytic:rough} with $\ve=\delta/2$
to the left side and multiplying by $e^{-ns}$ proves
\eqref{analytic:decay}. The zero mode is covered by
\eqref{analytic:rough}.

Finally reserve a length $0<\eta<\delta/2$ on the incoming rim
and a fixed positive part of each other input shift. These pieces
make a fixed simultaneous nuclear shift on the right. Use
\eqref{analytic:powers} with $a-\eta$ and
\eqref{analytic:decay} with $a-\eta,\delta/2$ on the remaining
operator. Multiplication by the fixed shift proves both nuclear
claims.
\end{proof}

\subsection{Holomorphic vector fields on a ring}

\begin{corollary}\label{analytic:fields}
For a fixed open ring $\mathcal R$ about the unit circle let
$H^\infty(\mathcal R)$ carry the sup norm. Replacing $f_n(t)(\xi)$
in \eqref{analytic:flow} by $\xi+v(\xi)$ gives an insertion $U(v)$
real analytic near zero on the underlying real Banach space of
$H^\infty(\mathcal R)$, with values in bounded operators. If
$v(\xi)=\sum_{n\in\Z}v_n\xi^{n+1}$ is holomorphic in a neighborhood
of the circle, then
\begin{equation}\label{analytic:fieldsums}
 \begin{aligned}
 \left.\partial_t U(tv)\right|_{t=0}
   &=\sum_n v_n S(b)L_n S(a),\\
 \left.\partial_{\overline t} U(tv)\right|_{t=0}
   &=\sum_n \overline{v_n} S(b)\bL_n S(a).
 \end{aligned}
\end{equation}
Both sums converge absolutely in operator norm.
\end{corollary}

\begin{proof}
Take a smaller closed ring with room for the interpolation and
with a slightly larger ring still in $\mathcal R$ and between the
two disks. For $\|v\|_\infty\le1$ the transitions $\xi+t v(\xi)$
for small real $t$ have common controls there by interior Cauchy
estimates. In particular their interpolations with the identity
are $C^1$ close to the identity with fixed slack, giving embeddings
and a common overlap for the inverses. As in the proof of
\eqref{analytic:rough}, the one-parameter coefficients
$\mathcal P_p(v)=[t^p]U(tv)$ have norm at most $CR^{-p}$ on that ball for
some $R>0$. On every finite-dimensional real subspace these are
the homogeneous terms of the same analytic insertion by
Theorem~\ref{analytic:operators}. Polarizing there gives symmetric
multilinear forms which agree on intersections, since their values
are determined by the diagonal. The real polarization identity
bounds their norms by $CR^{-p}p^p/p!$ for $p\ge1$. They therefore
define continuous multilinear forms on the full space, and the
series of their diagonal values equals $U(v)$ on a smaller ball
by the one-parameter formula. This proves real Banach analyticity.

For a monomial $\xi^{n+1}$ the transition $\xi+t\xi^{n+1}$ has
the same first jet in $t$ as $f_n(t)$. In the fixed cutoff chart
of \cite[\S5.5]{Hidden} their derivatives agree against every
ordinary test, since the two changes of complex structure have
the same first derivative and preserve the marked charts.
Separation and \eqref{analytic:powers} identify the operator
derivatives. Real linearity gives \eqref{analytic:fieldsums} for
Laurent polynomials, with conjugation of the coefficients in the
reflected derivative. For general $v$ truncate the Laurent series
on a smaller ring with closure in the holomorphy domain. The
truncations converge in its sup norm. Applying the preceding
analyticity there passes the derivatives to the limit. Finally
$|v_n|\le\sup_{|\xi|=1}|v(\xi)|$ by the circle integral, so
\eqref{analytic:decay} gives absolute convergence.
\end{proof}

These expansions are local expansions of insertions with $a,b>0$.
The individual modes in the coefficients act first on the
algebraic sum of joint blocks. The two positive lengths are what
give bounded operators on the completed space.

\section{Moving the surface and choosing a Hilbert norm}\label{sec:modespace}

A change of a surface with free rims presents two problems. First,
a deformation preserving the centers of the end disks can still
change the state. Even on a sphere, a new parametrization of a
circle can affect a subsequent sewing. We use the analytic collars
of Sections~\ref{sec:collar} and~\ref{sec:analytic} to implement
the entire change of parametrization. Second, we want to read the
resulting operators in trace norm. The key estimate for this purpose
will be a bounded map back from a Hilbert completion to the Banach
space after an arbitrarily short positive shift at every rim.

\subsection{The full end embeddings}

Use $B^a(k,r)$ of Section~\ref{sec:analytic}. We call a diagram
ordinary when it consists of the actual smooth surface with its
marks, partition data, parametrized ends and offsets. The surface
can be disconnected. In a local analytic family the topological and
partition data are fixed. We vary the complex structures, the
distinct framed marks, the disjoint extended end disks and the leg
factors
\[
             \eta_i=\exp(-a_i+\ii u_i),\qquad a_i>0 .
\]
We assume common room locally for the coordinate disks, keeping the
marks clear of the ends. Analyticity means real analyticity on the
local parameter space, which we take to be finite dimensional.
As in \cite[Theorem~4.1]{Hidden}, all variations are made after
taking the intrinsic mesh limit at each fixed smooth surface.

\begin{theorem}[Variation of a state]\label{modespace:variation}
The state of an ordinary diagram depends analytically on this family
in $B^a(k,r)$. The same holds for the state on the remaining rims
of a finite graph sewn from such pieces at positive physical lengths
with analytically varying sewing parameters. Fixed states, including
states in fixed joint blocks, may also enter through bounded products
and partial closures.

On any chosen set $E$ of internal edges of positive length, insert
the smooth radial windows with independent indices $n_e$. For edges
incident to fixed abstract states we use the length supplied by the
sewing itself. If the
resulting state is $X_{\boldsymbol n}(p)$ and the original state
is $X(p)$, then for any fixed multi-index $\nu$ and compact local
parameter box $K_0$ with common positive clearances,
\begin{equation}\label{modespace:window}
 \sup_{p\in K_0}
  \big\|\partial_p^\nu (X_{\boldsymbol n}(p)-X(p))\big\|_{B^a(k,r)}
 \le C_{\nu,K_0}\sum_{e\in E}
                  \exp\!\left(-c_{K_0}\frac{n_e}{\log n_e}\right)
\end{equation}
for sufficiently large indices. The constants may depend on the
graph and the family.
\end{theorem}

\begin{proof}
We first match the surface with its framed marks and the centers of
its end disks. Fix the parameter at $p=0$ and denote this central
surface by $\Sigma$. In the local comparison of
\cite[\S\S4.1--4.2, Lemma~4.3]{Hidden} prescribe embedding jets of
order one at the marks and order zero at the end centers. Write
$P$ for this set of points and $b_d$ for the order at $d\in P$.
The dual space used for the comparison consists of the meromorphic
quadratic differentials on $\Sigma$ holomorphic off $P$ with poles
of order at most $b_d+1$ there.

Recall how the comparison leaves the end disks available.
We may choose independent evaluations on this dual space in open
patches outside all the retained disks, one patch available on each
component. Indeed, by the disjoint extensions there is room for
such patches, shrinking the mark neighborhoods if necessary. If a
nonzero differential vanishes at the points already chosen, it is
nonzero somewhere in one of the patches by holomorphic uniqueness.
Each added point thus lowers the dimension of the common kernel by
one. Take small disjoint auxiliary annuli at the chosen points.
The Schiffer variations used in \cite[\S4.2]{Hidden}
(see also \cite[\S2 and Theorem~4.1]{Schiffer}) realize these
evaluations by changing the plumbing parameters. In a local
coordinate $z$ centered at one such point the annular coordinate
$w$ satisfies
\[
  z=w\sqrt{1+2\kappa/w^2},\qquad
  0<2|\kappa|<d^2,\qquad d\le |w|\le D ,
\]
with room on both sides. The transition
$w_{\rm out}=e^\sigma w_{\rm in}$ gives the displacement
$z-2\kappa/z$ at $\sigma=0$. Pairing with a differential by the
positive contour integral gives $-2\kappa$ times its evaluation.
Capping the two sides gives a fixed normalization with coordinates
$w/D$ and $d/w$ and a variable plumbing parameter
\[
                    q=(d/D)e^\sigma .
\]
Thus all these plumbings already have positive length at the
central fiber. All the original mark and end charts stay fixed in
this comparison family.

By the local comparison lemma there are analytic parameters
$\sigma(p)$, one per auxiliary annulus, and biholomorphisms from the
given fibers to the comparison fibers matching the prescribed jets.
We need the parameter dependence of these maps on disks of positive
radius. In the construction of the identifications in
\cite[proof of Lemma~4.3]{Hidden}, use the prescribed family end chart
alone on a slightly enlarged closed subdisk containing the part of
each end to be retained. Use the fixed end chart alone there on
the comparison side as well. The extra room permits the other
charts in the partition of unity to have zero weight throughout
these subdisks. Thus on the source side the identification is the
identity in the prescribed coordinates. The analytic Sobolev
solution on the comparison side gives the desired map there
directly in these coordinates. In particular the map, written as
$z=g_p(w)$ in the two end charts, depends analytically on $p$ in
the uniform norm there by Sobolev embedding. It is holomorphic in
$w$, since the complex structures coincide in these coordinates
under the comparison. Cauchy estimates give analytic dependence in
every fixed smooth norm on smaller disks. We have $g_0(w)=w$ and
$g_p(0)=0$.

With fixed end charts and fixed positive end offsets, the
comparison family gives an analytic state. Indeed each auxiliary
parameter has length $\tau=-\log |q|$ bounded below locally by a
positive constant, and the twist has a local analytic lift.
Choose fixed positive offsets at the two auxiliary ends and a
constant $c_0>1$ so that the sum of the offsets and $\log c_0$
is less than this lower bound. Use an unmarked sphere with coordinates
$\zeta,c_0/\zeta$ and divide the remaining length into two positive
offsets on it. Give its legs the required total twist. Eliminating
the sphere recovers $q$. The sphere state is analytic by
Section~\ref{sec:analytic}, and the products and closures that
perform these sewings are bounded. The normalization is fixed, so
this step uses only analyticity for two-ended spheres.

It remains to realize $g_p$ at every free end. Suppress the rim
index and choose constants
\[
                       |\eta(0)|<s<b<1 .
\]
Use the chart construction above with room beyond $|w|=s$.
For small $p$ the image of this disk, including a little extra
room, lies inside $|z|<b$, and $|\eta(p)|<s$. On an unmarked sphere
with coordinate $Z$ use the two end charts
\begin{equation}\label{modespace:charts}
                  \frac{b}{Z},\qquad
                  \frac{g_p^{-1}(Z)}{s}.
\end{equation}
The second chart is specified by the embedding
$\xi\mapsto g_p(s\xi)$. The first disk contains infinity, and
both disks have disjoint extensions. Split the positive length
$-\log b$ into two fixed positive offsets, one at the comparison
end and one at the first sphere end. Use zero twists there. Give
the second sphere end the factor $\eta(p)/s$. The first sewing
equation is $z(b/Z)=b$, hence $Z=z$. If the new free end is tested
by a coordinate $y$ with leg factor $\gamma$, the second equation is
\[
          \frac{g_p^{-1}(z)}{s}\,y
                =\frac{\eta(p)}{s}\gamma ,
          \qquad\text{or equivalently}\qquad
                         w y=\eta(p)\gamma .
\]
This is precisely the prescribed end embedding and factor. The
insertions at the different ends have disjoint supports. Testing
against ordinary columns identifies the resulting state, since the
comparison has also preserved the first jets at the marks. The
analyticity of the spheres in \eqref{modespace:charts} proves the
assertion for the diagram.

For a finite sewing, choose a fixed positive portion of the length
of each selected edge, say $h_e$, strictly less than its local
lower bound. Implement the rest with positive offsets as above,
leaving the shift of length $h_e$ fixed and putting any variable
twist in the analytic part. When both endpoints are abstract, the
round sphere above implements this remaining positive length and
twist. An unselected edge only needs the
positive offsets. These choices work for loops as well as edges
between pieces. The specified partial matching of names and the
closures are bounded operations. Thus we obtain an analytic state
also for the partly sewn graph.

The window can act on the fixed shift of length $h_e$. Indeed,
on a term of degree $j$ in a total length $h_e+v$, the replacement
in the radial variable is
\[
 (h_e+v)^j e^{-\lambda(h_e+v)}
     \quad\longmapsto\quad
 (-\partial_\lambda)^j
       \big[e^{-\lambda v}e^{-\lambda h_e}m_{n_e}(\lambda)\big].
\]
This is the binomial formula applied before windowing in $h_e$,
including every derivative of the multiplier. It is the translation
identity of \cite[\S8.1]{Hidden} for the independent windows of
\cite[\S\S8.2--8.4]{Sewing}. It continues to hold in the presence
of the other windows. The fixed window operators are uniformly
bounded and their errors have the bound in
Section~\ref{sec:analytic}. All parameter derivatives fall on the
remaining analytic factors, whose derivatives of each fixed order
are bounded on smaller compact boxes. Telescope the window
replacements one at a time and apply the product rule. This gives
\eqref{modespace:window}, using a finite cover if several local
choices are needed.
\end{proof}

\subsection{Decay in individual coordinates}

Fix $k\ge1$, and for this section write
\[
            \mathcal B_k^a=\bigoplus_{r\ge0}^{\ell^1} B^a(k,r),
       \qquad x=5/48 .
\]
Here $\id$ denotes the vector of $k$ ones. Let $P_i$ be the
projection onto the label $(0,0)$ at rim $i$, with the other rims
unrestricted. These projections commute. For $D\subseteq\{1,\ldots,k\}$
put
\[
 Q_D=\prod_{i\in D}(I-P_i)\prod_{i\notin D}P_i,\qquad
 \mathcal B_D=Q_D\mathcal B_k^a .
\]
Thus $D$ lists the coordinates in which the order is positive.

\begin{lemma}\label{modespace:gap}
The range of $P_i$ is fixed by the shift and rotation at $i$.
The range of $Q_\varnothing$ is the vacuum line in sector $r=0$.
For any $0<c'<x$, uniformly in $t_i\ge0$ and the twists,
\begin{equation}\label{modespace:decay}
 \big\|S(t)R(\theta)|_{\mathcal B_D}\big\|
        \le C_{k,c'}\exp\!\left(-c'\sum_{i\in D}t_i\right).
\end{equation}
\end{lemma}

\begin{proof}
Test a shift in coordinate $i$ between ordinary diagrams and sew
all other rims first. This gives a single variable edge, possibly
on one connected component. By \cite[Theorem~1.2 and
\S\S4.2--4.3]{Surface} the only term below order $x$ is the capped
constant. In particular the auxiliary sphere with coordinates
$z,4/z$ used for two cuts has physical parameter
$e^{-2T+2\ii\phi}/64$. The orders and even spins in $(T,\phi)$
must both be halved to read the one-edge labels. The gap stated
here is in the physical length. By the window identities of
Section~\ref{sec:analytic}, each putative coefficient below $x$
other than the constant vanishes against all ordinary tests.
Density and separation show it vanishes as an operator. This
includes all nilpotent terms at zero. The simultaneous constant
is the product of the two capped densities for $r=0$ and zero
for $r>0$, as in \cite[\S2.3]{Hidden}. Its rank is one since the
empty mark lists have value one. Equivalently this follows by
joint block identification with \cite[Theorem~2.1]{Hidden}.

We recall the complementary estimate of \cite[\S8.3]{Hidden} in
the present norm. Fix $h>0$ and $L>x$. Take a window index $n$
so large that the error in the shift at $h$ is less than $e^{-hL}$.
On the common complement of all the projections at rim $i$ with
order at most $2n$, this window vanishes. Hence on that invariant
subspace the shift at $h$ has norm at most $e^{-hL}$. With $Q$
the projection onto the complement, contraction at the residual
time gives
\[
       \|S_i(t)Q\|\le\|Q\|e^{-hL\lfloor t/h\rfloor}.
\]
The other labels apart from $(0,0)$ in the fixed finite list give
bounded operator polynomials in $t$ times $e^{-\lambda t}$ with
$\lambda\ge x$. Each is bounded in norm by a constant times
$e^{-c't}$. The projections and polynomial coefficients used here
are bounded on the whole sum over $r$, by the common interpolation
of Section~\ref{sec:analytic}. Thus
$\|S_i(t)(I-P_i)\|\le C_{c'}e^{-c't}$. Multiplication over the
active coordinates gives \eqref{modespace:decay}, since rotations
are isometries.
\end{proof}

\subsection{The Hilbert completion and the return to the Banach space}

\begin{theorem}\label{modespace:hilbert}
For each $0<c<x$ there is a separable Hilbert space $\cH_k^a$
and bounded maps
\begin{equation}\label{modespace:maps}
 j_k\colon \mathcal B_k^a\longrightarrow\cH_k^a,\qquad
 A_{k,h}\colon \cH_k^a\longrightarrow\mathcal B_k^a
                         \quad(h>0)
\end{equation}
such that $j_k$ is injective with dense image and
$A_{k,h} j_k=S(h\id)$. The shifts and rotations extend to commuting
strongly continuous actions on $\cH_k^a$, and
$j_k A_{k,h}=S(h\id)$ there. The sectors $r$ are orthogonal.
The spaces $\cH_D=\overline{j_k\mathcal B_D}$ give an orthogonal
decomposition with unitary twists and
\begin{equation}\label{modespace:contract}
             \|S(t)|_{\cH_D}\|
              \le \exp\!\left(-c\sum_{i\in D}t_i\right)
                         \qquad(t_i\ge0).
\end{equation}
The ordinary rows span densely and the ordinary columns act as
separating bounded functionals, with their original translated
pairings. The finite joint projections extend to this space with
unchanged ranges under $j_k$. Their ranges span densely and the
projections separate points.
\end{theorem}

\begin{proof}
We adapt the orbit integral of \cite[\S2.4]{Hidden}.
Lemma~\ref{modespace:gap} allows an exponential weight in the
\emph{sum} of the active lengths. We first choose the observation
of a vector that will enter this integral. It must retain enough
information to recover a positive simultaneous shift in Banach norm.

\paragraph{Factoring the shifts.}
Fix a nonzero summand $\mathcal B_D$ with $D\ne\varnothing$.
For each integer $m\ge1$ use a nuclear representation
\begin{equation}\label{modespace:decompose}
 \begin{gathered}
 S(m^{-1}\id)u=\sum_l d_{ml}f_{ml}(u)y_{ml},\\
 d_{ml}\ge0,\qquad \sum_l d_{ml}<\infty,\qquad
 \|f_{ml}\|,\ \|y_{ml}\|\le1
 \end{gathered}
\end{equation}
on $\mathcal B_D$. We can take each term in a single sector $r$,
with $f_{ml}$ acting only on that sector. To see summability across
sectors, use the products of dyadic window differences from
Section~\ref{sec:analytic}, as in \cite[\S8.5]{Hidden}. For each
finite-rank product the sector ranks add to its rank, since the
product acts diagonally in $r$. The sum of its sector nuclear norms
is thus at most the rank times the common operator norm bound.
These majorants are summable over the dyadic products. Restriction
to $\mathcal B_D$ and projection by $Q_D$ cost at most a fixed
factor, and both preserve the sectors. Summing the representations
and normalizing the vectors and functionals gives
\eqref{modespace:decompose}.

Choose $\epsilon_m>0$ with
$\sum_{m,l}\epsilon_m^2d_{ml}<\infty$ and define a bounded map
$A\colon\mathcal B_D\to\ell^2$ by
\[
                   (Au)_{ml}
             =\epsilon_m\sqrt{d_{ml}}\,f_{ml}(u).
\]
For each $m$ the operator on $\ell^2$ given by
\[
           z\longmapsto
           \epsilon_m^{-1}\sum_l \sqrt{d_{ml}}\,z_{ml}y_{ml}
\]
has norm at most $\epsilon_m^{-1}(\sum_l d_{ml})^{1/2}$ by
Cauchy--Schwarz. Its composition with $A$ is $S(m^{-1}\id)$.
These shifts tend strongly to the identity on $\mathcal B_D$,
so $A$ is injective. Given $h>0$, choose $m^{-1}\le h$ and
follow this recovery by $S((h-m^{-1})\id)$. We have obtained a
bounded $F_h\colon\ell^2\to\mathcal B_D$ with
\begin{equation}\label{modespace:factor}
                        S(h\id)=F_h A
                   \quad\text{on }\mathcal B_D .
\end{equation}

\paragraph{Integrating over the active coordinates.}
Choose $c<c'<x$ and set
\begin{equation}\label{modespace:orbit}
 \|u\|_{\cH_D}^2=
   \int_{[0,\infty)^D\times\mathbb T^D}
     e^{2c\sum_{i\in D}s_i}
        \|A S(s)R(\theta)u\|_{\ell^2}^2\,\dd s\,\dd\theta .
\end{equation}
Angular measure is normalized and the unused coordinates are set
to zero. The integral is at most a constant times $\|u\|^2_{\mathcal B_D}$
by \eqref{modespace:decay}. If it vanishes, continuity gives $Au=0$
at the origin and hence $u=0$. It defines a Hilbert norm by the
displayed embedding into a separable $L^2$ space. Distinct sectors
are orthogonal by the choice of coordinates of $A$.

Complete in this norm, using any Hilbert norm on the vacuum line,
and take the orthogonal sum over $D$. Since the finitely many $Q_D$
are bounded, the natural inclusion $j_k$ is bounded. In
\eqref{modespace:orbit} the substitution $s_i'=s_i+t_i$ on the
active coordinates introduces the factor $e^{-2c\sum_{i\in D}t_i}$
and restricts the domain of integration. This gives
\eqref{modespace:contract}. Translation in the angles preserves
the norm. The inactive coordinates act as the identity.
Strong continuity follows on the dense image from Banach strong
continuity and then everywhere by contraction.

To obtain the map back, fix $h>0$ and integrate first over the
box $0\le s_i\le h/2$ for $i\in D$. For every point of this box
and every twist, \eqref{modespace:factor} gives
\[
 S(h\id)u=
 R(-\theta)S\big((h/2)\id-s\big)
             F_{h/2} A S(s)R(\theta)u .
\]
All the remaining lengths are nonnegative. The Banach norm
squared of the left side, multiplied by $(h/2)^{|D|}$, is
therefore at most $\|F_{h/2}\|^2\|u\|_{\cH_D}^2$.
This proves the bounded return on this summand. On the vacuum
it is the identity, and summing gives $A_{k,h}$ in
\eqref{modespace:maps}. Both asserted identities follow by
construction and density.

\paragraph{Tests and projections.}
For an ordinary test $Y$ choose $h$ smaller than all its offsets,
and let $Y^-$ have every offset shortened by $h$. Its functional on
the completion is
\[
                        v\longmapsto K(A_{k,h}v,Y^-).
\]
On the dense image this is exactly $K(\,\cdot\,,Y)$ by transposition.
This proves independence of $h$ and the translation identities also
for the extended columns. If every column annihilates $v$, then
for each $h>0$ every ordinary $Y$ satisfies
$K(A_{k,h}v,Y)=0$, by testing $v$ against $S(h\id)Y$.
Banach separation gives $A_{k,h}v=0$. Letting $h$ decrease to zero
in $j_k A_{k,h}v=S(h\id)v$ gives $v=0$.

Write $E_\alpha=\Pi_\alpha\mathcal B_k^a$ for a finite joint
block. The shift $S(h\id)|_{E_\alpha}$ is invertible, since
each $H_i=\rho_i I+N_i$ acts there by a finite matrix and the
shift is the exponential of $-h\sum_i H_i$. Thus the formula
\[
        j_k\big(S(h\id)|_{E_\alpha}\big)^{-1}
                            \Pi_\alpha A_{k,h}
\]
extends $\Pi_\alpha$ boundedly, with range $j_k E_\alpha$.
It agrees on the dense image for all $h>0$. The projection
identities and the intertwining with the shifts follow there as
well. The ranges span densely by Banach density. If all the extended
projections kill $v$, then all the Banach projections kill
$A_{k,h}v$ for each $h>0$. Separation follows as for the ordinary
columns.
\end{proof}

\subsection{Maps with positive length on every input rim}

For a graph acting linearly on one joint input, keep its other
entries fixed or analytic. We use the bounded Banach operations of
Section~\ref{sec:analytic} with the specified matching of names.
One may work in fixed sectors or on the sums over $r$ with a
prescribed matching for each admissible pair of sectors. In the
latter case the bilinear bound follows by summing the product
of the two sector norms over the pairs.
A positive input length means that an initial shift on that rim
can be removed while leaving a valid graph of bounded operations.
For example, a collar incident to an input can supply this length
from its input offset. We require the lengths to be available
simultaneously, locally uniformly for a family. This matters when
two input rims are sewn to one another. With no output rims take
the scalar space at $r=0$ and the zero space at $r>0$.

\begin{corollary}\label{modespace:trace}
Such a map with positive length on every input rim acts in trace
class from $\cH_k^a$ to the output Hilbert space. For analytic
families as in Theorem~\ref{modespace:variation} the dependence is
analytic in trace norm. The smooth windows on positive internal
edges converge in trace norm, also after any fixed mixed parameter
derivatives, with the estimate \eqref{modespace:window} in that
norm. This includes simultaneous shifts with strictly positive
lengths and independent twists at all rims.
\end{corollary}

\begin{proof}
Locally choose $h>0$ so that $2h$ can be removed at each input
rim with some positive length left. If the output has $k'$ rims,
denote the shortened Banach map by $T_0(p)$ and its output
inclusion by $j_{k'}$. The required extension is
\begin{equation}\label{modespace:tracefactor}
              j_{k'}\, T_0(p)\, S(h\id)\, A_{k,h}.
\end{equation}
Indeed it agrees with the graph on ordinary inputs. The middle
shift is nuclear on $\mathcal B_k^a$ by Section~\ref{sec:analytic}.
If its representation is $\sum_l y_l f_l$ with summable products
of norms, then \eqref{modespace:tracefactor} is the sum of
Hilbert space rank-one maps
$(j_{k'}T_0(p)y_l)(f_l A_{k,h})$. In particular,
\[
 \|j_{k'}T_0(p) S(h\id) A_{k,h}\|_1
 \le \|j_{k'}\|\,\|T_0(p)\|\,\|S(h\id)\|_{\rm nuc}\,\|A_{k,h}\| .
\]
The shortened map is analytic in operator norm by the bounded
products and closures and Theorem~\ref{modespace:variation}.
The display therefore gives trace-norm analyticity.

For each window use a fixed positive part of its edge left in
$T_0(p)$, reducing $h$ first if necessary. The translation identity
in the proof of Theorem~\ref{modespace:variation} keeps the full
length polynomial, including both reserved shifts whenever the
edge passes through them. The same telescoping proof with the
input in the Banach unit ball gives \eqref{modespace:window}
in operator norm for $T_0$. The two rightmost maps in
\eqref{modespace:tracefactor} are fixed, so the trace estimate
gives the assertion for all the stated derivatives.
\end{proof}

Compositions with these clearances respect geometric sewing since
they agree on dense ordinary diagrams. The Banach products also
act on several Hilbert inputs if each is first returned by
\eqref{modespace:maps}. This gives bounded multilinear maps with
the corresponding shifts. The trace-class assertion concerns one
joint input. For a single-rim insertion with untouched spectators
the bound of Section~\ref{sec:analytic} applies in Banach norm.
The Hilbert space return requires a shift on every input rim.
The construction requires neither reflection positivity nor a
tensor product description of the joint spaces. It gives no
identification of their completed norms with a prescribed Hilbert
norm or of physical handle closure with a one-circle operator trace.
\section{Sewing from observations on separate caps}\label{sec:observe}

Consider two spheres with one mark and one free rim each. Suppose we
want the marks to form one block after sewing the rims together.
Capping the spheres separately and asking for that block gives zero,
since the marks lie on different components. Sewing the rims together
gives a positive two-point density. This is the limiting pair in
\cite[\S9.4]{Hidden}. The one-rim operator there carries every
shared name through the sewing and keeps the private demand on
the pair. For these two spheres that operator is zero. On connected
spheres the corresponding obstruction concerns continuous recovery
of the closure. On the span of their projections to a fixed joint
block it holds even for algebraic recovery
\cite[Theorem~9.3]{Hidden}.

We keep the two marks available separately. For example, if $u,v$
are the marks and $d_1,d_2$ are labels in the respective caps, we
can read the partition
$\{\{u,d_1\},\{v,d_2\}\}$. Joining $d_1$ and $d_2$ and then
forgetting them gives the desired pair. We will recover a sewing by
a signed average of operations of this kind. The labels will be
wired disks, and we will also condition on local crossings in each
cap. The argument leaves open what can be recovered using point
probes alone.

\subsection{The observations and the closure bound}

Fix a list $I$ of $m$ ordinary framed marks. Let $X$ be a possibly
disconnected closed normalization with these marks and $k$ ordered
free rims. Use mutually disjoint unit chart disks with room to spare,
clear of the marks, and positive offsets $a_i$ and angles $u_i$.
We prescribe no partition of $I$. At rim $i$ sew on a separate
sphere with one sewing disk, offset $b_i>0$ and angle $v_i$, using
\[
 z_i y_i=\exp\big(-a_i-b_i+\ii(u_i+v_i)\big).
\]
Here $z_i,y_i$ are the two sewing coordinates. In a regular annular
chart of the cap away from its sewing disk we allow the following
observations, with compact support in the chart. We use univalent
developments on a neighborhood of each such support, leaving a
positive margin around it.

\begin{enumerate}[leftmargin=*,label=(\roman*)]
\item Choose a finite list of continuity quads, that is, quads whose
crossing indicators are almost surely continuous at the limiting
field. Specify an atom $A_i$ of their crossing bits of positive
probability. We condition on this atom. The empty list gives the
unconditional observation.
\item Choose finitely many round disks, called terminals, with
independent radii uniform on intervals of positive length. Their
closures stay mutually separated and inside the chart with a fixed
margin throughout the intervals. Each disk has a distinct label.
After reading the quad bits, identify all open sites in each disk
with its label. An empty disk gives an isolated label.
\end{enumerate}

The radii are independent of the sites. There is no wiring between
disks. Write $\mathbf c$ for the list of caps with these choices and
$T$ for the set of their terminal labels. Let $O(X)_{\mathbf c}$ be
the measure on exact partitions of $I\cup T$ obtained by averaging
over the radii and discarding partitions with a singleton in $I$.
A terminal may be a singleton. More explicitly, write $\Sigma$ for
the wired partition and extend a test $F$ by zero at any ordinary
singleton. In the notation of \cite[Theorem~A.1]{Surface}, put
$x=5/48$, let $\zeta_l$ be the frame at mark $l$ and $h_l$ its
limiting planar development. Then
\begin{equation}\label{observe:law}
 O(X)_{\mathbf c}(F)
 =\left(\prod_{l\in I}|(dh_l/d\zeta_l)(l)|^x\right)
 \lim_{\delta\downarrow0}
 \frac{\mathbb E_\delta[F(\Sigma)\prod_i\id_{A_i}]}
      {\pi_\delta(1)^m\prod_i\mathbb P_\delta(A_i)} .
\end{equation}
Here $\delta$ is the mesh and $\pi_\delta(1)$ is the whole-plane
one-arm probability from a site to radius one. The quad events on
the different caps are independent before the connectivity test.
There is no point normalization for the terminals.

On arrays $v$ in the complex span of the $O(X)$ use
\begin{equation}\label{observe:norm}
 |v|_0=\sup_{\mathbf c}\sum_{\sigma}|v_{\mathbf c}(\sigma)|
       =\sup_{\mathbf c,\,|F|\le1}|v_{\mathbf c}(F)|.
\end{equation}
For $k=0$ the array consists just of the exact masses on $I$.
Call all caps at rims other than the pair being sewn spectator caps.

\begin{theorem}[Closure from separate caps]\label{observe:closure}
The observations \eqref{observe:law} exist intrinsically for critical
triangular site percolation. For $d>0$, $t\ge d$ and any twist
$\theta$, sewing two distinct rims by
\begin{equation}\label{observe:sew}
 z_i z_j=\exp\big(-a_i-a_j-t+\ii(u_i+u_j+\theta)\big)
\end{equation}
induces a linear map $C_{ij}(t,\theta)$ on observed arrays, with
\[
 |C_{ij}(t,\theta)v|_0\le C_d|v|_0 .
\]
The constant is independent of the surfaces, $k$, $m$ and all
spectator tests. For any fixed spectator caps and test $|F|\le1$,
the output evaluation can be approximated to arbitrary accuracy
simultaneously on any finite list of inputs by linear combinations of
input evaluations. These keep the spectator caps, use separate caps
at $i,j$ and tests of modulus at most one, and have sum of absolute
coefficients at most $C_d$.

Disjoint union on disjoint mark lists is contractive bilinear. Rim
shifts $S_i(s,\phi)$ for $s\ge0$ are contractions. These operations,
relabelings and the indicated closures extend to the completions
for \eqref{observe:norm} and obey the identities of physical gluing
with positive extra lengths. In particular they recover the closed
densities on finite sewing graphs.
\end{theorem}

The uniformity in the spectator caps comes from inverting a
probability law on the components crossing two bands. We can do so
before applying any test to the marked partition. We first make
precise which tests pass to the continuum.

\subsection{Wired disks and ordinary marks}

\begin{lemma}\label{observe:convergence}
Formula \eqref{observe:law} also applies with the same decorations
in finitely many disjoint regular chart regions of an exterior.
The regions avoid the sewing disks and disjoint ordinary mark boxes
of frame radii $l_u$, $u\in I$. With these margins the measures
vary continuously under smooth changes of the sewing parameters,
and their mass is bounded by
\begin{equation}\label{observe:cost}
 D_X=A^m\prod_{u\in I}l_u^{-x}
\end{equation}
for an absolute constant $A$. In particular $|O(X)|_0\le D_X$
with mark boxes chosen on $X$.
\end{lemma}

\begin{proof}
We use the graph and calibration arguments of
\cite[Appendix~A]{Surface} and the annular observation argument of
\cite[\S4.3]{Disk}. It will be important that we can also multiply
the tests by bounded variables read in bands away from the mark
boxes, along a joint subsequential limit with the chart fields.

\paragraph{First keep every disk at positive radius.}
Replace the ordinary marks temporarily by wired disks. For each pair
of disks ask for an ordinary open path between their open sites,
before doing any wiring. The transitive closure of the successful
pairs gives the entire wired partition. Indeed a path using several
wires decomposes at the wires into ordinary paths, and a wire joins
the two contacts at each intermediate disk.

Here is the approximation for an individual pair. Increase or
decrease the radii by a common multiplier within the available
slack. Between a smaller and a larger choice draw intermediate
circles. We may remove small neighborhoods of finitely many exceptional
points at arbitrarily small absolute cost. Around each point use
successive independent trials for a separating closed circuit away
from all disks, as in \cite[\S A.2]{Surface}. We work on the remaining
compact core with a regular buffer.

Use the finite graph of \cite[Lemmas~A.5 and A.6]{Surface} with
nodes on the intermediate circles as well as the edges of a fine
triangulation. The construction uses the interior network tests of
Garban, Pete and Schramm
\cite[Definitions~3.2, 6.6--6.8 and Proposition~6.9]{GPSnc}.
It applies to the fixed finite family of smooth circles here. At
fixed small chart scale $h$, take spacing of order $r\ll h$ on
these curves. The number of nodes is still $O_h(1/r)$. A path
between the smaller disks crosses both intermediate circles. Cutting
it into pieces of scale $h$ at triangulation edges and rounding the
cuts to nodes gives a graph connection. In the other direction
incident witnesses at a node reach within $O(r)$ of it and extend
to scale comparable to $h$. Failure of a local join requires four
alternating arms and costs $o_h(r)$ per node in mesh limsup
\cite[Assumption~1.1, (1.3) and Appendix~B]{SS}. Hence outside
arbitrarily small error the witnesses along any graph walk join
simultaneously. The two endpoints lie inside the larger disks when
$r$ is small enough. We compare by paths in this graph before
identifying any terminals.

Thus the upper limiting probability at the smaller size is at most
the lower limiting probability at the larger size. The graph tests
converge jointly with the chart fields and are measurable in the
limiting fields. This comparison works across presentations by the
common field construction of \cite[Lemma~A.5]{Surface}, using the
planar field law of \cite[\S2.3]{GPSpiv}. Along each scaling ray the
monotone envelopes agree except at countably many multipliers.
At a common continuity point take the given disks as the larger ones
and approach from below. The intermediate graph then approximates
the desired indicator in probability, since the probability gap
tends to zero. Fubini along the rays gives this conclusion for almost
every radius vector. Take all pairs, then the transitive closure.

This proves joint convergence with any fixed list of continuity
quad bits and, along a joint field limit, with bounded auxiliary
coordinates. For the latter assertion one first keeps a finite
graph fixed. Its limiting tests are field functions, so the joint
limit with any such coordinates is determined by their joint limit
with the fields. The errors in probability then suffice by boundedness.
We can integrate the terminal radii by bounded convergence, leaving
a full-measure set of choices for the temporary radii. Smoothly moving
charts give the same comparison. The intermediate circles and endpoint
margins persist under small perturbations, and one uses the moving
developments of \cite[Lemma~A.5 and Proposition~A.8]{Surface}.
In detail, prescribe the buffered observation patches along with
the mark charts in \cite[Lemma~2.1]{Surface}. Continue the resulting
meromorphic map with its pole divisor as in that proposition.
Smooth convergence on the buffered patches keeps the smaller
observation supports clear of critical points and corner preimages.
This also gives convergence as the chart approximation in
\cite[Lemma~2.1]{Surface} is removed.

\paragraph{Return to ordinary sites.}
Take the temporary radius $s_u$ in the planar development used for
calibration, centered at the approximating vertex. Keep the frame
factor in \eqref{observe:law}. For a disk use the whole-plane
disk-to-radius-one arm probability $A_\delta(s_u,1)$ in place of
$\pi_\delta(1)$. Choose generic $s_u$ so that these probabilities
have positive limits $p_1(s_u)$ by \cite[Lemma~A.4]{Surface}.

At one mark write $s=s_u$. Search from outside for a surrounding open
circuit between radii $s^{2/3}$ and $s^{1/3}$ in its box. The failure
probability is $O(s^c)$ for some $c>0$, and success leaves a fresh
interior \cite[Lemma~A.2]{Surface}. On success at all marks expose
the exterior, including the wired terminals. Any contributing site
or disk must attach to its circuit. Once all attach the partition
is the one on the circuits and terminals, since a detour through a
circuit interior can be replaced along the circuit. For each such
circuit $U$, let $H(B,U)$ denote attachment from a set $B$, with
the circuit open. In the fresh interior at the vertex $o$ we have
\[
 \frac{\mathbb P(H(B(o,s),U))}{A_\delta(s,1)}
 =
 \frac{\mathbb P(H(\{o\},U))}{\pi_\delta(1)}
 \big(1+O(s^c)\big)
\]
after decreasing $c$ if necessary. This is
\cite[Lemma~A.3]{Surface} with $R=s^{3/4}$, since
$s\ll R\ll s^{2/3}$. The comparisons multiply over the independent
interiors.

To bound the cost of failure, take absolute values and retain only
the necessary short arms out of the mark neighborhoods. They are
increasing, while absence of a surrounding open circuit is decreasing.
Harris's inequality, fixed-ratio extension and the center ratios of
\cite[Lemma~A.4]{Surface} give normalized error
$O_X(\sum_u s_u^c)$ in mesh limsup for unit tests, for disks as well
as sites. The conditioning events are independent of these local
tests, so their probabilities cancel. A bounded auxiliary variable
costs at most its fixed bound in this argument. Consequently we can
take the limits at fixed generic radii and then let the temporary
radii tend to zero. For a moving family the boxes can be chosen with
common clearance and the same comparisons hold locally uniformly.

For clarity, changing development by local dilation $q>0$ brackets
a transported disk of radius $s$ between radii $qs(1\pm o(1))$.
The disk comparison in \cite[\S A.3]{Surface} applies with all
terminal wires left in the exterior. On successful searches the
exterior partition is fixed and only the attachment probabilities
change. The two disk divisors relative to the original one tend
to $q^x$ by $p_1(qs)/p_1(s)\to q^x$ and monotonicity. The reciprocal
factor in the normalized mass therefore cancels the change of the
frame factor in \eqref{observe:law}. This proves intrinsic convergence.

Finally, every surviving ordinary mark needs an arm to a fixed
fraction of its own frame radius $l_u$. The boxes can be developed
in the prescribed frames up to arbitrarily small chart error by
\cite[Lemma~2.1]{Surface}. Their arm events are independent of each
other and of the conditioning bits. Applying the center ratio at
each box gives \eqref{observe:cost} with the same $A$ for all the
observations.
\end{proof}

\subsection{A signed law on the crossing components}

Fix the spectator caps and a test $F$ of modulus at most one on
$I$ and their terminal labels. Denote this label set by $J$.
Take a finite list of input surfaces with these same ordinary
labels. We first work on the common meshes of
\cite[Lemma~2.1 and \S5.1]{Surface}, taking the mesh limit before
removing the error in the charts.

\paragraph{Two fillings of the same ends.}
At each of $i,j$ rescale to the shifted rim by
$w_l=\exp(a_l-\ii u_l)z_l$ for $l=i,j$. The bridge left to insert
has equation
\[
 w_iw_j=\exp(-t+\ii\theta).
\]
In the depth coordinate $-\log|w_l|$ put an observed band $W_l$
and a second band $B_l$ at the respective intervals
\[
 [2d/10,3d/10],\qquad [4d/10,4.5d/10].
\]
Both end regions fit strictly before the midpoint even for $t=d$.
The second choice of filling consists of two separate round caps.
Take a common offset $0<b<d/10$ and angle zero on each and set
$y_l=e^{-b}/w_l$ on its sphere. Both bands lie outside the unit
$y_l$ disk. We use $w_l$ itself for the annular observation chart
on that cap. In particular round disks and uniform radius intervals
specified below are taken in $w_l$.

Match the meshes with slack through the two bands at each end,
cutting for instance at depth $d/10$. The two ends use separate
developments, even when they lie on the same connected piece.
The rescaling gives identical observed regions for the entire
input list. Give the two experiments the same grids and laws there
and couple them to use the same sites up through $B_i,B_j$.
The exterior with the spectator caps is unchanged. The remaining
samples on the two round caps are independent.

Reveal the complete configurations $W=(W_i,W_j)$ in the observed
bands. The frontier of a band on either side consists of the sites
adjacent to the next region. Order the open components of each band
that touch both its frontiers by a fixed grid rule. These are the
\emph{ports}. Let
$D=D_i\sqcup D_j$ be their label set, $p=|D|$. As in Gandolfi's
factorization through transmitting components
\cite[Proposition~5.3 through Theorem~5.5]{Gand} and
\cite[\S5.1]{Surface}, keep the bands on both sides, with incident
edges on the appropriate side. From the exterior including the
bands obtain a partition $P$ of $J\cup D$. From the filling including
the bands obtain a partition of $D$, with conditional law $\mu$
for the bridge and $\nu$ for the two caps. Given $W$, each filling
is independent of the exterior, which carries all ordinary mark
factors and spectator weights. A component meeting only one frontier
affects just that side. Every passage between the sides uses a
port. Consequently the join of the two partitions, followed by
restriction to $J$, gives the global answer even for paths returning
through the bands many times. We extend partitions by singletons
when enlarging the label set.

\begin{lemma}\label{observe:inverse}
For all sufficiently fine meshes there is a signed measure
$\gamma_W$ on partitions of $D$ such that, for convolution $*$ by
join,
\begin{equation}\label{observe:costinverse}
 \nu*\gamma_W=\mu,\qquad
 \|\gamma_W\|_1\le c_d^{-1}\Bell(p)^2p! .
\end{equation}
Its coefficients are common to the input list and independent of
the observations on the spectator caps.
\end{lemma}

\begin{proof}
Order the partitions by refinement, from fine to coarse. For a
measure $\lambda$ put
$\widehat\lambda(\eta)=\sum_{Q\le\eta}\lambda(Q)$.
These coordinates multiply under $*$ because
$Q\vee Q'\le\eta$ means that both $Q,Q'$ refine $\eta$. This is
the incidence factorization for joins
\cite[Theorem~3.1 and Remark~3.1]{Join}. We use the comparison of
conditional probabilities in \cite[\S4.1]{Disk} on the port set
alone.

Closing all sites on the next layer on the filling side of the
observed bands keeps the ports distinct, so
$\widehat\nu(\eta)>0$. In the common part of the fillings, up to
and including both $B_l$, let $E_\eta$ be the event that every
join made so far refines $\eta$. Then
\[
 \widehat\mu(\eta)\le\mathbb P(E_\eta\mid W),\qquad
 \widehat\nu(\eta)\ge c_d\,\mathbb P(E_\eta\mid W).
\]
Indeed, closed circuits separating the rims in both $B_l$ prevent
any later joins in the caps. The two circuit events and $E_\eta$
are decreasing in the fresh sites. Harris's inequality and the
Russo--Seymour--Welsh bounds give the lower estimate with $c_d>0$.

Set $\widehat\gamma_W=\widehat\mu/\widehat\nu$. For $\eta\le Q$
write $s_U$ for the number of $\eta$-blocks in a block $U$ of $Q$.
Inversion gives
\[
 \gamma_W(Q)=
 \sum_{\eta\le Q}
 \frac{\widehat\mu(\eta)}{\widehat\nu(\eta)}
 \prod_{U\in Q}(-1)^{s_U-1}(s_U-1)! .
\]
The product is the M\"obius coefficient, since summing over
intermediate partitions sums permutation signs by cycles within
each block. The sum vanishes unless every $s_U=1$. The absolute
product is at most $p!$, so summing over $Q,\eta$ proves
\eqref{observe:costinverse}. For $p=0$ the single empty partition
has weight one.
\end{proof}

In the experiment with separate fillings keep the partition $L$ on
$J\cup D$, including the port labels. For each $Q$ put
\begin{equation}\label{observe:join}
 F_Q(L)=F\big((L\vee Q)|_J\big).
\end{equation}
The conditional answer for the bridge equals the conditional
expectation with separate fillings of
\begin{equation}\label{observe:table}
 \sum_Q\gamma_W(Q)F_Q(L).
\end{equation}
Indeed, with $P$ fixed one first joins its partition with one of law
$\nu$, then averages the further join by $\gamma_W$. Associativity
and \eqref{observe:costinverse} give the law for the bridge. If an
ordinary mark is isolated in $L$, joining on $D$ cannot attach it,
so every $F_Q$ vanishes there. This explains why it suffices to
retain only the partitions used in \eqref{observe:law}. The cost
of \eqref{observe:table} involves no count of partitions of $J$.

\subsection{Replacing the ports by terminal disks}

We now turn \eqref{observe:table} into linear combinations of the
observations. We do this for the fixed list of inputs and spectator
test. All estimates on mesh quantities below apply in the successive
mesh and chart limits.

By the crossing estimate \cite[(4.1)]{Surface}, following
Aizenman \cite[\S3]{Aiz}, each observed band has a Gaussian tail
for its number of ports. The same holds for $p$ by a union bound.
Since $\log(\Bell(p)^2p!)=O((p+1)\log(p+2))$, we have
\begin{equation}\label{observe:tail}
 \mathbb E\|\gamma_W\|_1\le C_d,\qquad
 \mathbb E\big[\id_{\{p>K\}}\|\gamma_W\|_1\big]
 \le C_d\exp(-c_d K^2).
\end{equation}
For any $X$ in the list, discarding these large counts costs at
most the latter bound times $D_X$. A contributing mark must send
a short arm in its own box, and the boxes, spectator atoms and
observed bands use independent regions. This estimate takes
absolute values before any conditioning on the exact partition.

Fix $K$. Apply \cite[Lemma~4.2]{Disk} separately within $W_i,W_j$.
For arbitrarily small failure probability in mesh limsup there are
finite lists of disk arrangements giving a separate disk for every
port on success. For each assigned disk the port contains two
circuits about its center joined in the band, one strictly inside
the disk and one strictly outside. The certificates have slack
over a positive interval of radii. This part of the lemma uses
only the band configuration. Choose the first successful assignment
in a fixed order, including the order matching its disks to the
ports. The outer circuits for distinct ports can neither meet nor
nest, since the ports extend beyond the small neighborhoods used
for the circuits.

The replacement works on the entire surface. The inner circuit gives
contact with the assigned port. A route from a wired disk to any
other terminal or ordinary mark must cross its outer circuit.
Excursions through that disk can be replaced by paths on the outer
circuit, which belongs to the same port. The disjoint outer circuits
allow these replacements at every disk, including for routes that
also use wires on spectator caps. Thus the observed partition on
$J$ and the disk labels is exactly $L$ with the indicated relabeling.
This holds throughout the chosen radius intervals, so we take
independent uniform radii there. At fixed $K$ the cost of failed
assignments is bounded by $D_X$ times the failure probability
times the maximum in \eqref{observe:costinverse} for $p\le K$.

\subsection{Conditioning on the two fields}

Write $a$ for an ordered pair of successful assignments with
$p\le K$ and let $Q$ range over the partitions of its disk labels.
Retain the finitely many coordinates
\[
 G_{a,Q}=\id_{\{\text{chosen assignment is }a,\ p\le K\}}
          \gamma_W(Q),
\]
understood as zero off the indicated event. These quantities are
bounded functions of $W$ alone. Their sum of absolute values is at
most $\|\gamma_W\|_1$ since only one assignment is used.

Take a joint subsequential limit of these coordinates with the
chart fields in the separate-cap experiments for the whole list.
The band fields are common. One can take compact internal
restrictions along an exhaustion, using the compact field spaces
and restriction theorem of Schramm and Smirnov
\cite[Theorem~1.13 and Corollary~5.2]{SS} as in
\cite[\S4.3]{Disk}. Denote the two limiting band fields by
$\mathcal W_i,\mathcal W_j$, and with $G_{a,Q}^*$ the limiting
coordinates set
\[
 H_{a,Q}=\mathbb E[G_{a,Q}^*\mid\mathcal W_i,\mathcal W_j].
\]
For every input this is also the conditional mean given its full
field. In fact the coordinates together with both band fields are
independent of the complementary interior restrictions, first on
compact subregions by disjointness of mesh sites, then by exhaustion.
The band and complementary restrictions determine the full field
by factorization across the smooth circles
\cite[Theorem~1.19]{SS}, applied in regular charts as in
\cite[Lemma~A.5]{Surface}. Independent auxiliary radii do not
change the conditional mean. The same $H_{a,Q}$ therefore works
on every input in the list.

For fixed generic temporary disks in the mark boxes the global
partition with the assigned terminals is a function of these
fields and the radii by Lemma~\ref{observe:convergence}. Hence we
can replace $G_{a,Q}^*$ by $H_{a,Q}$ in the expectation against
$F_Q$ and the spectator atoms. The calibration in that lemma
applies with the fixed bound on the coordinates before the
temporary disks shrink. We have used no convergence of conditional
lattice laws at a prescribed limiting field.

\begin{proof}[Conclusion of the proof of Theorem~\ref{observe:closure}]
In each band take an increasing sequence of finite algebras of
continuity quad bits generating its field up to null sets. A
countable dense family of quads with generic sides suffices
\cite[Corollary~5.2]{SS}. Approximate all $H_{a,Q}$ by their
conditional expectations $H_{a,Q}^{(n)}$ on the products of the
two finite algebras. These converge in $L^1$.

We detail why the approximation error stays small after point
normalization. For any coordinate difference $\Delta$ the absolute
cost on $X$ is bounded by
\begin{equation}\label{observe:error}
 D_X\,\mathbb E|\Delta|.
\end{equation}
Indeed, a contributing temporary disk of radius $s$ must connect
out of a fixed neighborhood in its own mark box. Inside that box
one may test by a finite network between nets near radii $2s$
and $u/2$, where $u$ is a smaller fixed box radius in the
development. Such a test is necessary and implies an arm between
$3s$ and $u/3$, leaving slack for rounding, as in
\cite[\S4.3]{Disk}. Use nearby continuity radii if needed.
Dividing its probability by $p_1(s)$ costs at most a constant
times $u^{-x}$ in the shrinking limit by
\cite[Lemma~A.4]{Surface}. The tests in these boxes are independent
of one another, the two band fields and the spectator atoms.
Those atom probabilities cancel their divisors. Using developments
approximating the mark frames and taking $A$ in
\eqref{observe:cost} sufficiently large gives \eqref{observe:error}
through the shrinking limit. Summing the errors over the fixed
finite list of coordinates is thus legitimate.

For each product atom $A_i\times A_j$ of positive probability use
the two caps with the assigned terminals and these separate
conditioning events. Keep the spectators and apply $F_Q$ of
\eqref{observe:join} to the observed partition. Since
\eqref{observe:law} divides by the atom probabilities, the
coefficient of this input evaluation is
\[
 \mathbb P(A_i)\mathbb P(A_j)\,
 H_{a,Q}^{(n)}(A_i\times A_j),
\]
where the last factor is the constant value on the atom. The two
band fields are independent, though $H_{a,Q}$ may depend jointly
on them. By conditional Jensen twice, the total absolute cost is
\[
 \sum_{a,Q}\mathbb E|H_{a,Q}^{(n)}|
 \le \mathbb E\sum_{a,Q}|G_{a,Q}^*|
 \le C_d .
\]
The last inequality follows from \eqref{observe:tail} by convergence
in law of the finite list of uniformly bounded coordinates. It holds
uniformly in the cutoff, assignments and algebras.

First choose the count cutoff, then the assignment tolerance, then
the finite algebras. The preceding bounds make the error arbitrarily
small for all inputs in the list. The coefficients use only the
law of the two ends and the bridge, with the same choices for that
list. The output limit is independent of the preparations and
subsequences since it equals the physical sewing
\eqref{observe:sew}.

In particular, given a linear combination
$\xi=\sum_X \xi_X O(X)$, the discarded errors are charged to
$\sum_X|\xi_X|D_X$, which is finite. Each retained linear combination
of evaluations on $\xi$ costs at most $C_d|\xi|_0$. Let the errors
tend to zero for the chosen spectator caps and $F$ and only then
take their supremum. We obtain
\begin{equation}\label{observe:bound}
 |C_{ij}(t,\theta)\xi|_0\le C_d|\xi|_0,\qquad t\ge d>0 .
\end{equation}
This also shows that every linear relation among input arrays
survives closure.

Before closure, disjoint union gives the product of the two
observed measures, supported on partitions having no blocks across
the factors. Discarding ordinary singletons commutes with this
product. The total variation estimate gives contractivity on the
two spans. Increasing a rim offset by $s\ge0$ and its angle by
$\phi$ amounts to making the same changes on its cap, so the shifts
are contractions. Relabeling acts isometrically. The physical
identities hold on ordinary inputs, in particular
\[
 C_{ij}(t,\theta) S_i(s,\phi)
 =C_{ij}(t+s,\theta+\phi)
 =C_{ij}(t,\theta) S_j(s,\phi).
\]
Closures of disjoint pairs commute up to relabeling. By the bounds,
all these identities pass to the completions. For a finite sewing
graph split each positive edge length into two positive offsets and
a positive remaining length. Take the disjoint union of the pieces,
close the indicated pairs in any order and read the required entry
on $I$ at zero rims. This gives the physical density also when both
ends of an edge lie on the same piece.
\end{proof}

Section~\ref{sec:partial} strengthens the norm using the same cap
observations and constructs the trace on finite joint blocks.
\section{A partial trace in separate cap coordinates}\label{sec:partial}

A block of the observed partition can meet any subset of the caps.
For example, with two rims a mark may meet the first cap and a
second mark the other, in two different blocks. Closing the rims
can join the marks. We will retain such entries even when the
desired output asks for a single block. The cost of doing this at
bounded radial orders is controlled by the rank for \emph{one}
circle, with an allowance for the ways in which the blocks meet
the caps.

Keep the notation of Section~\ref{sec:observe}. Let $I$ be the list
of $m$ ordinary marks. We start with the complex span of the arrays
$\mathcal O(X)$ of separate cap observations at $k$ ordered rims,
with every allowed exact partition recorded. We call these the
ordinary arrays, allowing all the cap decorations of
Section~\ref{sec:observe} in their evaluations. Write $|\cdot|_0$
for the supremum of the variation norms over the cap choices.
An evaluation against a function of modulus at most one on the
partitions always extends by zero on ordinary singletons.

Use the smooth multipliers $m_n$ of \cite[(7.8)]{Disk} and
\cite[\S8.3]{Sewing}, $n\ge256$. A window $P_n$ in a length
$\tau$ and twist $\theta$ acts on the radial coefficients by
\begin{equation}\label{partial:jet}
 e^{-\lambda\tau+\ii\ell\theta}\tau^p
 \ \longmapsto\
 e^{\ii\ell\theta}(-\partial_\lambda)^p
       [e^{-\lambda\tau}m_n(\lambda)] .
\end{equation}
On the nonnegative ray the multiplier is one through
$\lfloor n/\log^2 n\rfloor-2$ and zero from $2n$ onwards, with all
positive derivatives zero in both regions. Write $T_{i,n}(s,\phi)$
for this window on the shift $S_i(s,\phi)$ of rim $i$.

\begin{theorem}[Partial trace from observed caps]\label{partial:theorem}
There is a norm $\|\cdot\|\ge|\cdot|_0$ on the ordinary arrays
defined by their separate observations. These observations
separate points of its completion $\mathscr A(k,I)$. Disjoint
union for disjoint lists is contractive bilinear and permutations
act isometrically. The single-rim shifts are strongly continuous
contractions. For $t\ge d>0$ the closure
\[
 C_{ij}(t,\theta)\colon\mathscr A(k,I)\longrightarrow
                       \mathscr A(k-2,I)
\]
has norm at most $C_d$. Uniformly for these lengths and all twists,
\begin{equation}\label{partial:windows}
 \begin{aligned}
 \|S_i(t,\theta)-T_{i,n}(t,\theta)\|
       &\le C_d e^{-c_d n/\log n},\\
 \|C_{ij}(t,\theta)-C_{ij}(d/2,0)T_{i,n}(t-d/2,\theta)\|
       &\le C_d e^{-c_d n/\log n}.
 \end{aligned}
\end{equation}

For $k\ge1$ the shifts on each joint block have the form
$S_i(s,\phi)=e^{-\lambda_i s+\ii\ell_i\phi}e^{-sN_i}$ with
$\lambda_i\ge0$, $\ell_i\in\Z$ and commuting nilpotents $N_i$.
The blocks span densely. The sum through $\lambda_i\le L$
at every rim embeds into a sum of tensor products of single-cap
function spaces of total dimension at most
\begin{equation}\label{partial:dimension}
 \Bell(m)\,2^{km}(1+R_L)^{2^k}D_L^k,
 \qquad
 \begin{aligned}
 R_L&=O(\sqrt{1+L}),\\
 \log(1+D_L)&=O(\sqrt{1+L}\log^2(2+L)).
 \end{aligned}
\end{equation}
Here $R_L$ bounds the shared count and $D_L$ the translated
one-circle rank over all counts. For fixed $k,m$ the simultaneous
shifts at $t_i\ge d>0$ are nuclear. The products of their windows
converge in nuclear norm uniformly in these parameters as
$\min_i n_i\to\infty$.

On the finite joint blocks the closure kills unequal labels at
$i,j$. For equal labels it is given by propagation on either rim
followed by a unique linear partial trace on the physical subspace
of these coordinates. The trace identifies the two nilpotents.
Closing in any order with positive extra lengths gives the
physical partition law of the resulting graph.
\end{theorem}

We prove the theorem in stages. Rank will use the exact partition
at a cut. Norm estimates require uniformity in a test of the
entire partition, since summing entrywise errors could cost a
factor growing with the number of terminals.

\subsection{Two estimates for one active circle}

Allow the local decorations of Section~\ref{sec:observe} in
disjoint regions of either side of a cut, away from the reserved
sewing disks and the ordinary mark boxes. For a piece $X$ put
$D_X=\prod_{b\in I_X}(A l_b^{-5/48})$, with $l_b$ the box radius
in the prescribed frame and $A$ an absolute constant chosen
sufficiently large. Products of these costs will be denoted by
$D$. The terminal disks incur no factor in $D$.

\paragraph{Rank for prescribed entries.}
In the matrix of \cite[Proposition~4.1]{Surface} prescribe the
partition on each side and number the blocks meeting both sides
by $r$ common names. Each shared block has at least one label
on each side. A private singleton is allowed exactly for a wired
terminal. Set entries with mismatched counts to zero. We explain
why the proof there gives the same estimates in this matrix.

Use the whole bands of \cite[\S\S4.1 and 5]{Gand} and the
connectivity record of \cite[\S4.1]{Surface}, following
\cite[Appendix~A.1]{JS}. All the colors, atom tests, radii and
wires of a side can be read there before its end test. In
particular the wires have acted on its own connectivity before
passing to a fresh layer. Given its colors and $p$ transmitting
components, the layer needs only their partition through the
past, the flags of classes with labels, the partition of those
flags by required equality and the ordering of the shared
demands. Reject a merger of different demands. A disappearing
flagged class must already contain its entire private demand,
a rule which also admits an isolated private wired terminal.
These checks are made before forgetting classes. At the final
end the column forms the full join and checks the remaining
demands. Thus the number of records at the given colors is still
bounded by
\[
 \Bell(p)^2\,2^p\sum_{r=0}^p(p)_r ,
 \qquad (p)_r=p!/(p-r)! .
\]
The fresh gap kernel relative to layer law times record counting
measure is bounded by one. For the end bounds every ordinary
mark needs an arm in its own box. These boxes, all atom regions
and the fresh layers are disjoint, so the atom probabilities
cancel their conditioning divisors and the independent arms
give the costs above by \cite[Lemma~A.4]{Surface}. The auxiliary
radii are averaged with probability measures.

Consequently the same Hilbert--Schmidt bound $B_{h,1}$ applies
at step $h$ and so does the determinant estimate of
\cite[\S4.1]{Surface}. Continuity for fixed decorations follows
from Section~\ref{sec:observe}. The passage from determinants
to a common finite list through each order in that proposition
uses just these bounds, continuity and the availability of
translated rows and columns. In particular the rank $D_L$ of
the translated truncation through real order $L$ satisfies
\begin{equation}\label{partial:rank}
 D_L\le B_{h,1}^2 e^{2hL}.
\end{equation}
The bound counts all sectors together. For the offset convention
in that proposition one can first increase each offset by $\log 2$.
On the finite list of exponential polynomials, undoing a fixed
translation is a linear combination of positive translations.
Indeed translation is invertible there and its inverse is a
polynomial in the translation by the characteristic equation.
Thus returning to arbitrary positive offsets preserves the bound.

Distinct shared demands need distinct transmissions in each
fresh layer. The quadratic crossing estimate of
\cite[\S4.1]{Surface}, following \cite[\S3]{Aiz}, applied
independently in steps of length one, bounds the real orders
below by $c r^2-C$. This gives $R_L$ in
\eqref{partial:dimension}. The thin-band estimate in the proof
of \cite[Lemma~8.4]{Hidden} depends only on the displayed record
count and the fresh colors. It gives
$\log B_{h,1}\le C h^{-1}\log^2(2/h)$ for $0<h\le1$.
Take $h=(1+L)^{-1/2}$ in \eqref{partial:rank}.
The order-zero term is the capped value. Indeed, couple the
long sewing to separate fillings up to many disjoint annuli of
fixed ratio on each end. A closed circuit at each end shields
the exterior. The probability of failure decays geometrically
in the number of trials by independence and RSW, independently
of the atom and arm costs. Any fixed number of trials fits
eventually. Uniqueness of the expansion then leaves only a
constant at real order zero.

\paragraph{Variation for arbitrary tests.}
For an active edge of a graph put every label and the whole
test $F$, $|F|\le1$, in the column. Use the unmarked sphere
with coordinates $z,4/z$ for the row as in
\cite[\S4.2]{Surface}. Both auxiliary sewings have parameter
$\tfrac14 e^{-T+\ii\psi}$, hence the eliminated edge has
parameter $e^{-2T+2\ii\psi}/64$. The row transfer just records
actual connections. Only at the column do we form the join and
evaluate $F$ once. This endpoint has the same bound for every
$F$, which can itself be included in the column index. Thus the
determinant proof with two bands per layer gives the common
expansions and uniform remainders, now for the entire variation
test. The period $\pi$ in $\psi$ forces the auxiliary spin to
be even. Halve both exponent and spin for the physical edge.
Other real edges can be sewn into the column first, preserving
all the required boxes. In particular at a strict cutoff $R$
the error in length $\tau$ is $O_R(D e^{-R\tau})$ as
$\tau\to\infty$, uniformly over the remaining tests and
positive lengths. A strict cutoff avoids the real parts on
the list.

Here and below we use the mixed interpolation of
\cite[\S4.3]{Surface}. We detail the uniformity needed for
operators. A coefficient of real order $a<R$ can be read on
$[U,U+1]$ times the twist circle by inverting a finite
evaluation matrix in the variable $\tau-U$ and undoing translation
by $U$. The matrix uses samples in $(0,1)$ and all lower degrees on
the list. Such samples exist by Fourier independence and then
independence of the exponential polynomials, obtained by killing
the other exponents with powers of $\partial_\tau+\lambda'$.
The extractor costs $O((1+U)^q e^{aU})$ for some fixed $q$.
Its error is therefore at most a polynomial times
$D e^{-(R-a)U}$.

For a product of extractions of total real order $a_*$ take
$R>a_*$. Changing $U$ by at most one and telescoping one
slot at a time costs at most a polynomial times
$D e^{-(R-a_*)U}$. Apply the changed difference first to use
its error bound, then the other extractor norms. Summation
gives a uniform limit, independent of a larger cutoff by the
same comparison. To expand this partial coefficient in a new
depth $\tau$ to error $O(D e^{-L\tau})$, take strict cutoffs
$M>a_*+L$ and $R>a_*+M+L+1$. Use $U=\tau$ in the preceding
product and expand the new edge through $M$. Its error after
extraction costs a polynomial times $D e^{-(M-a_*)\tau}$.
For a retained term of order $a$ replace its coefficient by
the new extractor at $R$ and pass to the enlarged product
limit. Each error before reconstruction costs a polynomial
times $D e^{-(R-a_*-a)\tau}$. This proves successive extraction
in either order, including after finitely many fixed coefficient
operations. For an extra shift on an ordinary array the full
length is the shift length plus the two positive offsets.
Translation preserves the finite list with lower degrees
included, and only decreases the exponential remainder bound.
The uniformity in $F$ and the caps therefore gives convergence
in $|\cdot|_0$.

\subsection{Uniform control of products of errors}

Set $d_j=2^{-j}$ for $j\ge0$. The important point in the next
bound is that only the edges carrying errors incur a cost.

\begin{lemma}\label{partial:product}
Let $f$ be the scalar obtained by evaluating a test $|F|\le1$
as above on any finite sewing graph with the allowed decorations.
For any set $J$ of distinct edges of lengths
$\tau_e\ge d_{j_e}$ and integers $n_e\ge256$,
\begin{equation}\label{partial:weights}
 \left|\left(\prod_{e\in J}(1-P_{e,n_e})\right)f\right|
 \le D\prod_{e\in J} w_{j_e}(n_e),
 \qquad
 w_j(n)=A_j\exp\!\left(-\frac{n}{A_j\log n}\right).
\end{equation}
The constants $A_j$ can be taken nondecreasing and independent
of the graph, the decorations and the test. All active exponents
are real. The windows act by \eqref{partial:jet} in each variable.
\end{lemma}

\begin{proof}
We verify the extension of \cite[Lemma~8.2]{Hidden} to the
observations here. Absorb the other positive-length edges into
the initial surface. In the exterior exposure of
\cite[\S7.2]{Sewing} include the sites of every atom and terminal
disk and the auxiliary radii. Use the positive measure conditioned
on the atoms, with the necessary short arms at ordinary marks
and their normalizations. Its limiting mass is at most $D$ by
the disjoint boxes argument. This proves the empty case as well.
The local wirings act on the exterior partition. The reserved
end disks are untouched and still have independent fair sites.
Given a history, the remaining terminal laws are independent
across edges. The factor multiplying their product is now $F$
of the joined partition, of modulus at most one. Thus replacing
one terminal law costs at most its variation error, precisely
as in \cite[Lemma~7.3 and \S7.3]{Sewing}. The initial real
limits needed before the discarded mass tends to zero are those
of Section~\ref{sec:observe}.

For clarity, let $N_e$ count the final switches on both ends
of edge $e$. The disjoint trees of \cite[Lemma~7.2]{Sewing}
show that $N_e\ge q_e>0$ requires at least $q_e/4$ disjoint
open crossings of every designated band on one end. Restarts
only reduce the counts. The necessary events for chosen ends
use fresh disjoint bands across the edges, independently of
the conditioned exterior, even on the same piece. Summing
over the choices of ends and using the quadratic crossing
bound gives a limiting mass estimate
\[
 D\prod_{e\in J} C_e e^{-\gamma_e q_e^2},
 \qquad
 \gamma_e=
 \begin{cases}
  \gamma(d_{j_e})>0 &\text{on a compact range},\\
  \beta M_e &\text{on a late range}.
 \end{cases}
\]
Zero thresholds are allowed. Here on the late range one uses
$M_e$ fixed-ratio bands per end, with $\beta>0$ independent
of $M_e$, then takes the onset of that range sufficiently late.

The analytic clocks of \cite[Proposition~6.1]{Sewing} are
averaged with the exterior record and test fixed. On a compact
range the continued law of one terminal partition costs
$C_\eta e^{\eta N_e^2}$ for arbitrarily small $\eta>0$ after
shrinking the neighborhood. On the late range it costs
\[
 C_{M_e}e^{C_*N_e^2}(2+|\Im\tau_e|)^{N_e/2+1}
\]
with $C_*$ fixed before $M_e$. There are at most
$\Bell(N_e/2+2)\le C_\eta e^{\eta N_e^2}$ partitions.
Take $2\eta<\gamma(d_{j_e})$ on the compact range and
$\beta M_e>C_*+\eta+1$ on the late range. Summing at the exact
counts costs a constant on a compact range. On a late range
the residual sum is bounded by
\[
 C_{M_e}\sum_{N\ge0} e^{-N^2}(2+|\Im\tau_e|)^{N/2+1}
 \le C'_{M_e}\exp\!\big(C'_{M_e}\log^2(2+|\Im\tau_e|)\big).
\]
In particular these estimates charge no cost for the number
of spectator terminals.

As in \cite[Proposition~7.1 and \S7.4]{Sewing}, take the
approximations on finite lists for each fixed graph. Discard
tolerances and mesh thresholds can depend on that graph.
Normal limits on the compact and late ranges agree wherever
they overlap by uniqueness from the real boxes. Thus for
fixed $0<b<1$ and $z_e=\tau_e-d_{j_e}$ we have a joint
holomorphic continuation bounded by
\[
 D\prod_{e\in J} C_{j_e}
       \exp\!\big(C_{j_e}\log^2(2+|\Im z_e|)\big)
\]
on the product of the domains, with $j=j_e$,
\[
 \begin{gathered}
 z_e\in\{z:\operatorname{dist}(z,[0,\infty))<\ve_j\}
      \cup\{z:\Re z>U_j+V_j|\Im z|^b\},\\
 |\Im\theta_e|<\sigma_j .
 \end{gathered}
\]
Here the constants depend only on $j,b$.

This product bound and the real expansions above are the
hypotheses for \cite[Lemmas~8.1--8.2 and \S\S8.2--8.4]{Sewing}.
The contour identification uses \cite[Proposition~7.1]{Disk}
on real slices to exclude nonreal exponents. Fourier uniqueness
in the twist removes each corresponding spin coefficient.
Interpolation on a fixed finite list then continues the
remaining coefficients to the other variables, in any order
by the mixed extraction above. This gives \eqref{partial:jet},
including at shallow positive lengths by absorbing unfiltered
edges first. In particular translating length by $u$ uses
the product rule on $e^{-\lambda u}e^{-\lambda\tau}m_n(\lambda)$.
For the bound, the slice error estimate replaces one factor
at a time by $C_j e^{-c_j n/\log n}$, keeping the remaining
domains. The finitely many smaller $n\ge256$ at each $j$ use
the bounded whole-ray contour and Taylor estimates at the
end of the proof of \cite[Lemma~8.2]{Hidden}, which require
just the displayed slice bound. Enlarging $A_j$ successively
gives \eqref{partial:weights}.
\end{proof}

\subsection{A norm determined by separate observations}

For a free rim write
\[
 E_{i,n}(s,\phi)=S_i(s,\phi)-T_{i,n}(s,\phi).
\]
An occurrence of this error in a word has an index $j$ with
$s\ge2d_j$ and weight $w_j(n)$. Include all choices of these
indices. To begin, allow diagrams with finitely many internal
edges carrying $1-P_n$ at specified positive lengths and twists.
Use their arrays of evaluations and the span of all finite
words of free-rim errors on them. Define
\begin{equation}\label{partial:norm}
 \|v\|=\sup_{E_1,\ldots,E_a}
 \frac{|E_1\cdots E_a v|_0}{\prod_{\nu=1}^a w_{j_\nu}(n_\nu)} .
\end{equation}
The empty word is included and a rim may occur repeatedly.

To implement a word on one rim, add for each occurrence a
filtered edge of length $s/2$ with twist $\phi$ and an
unmarked two-ended sphere with charts $\zeta,c/\zeta$,
$\log c=s/2$. Put these in series, leaving the original
unfiltered sewing of length equal to the sum of the two
original offsets, with the original twist, as the final edge.
Eliminating the spheres gives exactly the added lengths and
twists. The product rule in Lemma~\ref{partial:product} shows
that filtering distinct segments acts on the total length with
the product of the multipliers, including all derivatives.
This also proves independence of the split. By
\eqref{partial:weights} every word in the supremum costs at
most the denominator times $D_X$ for an ordinary input. For
a fixed initial word and internal errors there are only their
additional fixed factors. Hence \eqref{partial:norm} is finite.

We check that the definition respects equality of arrays.
On the initial span each new error is a limit in $|\cdot|_0$
of finite linear combinations of real shifts applied to that
array. Indeed $P_n$ uses finitely many coefficients. Expand
earlier factors $1-P_{n'}$ and apply the successive extraction
above, treating the segments of a repeated rim as distinct
edges. Thus an array vanishing on all observations stays zero
under every word. Internal errors themselves are obtained in
$|\cdot|_0$ from linear combinations of ordinary arrays by
the same real extractions on the internal edges.

In particular the bridge of Section~\ref{sec:observe} still
has norm at most $C_d$ in $|\cdot|_0$ on this span for
$t\ge d>0$. To see the physical interpretation, apply the
bridge before taking the real extraction limits. Errors on
the closed pair then act on internal segments of the resulting
graph. Errors on surviving rims commute with this operation,
first for real shifts, then by the same limits. Consequently
each word on the output can be moved to the input at identical
cost, proving the bound $C_d$ in \eqref{partial:norm}.
For disjoint union the observed partition measures factor
with disjoint labels, and each word splits into the two
corresponding words. Their weights multiply, giving the
bilinear contraction. Permutation just reindexes the tests
and words. A real shift translates the cap and commutes with
the errors, so it is a contraction.

Complete the initial span in \eqref{partial:norm}. Appending
one error to the words in the supremum gives
\begin{equation}\label{partial:single}
 \|S_i(s,\phi)-T_{i,n}(s,\phi)\|\le w_j(n)
 \qquad(s\ge2d_j).
\end{equation}
This proves the first estimate of \eqref{partial:windows}.
We next show that the completion can be formed from ordinary
arrays alone and that its elements are still determined by
their unfiltered observations.

\subsection{Recovering coefficients in operator norm}

Suppress the rim index and write $\alpha=(\lambda,\ell)$.
For fixed $n$, $T_n(s,\phi)$ is an operator-valued exponential
polynomial from the common list through $2n$. Indeed one can
interpolate at finitely many positive lengths and real twists
on the initial span, using \eqref{partial:jet} on each
evaluation. The samples are bounded operators by
\eqref{partial:single}, hence the identity extends to the
completion. Write $B_{\alpha,p}$ for the coefficient of
$e^{-\lambda s+\ii\ell\phi}s^p$ in a window equal to one
near $\lambda$ on the ray. It is independent of this window
since the positive derivatives vanish there. Missing degrees
give zero. We obtain
\begin{equation}\label{partial:expansion}
 T_n(s,\phi)=\sum_{\alpha,p} e^{\ii\ell\phi} B_{\alpha,p}
        (-\partial_\lambda)^p[e^{-\lambda s}m_n(\lambda)] .
\end{equation}

Translation of a window by a shift on either side adds the
lengths and twists. Comparing coefficients where the window
equals one gives
\[
 S(s,\phi)B_{\alpha,p}
 = e^{-\lambda s+\ii\ell\phi}
   \sum_{q\ge0}\binom{p+q}{p}s^q B_{\alpha,p+q}.
\]
Interpolation sends the initial span into itself. We can
therefore extract a second coefficient in this identity on
that span and extend by continuity, giving
\[
 B_{\beta,q}B_{\alpha,p}
 =\id_{\{\beta=\alpha\}}\binom{p+q}{p}B_{\alpha,p+q}.
\]
Thus $\Pi_\alpha=B_{\alpha,0}$ are disjoint projections. On
their ranges $N_\alpha=-B_{\alpha,1}$ is nilpotent since
$B_{\alpha,p}=(-N_\alpha)^p\Pi_\alpha/p!$ and the degrees
are bounded at each label. On the corresponding range,
\[
 S(s,\phi)=e^{-\lambda s+\ii\ell\phi}e^{-sN_\alpha},
 \qquad
 T_n(s,\phi)=S(s,\phi)m_n(\lambda\id+N_\alpha),
\]
where the last factor uses the finite Taylor polynomial.
At different rims the coefficients commute by mixed
extraction. The joint block at $(\alpha_1,\ldots,\alpha_k)$
is the range of $\prod_i\Pi_{i,\alpha_i}$. We will use a
rank bound only after restricting all rims.

We use the recovery argument of \cite[Lemma~8.3]{Hidden}.
Fix $H>\lambda$ and $h>0$, and take one $n$ with $2n>H$
and $\|S(h,0)-T_n(h,0)\|<e^{-hH}$. Put
\[
 Q=1-\sum_{\beta=(\lambda',\ell'),\ \lambda'\le2n}\Pi_\beta .
\]
Its range is invariant and $T_n$ vanishes there. Iteration
on this range and contraction at the residual length give
\[
 \|S(t,\theta)Q\|\le\|Q\|e^{-hH\lfloor t/h\rfloor}.
\]
On the range of $1-Q$, interpolate $S(U+s,\phi)$ at a fixed
finite set of samples with $0<s<1$. Its coefficient at
$(\alpha,q)$ in the variable $s$ is
\[
 e^{-\lambda U}\sum_{p\ge q}\binom pq U^{p-q}B_{\alpha,p}.
\]
Undo this polynomial translation by $-U$ and multiply by
$e^{\lambda U}$. Applying the same linear combination to
the full shifts gives $B_{\alpha,p}$ with error at most
a fixed polynomial in $U$ times
$\|Q\|e^{\lambda U-hH\lfloor U/h\rfloor}$, tending to zero.
We have kept $Q$ fixed throughout. Consequently every window
and error lies in the operator norm closure of the span of
real shifts.

In particular these operations preserve the closed span of
ordinary arrays. Open an internal edge of length $\tau$ carrying
$1-P_n$, assign $\tau/4$ to each of the two new offsets, apply
a free-rim error at $\tau/4$ with the edge twist, and close at
$\tau/4$ with zero twist. This gives the original operation
by \eqref{partial:jet}. Opening all such edges and then closing
them one by one proves density of ordinary arrays. If a vector
vanishes at every observation, so do its translates, hence
also every word applied to it by operator norm approximation.
The norm formula persists under completion since the map
into the supremum product of the weighted word evaluations
is isometric. The vector is therefore zero.

At positive times \eqref{partial:single} and
\eqref{partial:expansion} give norm continuity. An ordinary
array with offset $a_i$ is a shift by $a_i/2$ of one with
that offset halved. Thus continuity down to zero holds on
ordinary arrays and extends strongly by contraction and
density. Finally the physical sewing identity
\begin{equation}\label{partial:move}
 C_{ij}(t,\theta)S_i(s,\phi)
 =C_{ij}(t+s,\theta+\phi)
 =C_{ij}(t,\theta)S_j(s,\phi)
 \qquad(t>0,\ s\ge0)
\end{equation}
extends by density. Splitting off $d/2$ in this identity
proves the second bound in \eqref{partial:windows}.

\subsection{Finite coordinates and simultaneous propagation}

For each $r$ let $V_{L,r}$ be the row span of the translated
one-circle truncation through $L$ in \eqref{partial:rank},
restricted on the column side to single caps with a specified
local terminal partition and $r$ distinct ordered names on
its shared blocks. A column includes the offset and angle.
Since mismatches of counts give zero,
\[
 \sum_r\dim V_{L,r}\le D_L,\qquad V_{L,r}=0\quad(r>R_L).
\]
Individual radial coefficients as functions of that column
also belong to this span, by interpolation in a real extra
shift of the row. Choose $\dim V_{L,r}$ column evaluations
giving coordinates on each space. They exist because evaluations
separate the functions. In particular the space is closed
under pointwise limits. Convergence on the chosen evaluations
forces convergence of all coordinates.

For a vector projected through $L$ at each rim, organize its
entries by the following choices.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item Partition $I$ and specify, for each block, the subset
of the $k$ caps also met by that block.
\item For each subset of at least two caps, give the number of
additional blocks meeting exactly these caps and no mark of $I$.
Number them within that subset.
\item At each cap specify its partition of terminal labels.
Each block meeting another cap or an ordinary mark carries
its prescribed name from the first two choices. Other blocks
are private to this cap.
\end{enumerate}
Use a fixed order on names incident to each cap. This specifies
the entire partition, with possible redundancy from simultaneous
renamings. A forbidden ordinary singleton gives a zero entry.

Fix the first two choices and vary just cap $i$, with $r_i$
incident names. For an ordinary input the opposite side consists
of the normalization with the other caps sewn in, with the
induced partition and those same shared names. A block with a
single label on that side may indeed be shared. Extraction at
rim $i$ through $L$ therefore gives a function in $V_{L,r_i}$.
Extractions at other rims preserve this membership by the real
shift approximations and pointwise closedness. The same holds
for completed inputs by density and boundedness of the fixed
projections. It follows that in this part of the array the
function of all the cap columns belongs to
\[
                    \bigotimes_{i=1}^k V_{L,r_i}.
\]
In fact interpolate in the first cap by its chosen evaluations.
The resulting coefficient functions are linear combinations
of slices in the remaining caps. Repeating gives the asserted
algebraic tensor product. The same reasoning works on selected
labels using their individual coefficient spaces.

A nonzero part requires every $r_i\le R_L$, so each count in
the second choice is at most $R_L$. There are at most
$\Bell(m)2^{km}$ first choices, at most $(1+R_L)^{2^k}$
second choices and at most $D_L^k$ coordinates per tensor.
Since observations separate, this proves
\eqref{partial:dimension} for the actual projected space.
Products of windows approximate simultaneous positive shifts
in operator norm. Their ranges lie in finite sums of joint
blocks, whose span is consequently dense by strong continuity.

For nuclear convergence use the dyadic argument of
\cite[\S8.5]{Hidden}. A rank-$b$ map $Z$ has nuclear norm at
most $b\|Z\|$. Indeed choose a basis maximizing the absolute
determinant in fixed coordinates among $b$ vectors in the
closed unit ball of the range. Replacement of one vector
shows that each coordinate functional on the range has norm
at most one. Composing with $Z$ gives the claimed sum of
rank-one costs.

In each slot telescope from $T_{i,n_0}$, $n_0\ge256$, with
differences $T_{i,2n}-T_{i,n}$ at $n=2^a n_0$, $a\ge0$.
For a product of initial terms and differences let $M$ be
the largest index $n$, counting initial terms at $n_0$.
Its range lies in the truncation through $4M$ in each slot.
By \eqref{partial:dimension} the logarithm of the rank bound
is $O_{k,m}(\sqrt{1+M}\log^2(2+M))=o(M/\log M)$. For
$M>n_0$ a largest slot is a difference, so
\eqref{partial:windows} bounds the product in operator norm
by $C_{k,d} e^{-c_d M/\log M}$. There are at most
$O_k((1+\log M)^k)$ products at this maximum. Thus the
products sum absolutely in nuclear norm, with operator norm
sum the simultaneous shift.

For independent final indices $N_i$ use the last dyadic
$n_i\le N_i<2n_i$ and append $T_{i,N_i}-T_{i,n_i}$ there.
The same rank and norm bounds hold with one more choice per
slot. Every omitted or appended product has a difference
at index at least $\min_i N_i/2$. The corresponding tail
tends to zero uniformly. This argument groups smooth window
differences and gives no sharp cutoff assertion.

\subsection{The trace on the physical subspace}

Restrict \eqref{partial:move} to a finite joint block. If
the two spins differ, varying $\phi$ kills the closure. If
the orders differ, independence of the two exponential
polynomials in $s$ gives the same conclusion. For a common
label $\alpha=(\lambda,\ell)$, comparison of the linear terms
after removing the common exponential gives
$C_{ij}(t,\theta)N_i=C_{ij}(t,\theta)N_j$ there. Define
\begin{equation}\label{partial:trace}
 \mathcal T_{ij}=C_{ij}(h,0)S_i(h,0)^{-1},
 \qquad S_i(h,0)^{-1}=e^{\lambda h}e^{hN_i},
 \qquad h>0 .
\end{equation}
The inverse is only on this block. For $h'>h$ move the shift
$h'-h$ across the closure in \eqref{partial:move}. It cancels
the corresponding part of the inverse, proving independence
of $h$. The same identity gives
\[
 \mathcal T_{ij}N_i=\mathcal T_{ij}N_j,\qquad
 C_{ij}(t,\theta)=\mathcal T_{ij} S_i(t,\theta)
                 =\mathcal T_{ij} S_j(t,\theta)
                 \quad(t>0)
\]
on the block. In particular even one positive buffer determines
the trace uniquely. This defines zero extra length on each
finite block, with no uniform bound asserted there as the
blocks vary.

To obtain the trace from observations, approximate the inverse
images of a finite basis by ordinary arrays and use the
$C_h$ bound for the positive closure. On any finite list of
these approximants and each output test, the independent caps
and universal bridge of Section~\ref{sec:observe} determine
the closure by bounded linear combinations of observations
to arbitrary accuracy. Passing to the limit gives
\eqref{partial:trace}. Thus no handle evaluations are needed
as additional coordinates.

For example, with $k=2$ and a fixed output partition, the
tensors are matrices $M_\gamma$ indexed by the first two
choices above. Any linear extension of the trace from the
physical subspace to this finite matrix sum can be written
\[
                       \sum_\gamma \operatorname{tr}(H_\gamma M_\gamma)
\]
with $H_\gamma$ of the transposed sizes. Extensions can differ
off the physical subspace. Neither an ordinary dimension trace
nor control of the extension norms is needed.

At zero rims one reads the specified exact partition. For a
finite graph split each positive length into positive offsets
and a positive residual length. Disjoint union followed by the
successive closures agrees on ordinary arrays with actual
gluing, in every order. The bounds extend these identities by
density, including the cyclic identity obtained by leaving any
one edge of a cycle for last and permuting the mark labels
accordingly. This proves Theorem~\ref{partial:theorem}.
\section{The genus required by an ordinary test}\label{sec:genus}

A partition of points on a circle can force the surface filling
the circle to have handles. We will turn this constraint into a
test using ordinary marked percolation. The number of points has
a second role. We arrange that each point needs its own open
crossing of the annulus, even when several points must belong
to the same cluster.

Use critical site percolation on the triangular lattice, with
one separating circle and no shared names. An ordinary test
prescribes an exact partition of the marks into private blocks
of size at least two, allowing also the empty list. Genus refers
to the component carrying the circle. The other components
supply a scalar, possibly zero. Write $C_{\rho,\ell,j}(X,Y)$
for the bilinear coefficient of $e^{-\rho T+\ii\ell\theta}T^j$
in the expansion of \cite[Proposition~4.1]{Surface} with
\[
 zy=\tau=\tfrac14 e^{-T+\ii\theta}.
\]
Both initial offsets are $\log 2$, with angle zero. Vanishing
through $L$ means vanishing for $\Re\rho\le L$, at every spin
$\ell$ and every logarithmic degree $j$.

Represent a partition $\pi$ of $p$ cyclically ordered terminals by
a word, giving equal letters to the members of a block. Let
$\gamma(\pi)$ be the least genus of a compact connected orientable
surface with one boundary circle supporting disjoint embedded
trees, one for each block. The trees meet the boundary precisely
at the prescribed terminals, which have degree one. A singleton
can use a short stub. The empty word has genus zero. Put
\begin{equation}\label{genus:minimum}
 p_h=\min\{p:\text{some word of length }p\text{ has }\gamma\ge h\},
 \qquad
 a(m)=\frac{(2m)^2-1}{12}.
\end{equation}

\begin{theorem}[Ordinary tests at prescribed genus]\label{genus:attain}
For every integer $h\ge1$,
\begin{equation}\label{genus:bounds}
 2h+2\le p_h\le\min\{4h,(1+\lceil\sqrt{2h}\rceil)^2\}.
\end{equation}
The following surfaces and sewing charts can be fixed before
choosing the finite cutoff $L$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $\alpha=a(p_h)$, for each $L\ge\alpha$ there is a finite
real combination $X$ of ordinary tests on a sphere that vanishes
through $L$ against every ordinary partner of genus $<h$.
It detects a fixed unmarked surface $Y$ of genus $h$.
\item At $\alpha=a(2p_h)$, for each $L\ge\alpha$ there are finite
real combinations $X,Y$ on two fixed surfaces of genus $h$, one
on each surface. Each vanishes through $L$ against every ordinary
partner of genus $<h$.
\end{enumerate}
In both cases the pair satisfies
\begin{equation}\label{genus:pair}
 \begin{aligned}
 C_{\rho,\ell,j}(X,Y)&=0
 &&\text{if }\Re\rho<\alpha
 \text{ or if }\Re\rho=\alpha\text{ and }j>0,\\
 C_{\alpha,0,0}(X,Y)&>0 .
 \end{aligned}
\end{equation}
\end{theorem}

For $h=1$ the word $ABAB$ gives $p_1=4$ and the orders are
$21/4$ and $85/4$. The one-sided construction with opposite pairs
in \cite[Theorem~1.3 and \S3]{Disk} gives $a(4h)$ for general
$h$. The two-torus construction of \cite[Theorem~6.1]{Hidden}
uses pairs at both ends. The corresponding even crossing counts
also occur in Gandolfi's planar separator tests
\cite[\S14.3, Lemma~14.2 and Corollary~14.3]{Gand}.
Here a common circle with one spoke per terminal lets us use
larger blocks. The bound $p_h=2h+O(\sqrt h)$ then determines
the leading growth of the two orders. The minimum in
\eqref{genus:minimum} concerns drawings. The theorem makes no
minimality assertion for orders detectable by ordinary tests.

We first prove the topological facts and then estimate a
nonnegative pairing whose coefficients have ordinary
representatives through $L$. Section~\ref{sec:capacity} completes
the proof of Theorem~\ref{genus:attain} by extracting
\eqref{genus:pair} and uses longer words to count independent
tests.

\subsection{How many terminals force a handle?}

For realizability by disjoint connected subsets see
\cite[pp.~1--2]{RST}. The calculation below is the permutation
genus formula of Stahl \cite[Section~1, (2)]{Stahl}, with one
rim cycle and one cyclic order per block. We minimize over these
block orders. For an enumerative convention fixing increasing
order within each block see \cite[Section~2.4]{CZgenus}.

Cap the rim with a central disk and thicken the trees to $b$
block disks, reserving the terminal edges for $p$ bands connecting
them to the central disk. If the resulting neighborhood has $f$
boundary curves, capping them gives genus
\begin{equation}\label{genus:euler}
 \frac{p+1-b-f}{2}.
\end{equation}
Indeed the neighborhood retracts onto a graph with $b+1$ vertices
and $p$ edges. Filling each boundary curve separately maximizes
the Euler characteristic among completions, since each component
of the complement has at least one boundary. Conversely, choose
any cyclic orders at the block disks. Attach untwisted bands in
the given central order and the chosen block orders, respecting
the orientation. Cap the boundary curves and remove the interior
of the central disk. Stars in the block disks extended along the
bands give a drawing. Thus $\gamma$ is the minimum of
\eqref{genus:euler} over the block orders.

Deletion of terminals cannot increase $\gamma$, by pruning the
trees. Deleting a singleton or one of two cyclic neighbors with
the same letter preserves it, since either can be restored
locally. A word of positive genus has $b\ge2$, and $f\ge1$ gives
the lower bound in \eqref{genus:bounds}. Pairing opposite
terminals among $4h$ gives a single face. The return permutation
at the center adds $2h+1$ modulo $4h$, a generator. This gives
genus $h$. For the other upper bound repeat $(1,\ldots,r)$
exactly $r$ times. Each return to the center permutes an
occurrence within its block and advances one step in the
central order. Thus each cycle length is divisible by $r$,
whatever the block orders. We have $b=r$, $f\le r$ and
$\gamma\ge(r-1)^2/2$. Take $r=1+\lceil\sqrt{2h}\rceil$.

Adding a terminal costs at most one handle. To join an existing
tree, run a branch through a tube between small interior disks
in the complement, one near the new terminal and one beside the
tree. A new singleton costs nothing. Consequently every
minimizing word of length $p_h$ has genus exactly $h$ and has
neither singletons nor adjacent equal letters.

\begin{lemma}[Connections in a collar]\label{genus:collar}
For each of the following words of genus $h$, in every drawing
on a surface of any genus, no two terminals of one block are
joined within that block in an annular collar of the rim.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Any minimizing word of length $p_h$.
\item For $j\ge0$, a word of length $4h+2j$ made by concatenating
$h$ groups $ABAB$ with distinct labels across groups and replacing
one group by
\[
 A\,B_1\cdots B_{j+1}\,A\,B_{j+1}\cdots B_1 .
\]
\end{enumerate}
The assertion holds also for disjoint connected finite graphs
with terminal stubs in place of trees.
\end{lemma}

\begin{proof}
A path witnessing a connection can be kept when taking a spanning
tree, after making the path simple. It meets the rim only at its
ends. For a minimizing word suppose such an arc lies in the
collar. It cuts off a disk $\Delta$ along one interval of the
rim, since the other boundary of the collar lies on the other
side. Every different block with a terminal in the open interval
is confined to $\Delta$. For the joined block keep the paths
from terminals in the interval up to first contact with the arc.

Delete the open interval's terminals and one endpoint. The
shorter word embeds in genus $<h$. At the surviving endpoint
insert the disk drawing just described, including the joining
arc, along a small boundary interval. Attach the arc to the old
tree there, moving the join into the interior by short stubs.
The confined blocks and all branches ending on the arc now have
their original terminal order. This disk attachment preserves
genus, contradicting minimality.

For the second family use one punctured torus per group, taking
boundary connected sums along intervals free of terminals.
In a square torus take one horizontal period line and $j+1$
parallel vertical ones with all intersections in a small disk.
Removing that disk gives the displayed order, as in
\cite[\S\S6.1 and 6.4]{Hidden}. The other groups use one vertical
line each. To see the lower bound, close each pair by a chord
in the capping disk. Retaining one crossing pair of chords per
group gives a mod-two intersection matrix with $h$ diagonal
blocks $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
and zeros elsewhere. Its rank $2h$ requires genus at least $h$.
Every chord crosses a partner. A connecting path in the collar
would close to a cycle in the capped collar, a disk, and hence
have zero intersection with that partner.
\end{proof}

\subsection{Making the terminals with ordinary marks}

Choose a word of Lemma~\ref{genus:collar} at either end or at
both. We distinguish the genus of the surface carrying the marks
from the genus required by their word. We will put a word
requiring genus $v$ on a left surface of genus $u$ and a word
requiring genus $u$ on a right surface of genus $v$. In the
one-sided case $u=0$ and the right surface is unmarked.

Use $\zeta=z$ or $y$ on the extended sewing chart at the given
end. Write $(s,d)=(\arg\zeta,\log|\zeta|)$, so that $d>0$
points into that end. Place the terminals as marks, called seeds,
in word order on a short arc at $d=d_0>0$. Equal letters demand
one private block. Letters on opposite ends always denote
distinct blocks. Choose a strip $b<d<b'$ with $d_0<b$ in the
same chart. From each seed draw a spoke at constant $s$ to the
middle circle $d=(b+b')/2$. For each block $i$ let $F_i$ be
the union of the full open strip and open $4\ve$-neighborhoods
of the spokes of all \emph{other} blocks on this end. Take
$\ve>0$ small enough for the routes from the seeds of $i$ to
$d=0$ at constant $s$ to have positive clearance from
$\overline F_i$. These choices leave room for sampling in the
regular collar and may depend on the word.
Figure~\ref{genus:spokes} shows how the strip separates the
routes from the two ends.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \fill[clay!13] (0,1.95) rectangle (7.25,2.65);
 \draw[clay,dashed] (0,2.3)--(7.25,2.3);
 \draw[ink] (0,0)--(7.25,0);
 \foreach \gx in {1.55,3.55}{
   \draw[clay!27,line width=8pt,line cap=round] (\gx,.92)--(\gx,2.3);
 }
 \foreach \gx/\gletter in {.55/A,1.55/B,2.55/A,3.55/B}{
   \draw[ink] (\gx,.92)--(\gx,2.3);
   \draw[sea,->,thick] (\gx,.92)--(\gx,.05);
   \fill[ink] (\gx,.92) circle (1.55pt);
   \node[left] at (\gx,.92) {$\gletter$};
 }
 \foreach \gx in {4.8,5.5,6.2,6.9}{
   \draw[sea,->,thick] (\gx,.05)--(\gx,2.96);
 }
 \node[below] at (2.05,0) {to the neck};
 \node[below] at (5.85,0) {from the neck};
 \node[right] at (7.35,2.3) {middle circle};
 \node[right] at (7.35,0) {sewing rim};
\end{tikzpicture}
\caption{A collar cut open in the angular direction. The shading
shows $F_A$ for the word $ABAB$. Attaching the thin spokes to
the marked clusters gives terminals on the middle circle.
Clusters from the far end can cross this strip on their way to
their trees.}\label{genus:spokes}
\end{figure}

On the exact partition event $E$ let $C_i$ be the entire open
cluster of block $i$ in the sewn surface. In a regular flat
development $w$ of mesh $\delta$, put
\begin{equation}\label{genus:mass}
 M=\sum_i\int_{F_i}
 \id_{\{[w(\zeta)]_\delta\in C_i\}}\,
 \frac{|w'(\zeta)|^x}{\pi_\delta(1)}\,\dd^2\zeta,
 \qquad x=5/48 .
\end{equation}
Here $[\,\cdot\,]_\delta$ indicates the nearest site on the
given sheet and $\pi_\delta(1)$ is the one-site open arm
probability to radius one. Use the actual developments in a
chart approximation. Call the two masses $M,M'$, with a missing
mass set to zero. Each samples only its own end.

Let $G_{\lambda,\kappa}(T,\theta)$ be the limiting expectation of
$\id_E e^{-\lambda M-\kappa M'}$ with the point normalizations of
\cite[Theorem~A.1]{Surface}, using $\zeta$ for the seed frames.
Allow any ordinary partner in place of one weighted end. For
fixed $T,\theta$ and finite $\lambda,\kappa\ge0$, first take the
mesh limit, then remove the chart approximation. Write $G$ for
the subsequent decreasing limit as all present penalties tend
to infinity.

\begin{lemma}[Simultaneous ordinary representatives]\label{genus:finite}
For a fixed finite list of weighted ends these limits exist.
Through every finite $L\ge0$ the pairings have a common finite
expansion with remainder $O(e^{-(L+\eta)T})$ for some $\eta>0$,
uniform in twists and penalties for fixed ordinary partners.
Each limiting end has a representative through $L$ that is a
finite real combination of ordinary tests on its surface with
its chart and private blocks. These representatives preserve all
coefficients through $L$ against every ordinary partner and for
all pairs from the list simultaneously.
\end{lemma}

\begin{proof}
We give the extension of \cite[Lemma~3.1]{Disk} and
\cite[Lemma~6.3]{Hidden} to these blocks. The two issues are
integrability when extra marks approach the seeds and uniformity
as the penalties grow.

\par\medskip\noindent\textit{Finite penalties.}
In a degree $n$ moment at one end assign each of $n$ new points
to a block $i$ and integrate it over $F_i$. On $E$, requiring
that it belong to $C_i$ is exactly the ordinary insertion in
that block. The factors in \eqref{genus:mass} are the required
frame and point normalizations. Suppose there are $p$ seeds.
Let $d_i$ be the nearest-neighbor distances among the $p+n$
points, capped at a constant small enough that the seed caps
are disjoint and all point boxes clear the rim. For
$x<\beta<1/5$ an upper bound on the normalized arm cost is
\[
 C^{n+1}\prod_{i=1}^{p+n}d_i^{-\beta}.
\]
Indeed every point has to reach a separated seed of its block,
using another seed for a fixed point. Use independent arm boxes
of radii a small multiple of $d_i$ and iterate the one-arm ratio
of \cite[Lemma~A.4]{Surface} on dyadic scales. Below a constant
times the local mesh, bound the normalization alone this way,
including coincident nearest sites. The mesh bound can depend
on the fixed sewing. For the continuum endpoint costs of
\cite[Proposition~4.1]{Surface} the same bound holds independently
of $T$, since the boxes are in the fixed end frames.

The integral of the squared product for moving points is bounded
by $C^{n+1}(n+p+1)^n$. Expand each inverse power by bounding it
by a constant plus the sum over possible neighbors. Draw an
arrow to each chosen neighbor. Integrate vertices with no
incoming arrow first, at bounded cost. A remaining directed
cycle is broken by integrating one vertex using Cauchy--Schwarz
and $4\beta<2$, including cycles of length two. For the squared
seed factors only moving points inside the respective disjoint
caps are needed. Each moving point can enter at most one such
singularity. This gives $C^{n+1}(n+1)^p$ since $2\beta<2$.
Thus after Cauchy--Schwarz and inclusion of block choices the
moment bound is
\[
 C^{n+1}(n+p+1)^{n/2}(n+1)^{p/2}.
\]
It is summable against $\lambda^n/n!$ for every finite $\lambda$.
Multiply the two bounds when both ends are weighted. Dominated
convergence gives the ordinary moment representation, independent
of the regular mesh approximation. The bound on continuum costs
also permits termwise extraction through $L$, using the strict
error and finite interpolation of the ordinary expansion. In
particular at finite penalties we have continuity in the offsets.

\par\medskip\noindent\textit{A uniform bound.}
Use the shifted minors of \cite[Proposition~4.1]{Surface}
with the weighted ends adjoined. For step $s>0$ and integer
$N\ge1$ take $T=Ns+a+b$, $\theta=\phi+\psi$, $a,b\ge0$.
The common development is
\[
 \xi=\frac{e^{-a+\ii\phi}}{2z}=2e^{Ns+b-\ii\psi}y .
\]
On a weighted end extend this single annular prescription
through its seed and sampling patches. It is univalent on
a slightly enlarged compact annulus away from the center.
The approximation of \cite[Lemma~2.1]{Surface} therefore keeps
the sampling cells and frame factors of each row independent
of the column choice, and conversely.

At every site use independent Poisson counts, independent also
of the colors. The mean for type $i$ is the penalty times the
integral of the density in \eqref{genus:mass} over the part of
that cell in $F_i$. Reject a hit of type $i$ anywhere in $C_i$.
This gives exactly the exponential weight conditional on the
site colors. Use Gandolfi's band conditioning
\cite[Lemma~5.4 and Theorem~5.5]{Gand} and the connectivity
record of \cite[\S4.1]{Surface}, based on the cluster transfer
of Jacobsen and Saleur \cite[Appendix~A.1]{JS}. Retain the demand
identities on a weighted end and the set of hit types on every
live physical class, even one without marks. Take unions at mergers. Check
hits and exact demands before a class disappears. Separate
pieces of one demand keep separate hit sets until joined.
Sample the full column at the last step and check its hits on
the final joined classes. A hit on a column piece without a
seed can thus reject a column seed connected to it through the
past.

With $K$ transmitting components the additional factor in the
number of records is at most $C^{K+1}$ for our fixed list.
The Gaussian tail in \cite[\S4.1]{Surface}, proved there by
Aizenman's crossing argument \cite[\S3]{Aiz}, absorbs it. A transition
density relative to the next band law times counting measure
is still bounded by one. Dropping hit tests leaves the necessary
independent mark arms at each end. Thus the Hilbert--Schmidt
bounds between bands and the endpoint bounds are uniform in
both penalties. For a minor of size $d$ the exterior power
estimate after division by endpoint costs is
\[
 C_s^d\left(B_s/\sqrt d\right)^{(N-1)d}.
\]
The normalized entries are bounded at all shifts by dropping
the penalties. These are the shifted determinant and continuity
hypotheses used in \cite[\S3.5]{Sphere} and
\cite[proof of Proposition~4.1]{Surface}. They give a common
finite list with strict remainder uniform over finite penalties,
as in \cite[Lemma~6.3]{Hidden}. Uniqueness identifies these
coefficients with those from the moment series.

Evaluate the list at finitely many large depths and angles with
invertible evaluation matrix. The bounded entries and common
remainder bound the coefficients. The nonnegative scalars have
a joint decreasing limit. Every subsequential coefficient limit
expands that same scalar with the strict remainder, so uniqueness
gives convergence through $L$. This applies also against each
fixed ordinary partner.

\par\medskip\noindent\textit{Taking both limits in one space.}
On the real span of ordinary tests take the quotient by the
common radical of the real and imaginary parts of all coefficient
forms through $L$. They are symmetric since exchanging the ends
preserves $zy=\tau$, including the angle. Each has finite rank
by the translated rank bound of \cite[Proposition~4.1]{Surface}
and finite interpolation. Thus the quotient is finite dimensional,
with coordinates given by finitely many evaluations against
ordinary partners. The moment series converges in these coordinates
at finite penalty. Each vector belongs to the subspace spanned by
ordinary insertions on its own surface with the prescribed chart
and blocks, since that subspace is closed. The limiting vector
belongs to it as well. At finite penalties the absolutely
convergent double series gives the bilinear evaluations of these
vectors. Bilinear continuity gives every joint coefficient in
the limit. Choose finite real representatives in the respective
subspaces.
\end{proof}

\subsection{The cost of the forced crossings}

\begin{proposition}\label{genus:cost}
An end carrying a word of genus $h$ from Lemma~\ref{genus:collar}
has limiting weighted pairing zero with every ordinary partner
of genus $<h$. We can fix one left surface and chart for each
genus $u\ge0$ and one right surface and chart for each genus
$v\ge1$, independently of the words, as follows.
Take words of Lemma~\ref{genus:collar} of lengths $p,q$ on the
left and right, or take $q=0$ for an unmarked right end. Put
$m=p+q$. For all large $T$, uniformly in $\theta$,
\begin{equation}\label{genus:upper}
 0\le G(T,\theta)\le C e^{-a(m)T}.
\end{equation}
The pairing vanishes if either word requires more genus than
the opposite end has. If the left word has genus $v$ and
the right word has genus $u$, then
\begin{equation}\label{genus:lower}
 \int_0^{2\pi}G(T,\theta)\,\frac{\dd\theta}{2\pi}
 \ge c e^{-a(m)T},\qquad c>0 .
\end{equation}
The constants may depend on the fixed words and surfaces.
\end{proposition}

\begin{proof}
\par\medskip\noindent\textit{From the weight to the drawing.}
Fix the sewing. We can discard configurations on which a seed
cluster reaches its own end's middle circle or meets a foreign
spoke, allowing a mesh-sized tolerance. We show this for the
normalized weighted contribution in the prescribed order of
limits. Such a path must cross a closed subband of the open
strip before the middle circle, or a band at distances between
$\ve$ and $2\ve$ from the spoke. The latter stays away even
from the seed at the foot of that spoke. Shrink the bands
slightly for cell and endpoint errors. A simple open subpath of
fixed positive diameter lies in a compact part of one of finitely
many regular patches whose enlargements lie in the forbidden set
and miss small boxes around \emph{all} marks.

By \cite[Lemma~3.2]{Disk} the component of this subpath inside
the enlarged patch has normalized mass at least $\epsilon$,
except on a local event of probability tending to zero as
$\epsilon\downarrow0$ after mesh limsup. The lemma controls
mass attached to the path itself. A regular coordinate change
gives at least $c\epsilon$ in \eqref{genus:mass}, with slack for
the approximations in Lemma~\ref{genus:finite}. The exception is
independent of the necessary short arms in the mark boxes.
These arms pay for the point normalizations up to a fixed factor,
also against any fixed ordinary partner. Outside the exception
the weight is at most $e^{-c\lambda\epsilon}$ for a left encounter
and similarly on the right. After the mesh and chart limits send
the penalties to infinity, then $\epsilon$ to zero. This argument
requires no identification of a continuum avoidance event.

Cut along the middle circle at the end in question, retaining
the side containing the neck. It has the genus of the opposite
end. For each block take a connected finite graph of open paths
joining its seeds. Adjoin the spokes from these seeds, correcting
the nearest-site endpoints inside tiny seed neighborhoods.
The clearances allow a perturbation to finitely many
intersections. A meeting with the block's own spokes is a join.
Exactness and the exclusions keep different graphs disjoint.
This gives a drawing with terminal stubs on the cut circle,
proving the genus obstruction.

Up to the far rim the retained region is an annular collar.
Any connection there between two seeds of a block could be
included in its graph. With the spokes it would contradict
Lemma~\ref{genus:collar}. From each seed follow an open path to
another seed of its block up to first arrival at the far rim.
No two such pieces can be joined before that rim. Trim each
at its last near-rim contact before this arrival. Apply the
same argument from the other end. Exactness separates the two
lists of blocks even globally. Thus $m$ distinct components
cross the same annulus. One may move both rims slightly into
the neck and round them to lattice contours. In each sector
between consecutive open crosscuts triangular-site duality
gives a closed crossing, since the alternative is an open join.
As in \cite[\S3.3]{Disk} and \cite[Lemma~6.4]{Hidden}, a slightly
shorter annulus has $2m$ alternating arms.

\par\medskip\noindent\textit{A common grid for the neck of one sewing.}
We specify the two surfaces for the quantitative estimates.
At the left start with a surface of genus $u$ with coordinate
disk $z_0$. Approximate $1/z_0$ near the unit circle by a
univalent flat development $w$ of a tetrahedral lift, using
\cite[Lemma~2.1 and Proposition~A.7]{Surface} as in
\cite[\S6.1]{Hidden}. Fix one sufficiently close approximation
on a slightly larger annulus, covering a collar of $|w|=1$ with
the larger moduli toward the old puncture. Replace the disk on
that side by a disk in $z=1/w$, using this transition across
the collar. This fixes the chart with regular room beyond its
rim for all seed and sampling patches. For $u=0$ use the
$w$-plane with the reciprocal chart at infinity.

At the right take $v$ copies of one large flat torus. Cut
$v-1$ disjoint short slits in the base away from a large
coordinate disk about zero. Along slit $i$ exchange sheets
$i,i+1$, gluing the two banks by the identical base coordinate.
These transpositions connect the sheets. Each slit endpoint
is a simple branch value with one ramification point. The Euler
characteristic is $-2(v-1)$, giving genus $v$. Use the disk on
the first sheet for the chart $y$. For $v=1$ there are no slits.

In $w$ the neck is $1\le |w|\le|\tau|^{-1}$ and $y=\tau w$.
At each fixed $\tau$ round the right base periods in $w$ to
lattice vectors of the left grid and each slit endpoint to a
vertex in its own small disk. Lift the resulting triangulation
with one independent variable per lifted vertex. Cuts may run
through triangle interiors since branching occurs only at
vertices. To identify topologies, use the affine period change
corrected by smooth cutoffs to be the identity near the chart disk
and a translation near each branch point. Transport the slits
by this map. The moving developments and inverses converge on
regular subdisks. Maximum face diameters vanish also at the
branch points by the local square-root model. The cone angles
there are $4\pi$, so the separating circuit condition follows
from the finite-angle construction before
\cite[Theorem~A.1]{Surface}. Glue in the regular overlaps along
simple lattice polygons winding once, sampling each site once.
The other exceptional points come from the fixed left lift.
This verifies the intrinsic mesh hypotheses of
\cite[Theorem~A.1 and Propositions~A.7--A.8]{Surface}.
This grid estimates individual entries. The shifted minors
above used charts common to the whole minor.

\par\medskip\noindent\textit{Arm probabilities.}
For fixed even $j=2m$ the mesh liminf and limsup of the
alternating-arm probability at ratio $R$ are comparable to
$R^{-(j^2-1)/12}$ for large $R$, including box annuli with
separated fenced landings. We recall the order of limits from
\cite[\S3.3]{Disk}. Smirnov and Werner
\cite[\S4, (9), Remark~6 and (16)]{SW} give the circular
comparison to a fixed-ratio quantity
$b(R)=R^{-(j^2-1)/12+o(1)}$. Separation, extension and
quasi-multiplicativity \cite[Theorem~10, Propositions~11 and 16
and Lemma~12]{Nolin} allow boxes and bounded changes of radii.
Taking the mesh limit at fixed ratios $1:R:RR'$ gives
$b(RR')\asymp b(R)b(R')$ with constants independent of large
$R,R'$. Iterating to $R^k$ and taking $k$th roots gives the
stated comparison without an exponent loss.

The cropped annulus has ratio comparable to $|\tau|^{-1}$ and
is independent of the short seed arms. Their probabilities
cancel the normalizations up to fixed factors by
\cite[Lemma~A.4]{Surface}. In particular a right seed box has
radius of order $|\tau|^{-1}$ in $w$. Its arm ratio contributes
a factor of order $|\tau|^x$ in the mesh limit, canceling
$|dw/dy|^x=|\tau|^{-x}$. This proves \eqref{genus:upper}.

\par\medskip\noindent\textit{Routing the arms in both directions.}
For \eqref{genus:lower} use a box annulus inside the neck from a
large fixed radius to a small fixed multiple of $|\tau|^{-1}$.
The probability of $2m$ alternating arms with separated fenced
landings on both rims has mesh liminf at least
$c e^{-a(m)T}$. Leave collars of fixed aspect ratio to continue
to round rims with $m$ equally spaced open windows interleaved
with closed windows. At fixed $T$ the basic annulus and grid
are independent of the twist.

Reserve $p$ consecutive open windows at the left for its seeds
and the remaining $q$ for trees joining the right demands.
On the right use the complementary groups. When $q=0$ all
right windows lead to trees. Take the constant-angle routes
from the seeds toward the neck. Carry the tree routes through
a separate subarc across the strip, which is unrestricted for
the arriving clusters. Beyond the strip draw the trees on the
punctured surface of the required genus. Move their mouths by
a boundary isotopy and perturb the routes off the finitely many
exceptional points.

Read the two lists in the $w$ orientation. Disjoint arms match
them by a cyclic shift. At shift zero align each seed list
with the opposite tree mouths, using a reflected drawing when
the chart reversal requires it. Align the chosen first terminal
even for a single group occupying all windows. A shift of $k$
windows is then offset by changing $\theta$ by $-2\pi k/m$ in
$y=\tau w$. In the spare collars interpolate between the
prescribed angular lists by interpolating increasing lifts of
circle maps. The resulting disjoint corridors have room for
a whole interval of twists about each choice, of length bounded
below for the fixed words. This is the shift argument of
\cite[Lemma~6.5]{Hidden}.

\par\medskip\noindent\textit{Branches and fresh crossings.}
Thicken each tree to a disk. Replace any higher-valence vertex
by a trivalent tree inside its vertex disk in the same cyclic
order. Along each branch run an open connection down the middle
and closed paths on its two margins. At a trivalent junction
run an open circuit about the vertex and extend all three
open connections across it. In each of the three intervening
sectors connect the two consecutive closed margins outside the
open circuit, with disjoint buffers for opposite colors. Thus the
closed paths follow the boundary of the tree neighborhood.
At a seed require a short open arm crossing a surrounding open
circuit and extend the open route across the circuit. A closed
cap beyond the seed joins its two flanks with clearance from
the forbidden set of its block. At a closed landing shared by
two routes connect both branches to the extended crossing by
overlapping longitudinal and transverse crossings.

For each shift use the union over all admissible basic families
of that shift admitting the fences. Condition on the entire
basic annulus including the rims. The union is increasing in
the favorable fresh variables, meaning open sites in open
buffers and closed sites in closed buffers. Opposite colors
have disjoint buffers. At each landing use the extension of
\cite[\S3.4]{Disk} with \cite[Definitions~6--8, Theorem~10,
Proposition~11 and Lemma~12]{Nolin}. Take windows of length
$\eta$ in rim units separated by much more than $\sqrt\eta$.
A fresh longitudinal crossing starts one lattice step past
the rim inside the common span of the possible transverse
fences and runs beyond their far edge. Appending an edge back
to the rim forces intersection. A meeting only at the appended
vertex already gives adjacency in the required color. No old
rim variable is prescribed.

All remaining continuations use finitely many overlapping
rectangles with transverse joins in regular patches. Conditional
Harris association in the favorable variables and the
Russo--Seymour--Welsh bounds give a lower bound by the fenced
probability times a fixed positive constant times the product
of the short seed arm probabilities, uniformly on that shift's
interval. The $m$ unions cover the separated event. For fixed
$T$ pass to a mesh subsequence on which one shift retains at
least $1/m$ of the separated lower bound in liminf. Its whole
twist interval uses the same basic grid, with the right periods
and branch points rounded separately at each angle.

\par\medskip\noindent\textit{Isolation in the presence of winding.}
Extend the paths to new rims within the separate corridors,
before branching and caps, with spare length past those rims.
Trim to simple crosscuts from the last inner contact before
first outer arrival. Only the separate extensions reach the
new rims. Even if short fence links detour, the crosscuts are
disjoint. An intersection of two of the same color would give
a simple arc between their inner terminals cutting off a disk
at one intervening inner interval. Both intervals contain an
opposite-color terminal that must reach the outer rim, an
impossibility.

The open windows of each block are nonadjacent by
Lemma~\ref{genus:collar} and the word construction. Their
flanking closed crosscuts are therefore all distinct. Between
the two flanks of each such window is a rectangle irrespective
of winding. Attach these disjoint rectangles to the terminal
intervals of the block's tree disk and cap their free ends
separately at the seeds. This gives a disk containing all the
block's seeds, excluding every foreign seed and missing the
block's own forbidden set with room for cell rounding.

Fix one seed site in the block and any foreign seed site or
site whose cell meets that forbidden set. The actual closed-site
walk follows the same flanking crosscuts as the disk boundary.
Its remaining pieces through the landing corridors, caps, side
margins and junction sectors can each be deformed to the ideal
boundary piece in a contractible corridor avoiding the two sites.
At a shared landing use the transverse join for the turn of
the block under consideration. As in \cite[\S3.4]{Disk} the
walk and the boundary are homologous modulo two off the two
sites. Every path between them has odd intersection with the
boundary and hence meets the walk. This rules out an open
connection. Together with the open joins this proves exactness
and $M=M'=0$ on the mesh.

The seed arm factors cancel as in the upper bound. At every
angle in the selected interval the intrinsic limit at finite
penalties is independent of the subsequence. Send the penalties
to infinity there and use nonnegativity elsewhere. The uniform
positive length of the interval gives \eqref{genus:lower}.
\end{proof}
\section{Ranks and trace norms at a genus cutoff}\label{sec:capacity}

A fixed number of crossings can be divided between the two ends in
several ways. Pair each division with its complement. On the diagonal
we can route all the crossings. Below it the required number is
too large to contribute at the specified order. This
gives a rank bound at \emph{one} order and spin, even for two fixed
surfaces. Allowing the two genera to vary gives two more indices in
the triangular matrix.

We use one separating circle and no shared names. An ordinary test
requires the exact partition into private blocks of size at least
two, with the empty test allowed. Its genus is that of the component
carrying the circle.
Components away from the circle supply a scalar, possibly zero. With
the normalization of \cite[Proposition~4.1]{Surface}, write
\[
 zy=\tfrac14\ep^{-T+\ii\theta},\qquad
 C_{\rho,\ell,d}(X,Y)
 \quad\text{for the coefficient of}\quad
 \ep^{-\rho T+\ii\ell\theta}T^d .
\]
Extend these forms to finite real combinations of ordinary tests.
For an integer $g\ge0$ and a finite cutoff $L$, let $\mathcal Z_g(L)$
consist of the combinations $X$ such that
\begin{equation}\label{capacity:zeros}
 C_{\rho,\ell,d}(X,Z)=0
 \qquad(\Re\rho\le L,\ \ell\in\Z,\ d\in\Z_{\ge0})
\end{equation}
for every ordinary $Z$ of genus at most $g$. The partners may have
arbitrary admissible charts and arbitrarily many marks. The sewing
is symmetric, so the same space serves in either slot. Put
$C[\alpha]=C_{\alpha,0,0}$ for a real $\alpha$.

Recall from Section~\ref{sec:genus} that $p_h$ is the least number
of cyclic terminals on which a partition can require genus at least $h$ for
disjoint trees joining its blocks. Write
\[
 a(m)=\frac{(2m)^2-1}{12}.
\]
For even $m\ge4$ this numerical order and a positive spin-zero test
occur already in Gandolfi's planar construction with $m/2-1$ neutral
separators \cite[\S14.3, Lemma~14.2 and Corollary~14.3]{Gand}.
The question here is how much of the coefficient remains on
$\mathcal Z_g(L)$ when one or both ends must satisfy
\eqref{capacity:zeros}.

\subsection{Detection by ordinary partners}

We first complete the ordinary separation argument of
Section~\ref{sec:genus}. The disk test of
\cite[Theorem~1.3]{Disk} uses $4h$ terminals to detect genus $h$.
The two-torus test of \cite[Theorem~6.1]{Hidden} imposes the disk
cancellations at both ends. With the terminal minimum $p_h$ the
respective orders for the constructions here are $a(p_h)$ and
$a(2p_h)$.

\begin{proposition}\label{capacity:detect}
Fix $h\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $\alpha=a(p_h)$ there is an unmarked genus-$h$ partner
$Y$ such that for each finite $L\ge\alpha$ some genus-zero
$X\in\mathcal Z_{h-1}(L)$ has $C[\alpha](X,Y)>0$.
\item At $\alpha=a(2p_h)$ there are two fixed genus-$h$ surfaces
with fixed charts such that for each finite $L\ge\alpha$ some $X,Y$
on the respective surfaces both belong to $\mathcal Z_{h-1}(L)$
and have $C[\alpha](X,Y)>0$.
\end{enumerate}
In each case all coefficients on this pair vanish for
$\Re\rho<\alpha$ and also for $\Re\rho=\alpha$ with $d>0$.
The combinations can depend on $L$.
\end{proposition}

\begin{proof}
Use a minimizing word on the sphere facing the unmarked end in
(i), and a minimizing word on each of the two ends in (ii).
The coefficient argument works for any pair admitting the routing
of Section~\ref{sec:genus}. Let $p,q$ be the numbers
of terminals, counting zero on the unmarked end in (i), and put
$m=p+q$ and $\alpha=a(m)$. For the limiting weighted scalar $G$ the
estimates there give, for all sufficiently large $T$,
\begin{equation}\label{capacity:bounds}
 0\le G(T,\theta)\le C\ep^{-\alpha T},\qquad
 \int_0^{2\pi} G(T,\theta)\,\frac{\dd\theta}{2\pi}
          \ge c\ep^{-\alpha T}
\end{equation}
with $c>0$. The estimate on the left holds also for pairs for
which only the crossing upper bound is available. These estimates
apply after taking the mesh and chart limits and then sending the
penalties to infinity.

We use the coefficient extraction of \cite[\S3.5]{Disk} and
\cite[\S6.5]{Hidden}. Denote the coefficients of $G$ through $L$
by $c_{\rho,\ell,d}$. Fix an angular frequency $\ell$ with a
nonzero term in the expansion. Among its nonzero terms take the least
real order $b$ and, at that order, the greatest degree $d$. Multiply
the Fourier coefficient by $\ep^{bT}T^{-d}$. By the strict remainder,
the result is
\[
 \sum_{\Re\rho=b} c_{\rho,\ell,d}\ep^{-\ii(\Im\rho)T}+o(1).
\]
If $b<\alpha$ or if $b=\alpha$ and $d>0$, the upper bound forces
this expression to tend to zero. The mean square of the finite sum
on $[0,R]$ tends as $R\to\infty$ to $\sum_{\Re\rho=b}|c_{\rho,\ell,d}|^2$,
a contradiction. In particular if $\alpha>L$ the upper bound alone
excludes every term through $L$.

When $L\ge\alpha$, apply this conclusion at spin zero. The scaled
angular average equals a finite trigonometric polynomial in $T$
plus $o(1)$. Its mean gives
\[
 c_{\alpha,0,0}
 =\lim_{R\to\infty}\frac1R\int_{T_0}^{T_0+R}
    \ep^{\alpha T}\int_0^{2\pi}G(T,\theta)
                          \,\frac{\dd\theta}{2\pi}\,\dd T
 \ \ge c
\]
for sufficiently large fixed $T_0$. In particular the lower bound
selects the real exponent even if one allows complex exponents in
the expansion.

A word requiring genus $h$ gives zero limiting scalar against each
ordinary partner of genus below $h$, by the disjoint drawing
argument of Section~\ref{sec:genus}. All its coefficients against
these partners vanish by the same uniqueness argument. The
simultaneous realization there gives finite real combinations on
the specified surfaces agreeing with the limiting coefficients
through $L$, both against every ordinary partner and on the chosen
pair. In (i) the unmarked partner stays unchanged.
\end{proof}

Say that tests up to genus $g$ separate coefficients through $L$
if vanishing against those tests through $L$ implies vanishing
against all ordinary partners through $L$. Part (i) shows that
this requires $g\ge h$ whenever $a(p_h)\le L$. Indeed even the
column of $Y$ for $C[a(p_h)]$ lies outside the span of all columns
of smaller genus, as evaluation on $X$ shows. Part (ii) exhibits
failure of detection on both sides through the same cutoff.

For $b=1,2$ let $h_b(L)$ be the largest $h\ge1$ with
$a(bp_h)\le L$, taking zero for the empty set. Since $p_h=2h+O(\sqrt h)$,
\[
 a(bp_h)=\frac{4b^2}{3}h^2+O(h^{3/2}),\qquad
 h_b(L)=\left(\frac{\sqrt3}{2b}+o(1)\right)\sqrt L .
\]
Indeed $p_h$ is nondecreasing and the two successive orders at
$h_b(L)$ and $h_b(L)+1$ bracket $L$. Thus the necessary genus for
separation is at least $(\sqrt3/2-o(1))\sqrt L$, and simultaneous
invisibility to every lower genus occurs at genus as large as
$(\sqrt3/4-o(1))\sqrt L$. These are lower bounds for ordinary
tests. The thresholds for formal records in
Section~\ref{sec:packets} concern a different space.

\subsection{Multiplicity at a single order}

For integers $v\ge1$ and $j\ge0$, denote by $W_{v,j}$ the word
from the second family in Section~\ref{sec:genus}. It consists of $v$
crossing-pair groups with distinct labels between groups. In one
group the word $ABAB$ is replaced by
\[
 A B_1\cdots B_{j+1} A B_{j+1}\cdots B_1 .
\]
It has $4v+2j$ terminals and requires genus $v$. An end carrying
this word imposes the genus requirement on its \emph{partner}.
We will vary the number of terminals and then also the genus of the
end carrying the word.

\begin{theorem}\label{capacity:rank}
The following lower bounds hold for the rank of the indicated
coefficient on ordinary combinations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Fix $h\ge1$ and the two genus-$h$ surfaces and charts of
Proposition~\ref{capacity:detect}(ii). Put $m_k=8h+2k$ for integers $k\ge0$.
For every finite $L\ge a(m_k)$ the form $C[a(m_k)]$ has rank at
least $k+1$ on $\mathcal Z_{h-1}(L)$, even with the two slots
supported on their respective fixed surfaces.
\item Fix $g\ge0$ and allow the two surface genera to vary
independently above $g$. For any integer $n\ge 4(g+1)$ and finite
$L\ge a(2n)$ the rank of $C[a(2n)]$ on $\mathcal Z_g(L)$ in both
slots is at least
\begin{equation}\label{capacity:count}
 r_g(n)=
 \sum_{\substack{u,v\ge g+1\\2u+2v\le n}}
             (n-2u-2v+1)
 =\Omega_g(n^3).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), index both rows and columns by $0,\ldots,k$. Use the
word $W_{h,j}$ in row $j$ and $W_{h,k-i}$ in column $i$.
The geometry of Section~\ref{sec:genus} fixes the surfaces and
charts independently of the words. For entry $(j,i)$ the required
number of transmissions is
\[
 (4h+2j)+(4h+2(k-i))=m_k+2(j-i).
\]
If $j>i$, the crossing upper bound has exponent strictly greater
than $a(m_k)$. This kills the coefficient at $a(m_k)$ even when
the exponent of the upper bound exceeds $L$. If $j=i$, the
routings of the two words in the opposite handles give both
bounds in \eqref{capacity:bounds} at $a(m_k)$. The real coefficient
on the diagonal is therefore strictly positive. We need no
information about the entries above the diagonal.

Choose the ordinary representatives through $L$ simultaneously
for this whole list as in Section~\ref{sec:genus}. Each one lies
in $\mathcal Z_{h-1}(L)$, and the matrix on them is upper triangular
with positive diagonal. For instance, on two tori with $k=1$ the
transmission counts and the resulting pattern at order $a(10)=133/4$ are
\[
 \begin{pmatrix}10&8\\12&10\end{pmatrix}
 \qquad\text{and}\qquad
 \begin{pmatrix}c_0&*\\0&c_1\end{pmatrix},
 \qquad c_0,c_1>0 .
\]
Thus the two complementary divisions $4+6$ and $6+4$ already
yield two independent rows at the same order.

For (ii), index both lists by triples $(u,v,j)$ with
\[
 u,v\ge g+1,\qquad k=n-2u-2v\ge0,\qquad 0\le j\le k.
\]
Take a row of genus $u$ carrying $W_{v,j}$ and a column of genus
$v$ carrying $W_{u,k-j}$. Each end kills every partner of genus
at most $g$ in the limiting test. On the diagonal each word fits
the opposite genus and the two lengths add to
\[
 (4v+2j)+(4u+2(k-j))=2n .
\]
The two surfaces can be chosen by the separate left and right
constructions of Section~\ref{sec:genus}. Thus each diagonal
pair has the lower bound in \eqref{capacity:bounds}.

Against the column $(u',v',j')$ a row $(u,v,j)$ can contribute
only if
\[
             u\ge u',\qquad v\le v' .
\]
Indeed the column asks for genus $u'$ on the row surface and the
row asks for genus $v$ on the column surface. When $u=u'$ and
$v=v'$, the required count is $2n+2(j-j')$. The upper bound then
excludes $j>j'$ at the specified order. Sort both lists by
decreasing $u$, then increasing $v$, then increasing $j$. Every
entry below the diagonal vanishes by one of these three comparisons.
Simultaneous ordinary realization again preserves this matrix,
including its positive diagonal, and all the cancellations
through $L$. This gives \eqref{capacity:count} by counting the
choices of $j$. For $n$ sufficiently large depending on $g$, both
$u$ and $v$ can independently range from $\lceil n/16\rceil$ to
$\lfloor n/8\rfloor$, leaving $k\ge n/2$.
\end{proof}

\subsection{From finite cancellations to spin-zero states}

Work in the one-rim private summand $H^{(0)}$ of the Hilbert
realization of \cite[Theorem~2.1]{Hidden}. For $j\ge0$ put
\[
 D_j=\overline{\operatorname{span}}
           \{i(X):\operatorname{genus}(X)\le j\},\qquad
 A_j=\bigcap_{\operatorname{genus}(Y)\le j}\ker f(Y),
\]
where $X,Y$ range over ordinary diagrams with \emph{all} positive
offsets and all angles. Here and below Hilbert space spans are
complex. The spaces are closed and invariant under $S(t)$ and
$R(\theta)$ by the row and column shift identities. Form the
Hilbert quotients
\begin{equation}\label{capacity:quotients}
 K_h=\frac{D_h\cap A_{h-1}}{D_{h-1}\cap A_{h-1}}\quad(h\ge1),
 \qquad
 Q_g=\frac{A_g}{A_g\cap D_g}\quad(g\ge0).
\end{equation}
Both discard undetected states already in the lower-genus span.
The first also requires generation by surfaces of genus at most
$h$. For a quotient $F$ in \eqref{capacity:quotients}, let
$S_{F,0}(t)$ denote the induced shift restricted to the vectors
fixed by the induced rotations.

\begin{theorem}\label{capacity:trace}
For every $t>0$ the operators $S_{K_h,0}(t)$ and $S_{Q_g,0}(t)$
are trace class. For fixed $h\ge1$ the first satisfies the
separate bounds
\begin{align}
 \|S_{K_h,0}(t)\|_1
   &\ge \ep^{-a(2p_h)t},\label{capacity:mintrace}\\
 \|S_{K_h,0}(t)\|_1
   &\ge \sum_{k\ge0}(k+1)\ep^{-a(8h+2k)t}.
      \label{capacity:fixedtrace}
\end{align}
For fixed $g\ge0$,
\begin{equation}\label{capacity:vartrace}
 \|S_{Q_g,0}(t)\|_1
   \ge\sum_{n\ge4(g+1)}r_g(n)\ep^{-a(2n)t}.
\end{equation}
In particular the two trace norms are bounded below as
$t\downarrow0$ by positive constants times $t^{-1}$ and $t^{-2}$,
respectively, with the constants allowed to depend on $h$ and $g$.
\end{theorem}

For $g=0$, \cite[Theorem~7.1]{Hidden} gives an exponential lower
bound in $1/t$ on the full quotient $Q_0$ with all spins included.
Here we count spin-zero classes at prescribed orders. In
\eqref{capacity:mintrace} and \eqref{capacity:fixedtrace} the
orders may overlap, as they do at $h=1$, so we use the two bounds
separately.

\begin{proof}
To pass from the finite cancellations to every positive offset,
we project onto a single block and use all the log degrees there.
We follow
\cite[Theorem~2.1 and \S2.3]{Disk} and
\cite[Corollary~6.2 and \S\S6.5, 7.2]{Hidden}.

\paragraph{A full spectral block.}
For a real order $\alpha$ in the proof write
$P=\Pi_{(\alpha,0)}$ for the projection in $H^{(0)}$ onto the
whole generalized block of that order and spin zero. On its range
the shifts are $\ep^{-\alpha t}\exp(-tN)$ with $N$ nilpotent
and the rotations are trivial. We use the block description of
\cite[Theorem~2.1 and \S2.5]{Hidden}. A missing block would give
zero coefficients there.

Each $D_j$ is preserved by $P$. Indeed choose $s>0$ so that
$\ep^{-s\alpha}$ is distinct from $\ep^{-s\rho}$ for every other
exponent $\rho$. Only the finitely many other exponents with
$\Re\rho=\alpha$ could cause a collision, each at a discrete set
of times. For $B=S(s)$, the resolvent $(zI-B)^{-1}$ preserves
$D_j$ near infinity by the Neumann series. Its domain is connected
since the compact operator $B$ has countable spectrum. In fact
two points of the complement can be joined by two segments through
a point off all lines from either point through a spectral value.
For $w\in D_j$ the resolvent vector modulo $D_j$ therefore vanishes
throughout the resolvent set by analytic continuation. Integrating
around $\ep^{-s\alpha}$ proves invariance under its Riesz projection.
Averaging the rotations preserves $D_j$ as well and selects spin zero
in that spectral subspace. The product of these commuting projections
is $P$. This argument is the invariant-subspace argument used for
planar states in \cite[proof of Corollary~14.3]{Gand}.

\paragraph{All offsets on one block.}
In $i(X)$ and $f(Y)$ without specified offsets use $\log 2$ and
angle zero at each end. Then
\begin{equation}\label{capacity:pair}
 C_{\alpha,0,d}(X,Y)
       =\frac{(-1)^d}{d!} f(Y)N^dP i(X).
\end{equation}
Indeed the offsets account for the entire factor $1/4$ in $zy$,
and expansion of $\exp(-TN)$ gives the displayed powers. If
$X\in\mathcal Z_g(L)$ with $L\ge\alpha$, put $v_X=P i(X)$.
For every ordinary $Z$ of genus at most $g$, all
$f(Z)N^d v_X$ vanish. Increasing its offset by $s\ge0$ composes
the column on this block with $\ep^{-\alpha s}\exp(-sN)$, so
the vanishing persists. To decrease the offset to any $b>0$
below $\log 2$, apply the shift identity from $b$ to $\log 2$
and invert that finite matrix on the block. Its inverse is also
a scalar times a polynomial in $N$. Angles have no effect there.
Thus $v_X\in A_g$. Applying the same argument to shifts of the
ordinary rows, using commutation with $P$, gives
\[
 \lambda_Y=f(Y)P,\qquad
 \lambda_Y|_{D_g}=0
 \quad\text{for every }Y\in\mathcal Z_g(L).
\]
The passage to the closed span uses continuity of $\lambda_Y$.

\paragraph{Independence in the quotient.}
Since $P^2=P$,
\[
              \lambda_Y(v_X)=C[\alpha](X,Y).
\]
For Proposition~\ref{capacity:detect}(ii) take $\alpha=a(2p_h)$.
Then $v_X\in D_h\cap A_{h-1}$ and $\lambda_Y$ kills $D_{h-1}$.
Moreover all the positive degrees on this pair vanish, so
\[
 \lambda_Y S(t)v_X
    = C[\alpha](X,Y)\ep^{-\alpha t}>0\qquad(t\ge0).
\]
The class stays nonzero in $K_h$ at every time.

For Theorem~\ref{capacity:rank}(i), at $\alpha=a(m_k)$ the
$k+1$ projected rows lie in the same numerator $D_h\cap A_{h-1}$.
Any linear combination belonging to $D_{h-1}$ would give zero
against all the projected columns. The triangular matrix is
invertible over $\C$, so the classes are independent in $K_h$.
In part (ii) at $\alpha=a(2n)$ the identical argument puts
$r_g(n)$ independent classes in $Q_g$, since all projected rows
belong to $A_g$ and all projected columns kill $D_g$. In each
application one can take $L=\alpha$ afresh.

\paragraph{Counting the classes in trace norm.}
Write $F=M/M'$ for either quotient. Lift orthogonally to
$M\ominus M'$, apply $S(t)$, and project from $M$ to $F$.
This realizes the induced action because both spaces are
invariant. It preserves trace class for $t>0$ by the ideal
property, as does restriction to the closed rotation-fixed
space.

For a given order $\alpha$, take the span of the forward orbits
of the classes just obtained, including time zero. This is an
invariant finite-dimensional subspace of the rotation-fixed
space, being the image of an invariant subspace of the block.
On it the induced action is $\ep^{-\alpha t}$ times a unipotent
operator. Indeed a power of $S(t)-\ep^{-\alpha t}I$ vanishes
on the block and the same identity descends to the image.
The dimension is at least the number of independent classes at
$\alpha$.

At any fixed $t>0$, distinct real orders have distinct eigenvalues
$\ep^{-\alpha t}$. Hence any finite collection of these invariant
spaces has direct sum, by independence of generalized eigenspaces.
Compress $S_{F,0}(t)$ orthogonally to their sum. Invariance makes
the compression the restriction there. Its trace is the sum of
the dimensions times the respective positive eigenvalues, and
the absolute trace is bounded by $\|S_{F,0}(t)\|_1$. Using first
the minimal pair alone and then finite lists from each of the
two rank bounds gives \eqref{capacity:mintrace}--\eqref{capacity:vartrace}
by increasing the lists. This counts algebraic dimensions and
requires no semisimplicity or uniform bound on the norms of
the witnesses.

Finally let $M_t=\lfloor t^{-1/2}\rfloor$. For fixed $h$ the factors
$\ep^{-a(8h+2k)t}$ stay bounded below by a positive constant
for $0\le k\le M_t$ as $t\downarrow0$. The weights $k+1$ there
sum to order $M_t^2$. For fixed $g$ use
$M_t\le n\le 2M_t$ in \eqref{capacity:vartrace}. The exponential
factors are again bounded below and \eqref{capacity:count}
gives a sum at least a positive constant times $M_t^4$.
\end{proof}
\section{Sharp genus thresholds for records on a band}\label{sec:packets}

How many distinct open components must cross a gap for an observer
to distinguish a new genus? Here the observer sees the configuration
of a lattice band and can choose a separate linear combination of
connectivity records for each configuration. With this freedom the
answer is $p_h$ for a test at one end and $2p_h$ for tests at both
ends. The doubling comes from the way two private lists of marks
share the available components. We first compute the rank of the
pairing on these lists. We then obtain sharp decay rates for the
transition between two bands of critical triangular site percolation.

\subsection{Records, compatibility and the two projections}

Fix $h\ge1$ and set $g=h-1$. Recall from Section~\ref{sec:genus}
that $\gamma(\pi)$ is the minimum genus needed to draw disjoint
trees for the blocks of $\pi$ at a single rim and $p_h$ is the
smallest number of cyclic terminals admitting $\gamma(\pi)\ge h$.
We use $a(i)=((2i)^2-1)/12$.

For a finite cyclic set $E$ of ports, a record $R=(\pi,F,\delta)$
consists of a physical partition $\pi$ of $E$, a set $F$ of flagged
blocks of $\pi$, and a partition $\delta$ of $F$ into private
demands. A flag records that the block carries marks. One flag
may represent several marks already joined. Two flags must end
in the same component exactly when they belong to the same demand.
There are no shared names. We allow all such records, including
ones that might have zero probability conditional on the observed
band. Give the real vector space $V(E)$ on these records the
counting norm, with the records orthonormal.

Write $\mathsf B_E(R,R')$ for the zero-one verdict obtained by
identifying the two copies of $E$. Form the join $\pi\vee\pi'$
by taking the transitive closure of both relations. The partition
this induces on the two lists of flags together must be the
disjoint union of their demands. In particular a flag from one
side cannot meet a flag from the other. Extend $\mathsf B_E$
bilinearly. In this section put
\[
 \begin{aligned}
 D(E)&=\operatorname{span}\{(\pi,F,\delta):\gamma(\pi)\le g\},\\
 A(E)&=D(E)^{\perp_{\mathsf B_E}},\qquad N(E)=\ker\mathsf B_E,\\
 D^+(E)&=D(E)+N(E).
 \end{aligned}
\]
The genus restriction applies only to actual joins. Even on a
disk the demands on different physical components may prescribe
a crossing partition. We use the compatibility form to define
$A(E)$ and the counting inner product for all norm estimates and
orthogonal projections.

Let $b_n$ count all partitions on $n$ elements and $c_n(g)$ those
drawable in genus at most $g$ on a cyclic $n$-set. Both counts
include the empty partition for $n=0$.

\begin{proposition}[Rank on the annihilator]\label{packets:rank}
One has
\begin{equation}\label{packets:sum}
 \operatorname{rank}\bigl(\mathsf B_E|_{A(E)\times A(E)}\bigr)
 =\sum_{S\subseteq E}
  \bigl(b_{|S|}-c_{|S|}(g)\bigr)
  \bigl(b_{|E\setminus S|}-c_{|E\setminus S|}(g)\bigr).
\end{equation}
For $|E|<p_h$ one has $D(E)=V(E)$, and for $|E|<2p_h$ one has
$A(E)\subseteq D^+(E)$. The rank in \eqref{packets:sum} first
becomes positive at $2p_h$.
\end{proposition}

We use the records in the proof of \cite[Proposition~4.1]{Surface}
and \cite[\S2.1]{Disk}, with the cluster transfer rule of Jacobsen
and Saleur \cite[Appendix~A.1]{JS}. For conditioning on a whole
band in the plane see Gandolfi \cite[Lemma~5.4 and Theorem~5.5]{Gand}.
On the triangular lattice of mesh $\epsilon$, take two concentric
bands of respective log widths $w,w'>0$ with a gap of log width
$t>0$. We can start the first band at radius one. Use independent
site colors, open with probability $1/2$, assigning each site to
one region by its radius and keeping the edges between regions.
A frontier site has a neighbor in the adjacent region. For each
band configuration $W$, its ports $E(W)$ are the open components
of the induced band graph meeting both frontiers. Their contacts
order them cyclically as detailed below. The packet consists of
$W$ and a record on $E(W)$. The record describes joins through the
region already processed, including $W$.

For fixed bands $W,W'$ and gap configuration $\omega$, use the
open graph in the union of all three regions to partition
$E=E(W)$ and $E'=E(W')$ together. Keep every join, including those
between ports of the same band. Let $m$ count the blocks that meet
both lists. The update $U=U(W,\omega,W')$ takes a basis record
on $E$ to one on $E'$ or to zero. Join the physical partition on
$E$ to the full relation, rejecting mergers of different demands.
Before discarding components missing $E'$, check each disappearing
flag. Its demand must now lie entirely on that one component.
Failure gives zero. Remove completed demands and retain the induced
record on $E'$. These tests are final for the disappearing classes
since any path to the future must use a port of $W'$.

Give each packet space the band law times counting measure on the
records. Thus the squared norm of a density $f$ is
$\mathbb E_W\|f(W)\|_{V(E(W))}^2$. The transfer between the two
$L^2$ spaces is
\[
 (\mathcal U f)(W')=\mathbb E_W\bigl[
      (\mathbb E_\omega U(W,\omega,W')) f(W)\bigr].
\]
All three laws are independent. Projections $\Pi_A$ on the input
and $\Pi_{D^+}$ on the output act separately at each configuration.
Set
\begin{equation}\label{packets:operators}
 L_{p_h}=(I-\Pi_{D^+})\mathcal U,\qquad
 L_{2p_h}=(I-\Pi_{D^+})\mathcal U\Pi_A .
\end{equation}

\begin{theorem}[Transmission across a gap]\label{packets:threshold}
For sufficiently fine mesh in the given geometry, every
configuration satisfies
\begin{equation}\label{packets:deterministic}
 m<p_h\ \Longrightarrow\ U V(E)\subseteq D(E'),\qquad
 m<2p_h\ \Longrightarrow\ U A(E)\subseteq D^+(E').
\end{equation}
For $i=p_h,2p_h$ and all sufficiently large $t$,
\begin{equation}\label{packets:norm}
 c\,\ep^{-a(i)t}
 \ \le\ \liminf_{\epsilon\downarrow0}\|L_i\|_{\mathrm{op}}
 \ \le\ \limsup_{\epsilon\downarrow0}\|L_i\|_{\HS}
 \ \le\ C\,\ep^{-a(i)t}.
\end{equation}
The constants depend only on $h,w,w'$. The operator norm liminf
is positive for every fixed $t>0$. For $L_{p_h}$ the conclusions
also hold with $\Pi_D$ in place of $\Pi_{D^+}$.
\end{theorem}

For $g=0$ we have $p_1=4$. The first positive rank in
\eqref{packets:sum} is $\binom{8}{4}=70$, since exactly one
partition of four cyclic ports crosses. The two decay rates are
$21/4$ and $85/4$. These are also the orders of the ordinary
one-sided witness for a torus in \cite[Theorem~1.3]{Disk}
and the two-sided witness for $n=2$ in
\cite[Theorem~6.1]{Hidden}, respectively. For a related
use of alternating arms to detect scalar orders with planar
separator tests see \cite[\S14.3, Lemma~14.2 and Corollary~14.3]{Gand}.
Here the estimates concern the projected norms on all formal
records. They require no convergence of the packet spaces as the
mesh tends to zero.

\subsection{Splitting the compatibility form}

Compare the connectivity matrix for network reliability
in \cite[Theorem~41]{SimonReliability}. Here the two lists
carry demands as well as connectivity data. Distinct demands
must remain separate after the join.

We use the incidence factorization for a function of a join
\cite[Theorem~3.1 and Remark~3.1]{Join}, as in
\cite[\S4.1]{Disk}. For a planar closure matrix with parity see
\cite[Proposition~4.3]{Gand}. The additional step here assigns
the blocks with no flags to the two lists symmetrically.

Write $\mathcal P(E)$ for the partitions of $E$ in refinement
order, with discrete partition $0$. Identify a partition with
its set of blocks when selecting a subset of blocks. For
$\eta\le\lambda$ the M\"obius function is
\[
 \mu(\eta,\lambda)=
 \prod_{C\in\lambda}(-1)^{s_C-1}(s_C-1)!,
 \qquad s_C=\#\{B\in\eta:B\subseteq C\}.
\]
Indeed summing $\mu(\eta,\tau)$ over $\eta\le\tau\le\lambda$
sums the signs of all permutations of the constituent blocks
in each $C$, grouped by cycle partition. This gives zero unless
$\eta=\lambda$, when it gives one. The resulting triangular
matrix therefore inverts the incidence matrix on either side.

For $\eta\in\mathcal P(E)$ and $A\subseteq\eta$ define a linear
coordinate $x_{\eta,A}$ by its values on records. It vanishes
unless $\pi\le\eta$, the blocks of $\eta$ reached by $F$ are
exactly $A$, and no block of $\eta$ carries flags of two different
demands. In the remaining case the demands induce a partition
$d$ of $A$. Put
\[
 x_{\eta,A}(R)=\mu(0,d).
\]
All arrays of these coordinates occur. To obtain a unit entry
at $(\pi,F)$ take one distinct demand per flag. At $\eta=\pi$
only the specified entry is nonzero and it equals one. All
other entries use strictly coarser partitions. Starting with the
coarsest partition and subtracting entries already obtained gives
the assertion.

For $z^{\underline l}=\prod_{j=0}^{l-1}(z-j)$ with
$z^{\underline0}=1$, make the invertible triangular change
\[
 y_{\eta,U}=\sum_{A\subseteq U}
 \bigl(\tfrac12-|A|\bigr)^{\underline{|U|-|A|}} x_{\eta,A},
 \qquad U\subseteq\eta .
\]
We claim that
\begin{equation}\label{packets:pairing}
 \mathsf B_E(R,R')=
 \sum_{\eta\in\mathcal P(E)}\ \sum_{U\subseteq\eta}
       y_{\eta,U}(R)\,y_{\eta,\eta\setminus U}(R').
\end{equation}
To verify this, sum over candidate final partitions $\lambda$
coarser than both physical partitions and satisfying the required
equalities and separations of flags.
For each candidate use
\[
 \id_{\{\pi\vee\pi'=\lambda\}}
   =\sum_{\pi\vee\pi'\le\eta\le\lambda}\mu(\eta,\lambda).
\]
At fixed $\eta$ the two flag sets $A,A'$ on its blocks must be
disjoint and satisfy the requirements in the definition of $x$.
On the $j=|A|+|A'|$ flagged blocks the restriction of $\lambda$
must be exactly the disjoint union of $d$ and $d'$. Its M\"obius
weight on these blocks is $x_{\eta,A}(R)x_{\eta,A'}(R')$.

Now add the remaining $k-j$ blocks of $\eta$, where $k=|\eta|$,
one at a time in a fixed order. Given a partition of $r$ blocks
already inserted, a new singleton has weight factor one and an
insertion in a part of size $s$ has factor $-s$. The sum of
factors is $1-r$ independently of the partition. Each extension
is counted once, since removing the last block recovers its
predecessor. Thus the free blocks contribute
$(1-j)^{\underline{k-j}}$, also when $j=0$.
On expanding the right side of \eqref{packets:pairing}, each
free block can lie in $U$ or its complement. The resulting factor is
\[
 \sum_{l=0}^{k-j}\binom{k-j}{l}
 (\tfrac12-|A|)^{\underline l}
 (\tfrac12-|A'|)^{\underline{k-j-l}}
 = (1-j)^{\underline{k-j}}.
\]
This follows by multiplying the binomial series for the two
powers of $1+z$. It proves \eqref{packets:pairing}. Since $y$ is
onto and the pairing of arrays in that formula is nondegenerate,
$\ker y=N(E)$.

\subsection{The image of a genus bound}

Reindex $(\eta,U)$ by $S=\bigcup_{B\in U}B$, $T=E\setminus S$,
$\alpha=\eta|_S$ and $\beta=\eta|_T$. Let
$M_S=\R^{\mathcal P(S)}$ with the usual dot product. For
$q\in\mathcal P(T)$ write
\[
 \zeta_q(\beta)=\id_{\{q\le\beta\}},\qquad
 Z_T=\operatorname{span}\{\zeta_q:\gamma(q)\le g\}\subseteq M_T .
\]
The full family of zeta arrays is a basis by triangularity, so
$\dim Z_T=c_{|T|}(g)$. Every subset carries its induced cyclic order.

\begin{lemma}\label{packets:image}
The images of the two spaces are
\begin{equation}\label{packets:images}
 y(D(E))=\bigoplus_{S\subseteq E} M_S\otimes Z_T,\qquad
 y(A(E))=\bigoplus_{S\subseteq E} Z_S^\perp\otimes M_T .
\end{equation}
\end{lemma}

\begin{proof}
First prove the formula for $D(E)$ in $x$-coordinates. At fixed
$S,\alpha$, a contributing $\pi$ must split over $S,T$, with all
flags on $S$. Its dependence on $\beta$ is a scalar times
$\zeta_{\pi|_T}$. Restriction cannot increase genus, since one may
prune trees after deleting terminals. This gives containment.

Conversely fix $S$ and a partition $q$ of $T$ with $\gamma(q)\le g$.
Extend $q$ by isolated singletons on $S$, drawn in small disjoint
neighborhoods of their terminals. Flag just these singletons and
give them an arbitrary demand partition $d$ of $S$. The union of
the blocks reached by the flags contains $S$. At $S$ itself the
entries are
\[
  \id_{\{\alpha\le d\}}\mu(\alpha,d)\,\zeta_q(\beta).
\]
Indeed $\alpha$ may join only flags of the same demand, and the
remaining demand sizes count its blocks within each part of $d$.
The matrix on $\alpha,d$ is triangular with unit diagonal.
Proceed in descending order of $|S|$. Entries on strict supersets
can already be subtracted by the containment just proved and the
induction hypothesis. Varying $d$ and $q$ then gives the whole
summand at $S$.

For the passage from $x$ to $y$, fix the new $S,\alpha$.
Each term of the change of coordinates moves some blocks of
$\alpha$ to the old unflagged side. Write $H$ for their union and
$\nu$ for their fixed partition. An old zeta array on $T\cup H$
is evaluated at $\beta\sqcup\nu$. This gives zero if a required
join crosses between $T$ and $H$ or fails inside $H$. Otherwise
it gives the zeta array for the restriction to $T$. Again genus
cannot increase. The scalar in the change of coordinates is
independent of $\beta$, so the indicated direct sum is invariant.
Invertibility in finite dimension gives equality.

Finally \eqref{packets:pairing} pairs the summand at $S$ only
with that at $T$, exchanging the two tensor factors and using
their dot products. Orthogonality to $M_T\otimes Z_S$ on the
opposite side gives the second formula.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{packets:rank}]
By Lemma~\ref{packets:image}, between the $S$ and $T$ summands
of $y(A(E))$ the pairing uses
only $Z_S^\perp\otimes Z_T^\perp$ and its transpose, and is
nondegenerate there. Summing their dimensions over the input
subsets gives \eqref{packets:sum}. A nonzero summand requires
at least $p_h$ ports on each side, and two sets of that size
suffice. When the rank vanishes, $A(E)$ is contained in
$A(E)^{\perp_{\mathsf B_E}}=D(E)+N(E)$ by duality modulo the
radical. Below $p_h$ all physical partitions already satisfy the
genus bound.
\end{proof}

\subsection{Factoring a realized update}

We prove \eqref{packets:deterministic}. The relevant list in the
middle of the factorization has one port per block meeting both
ends. Several ports on one band may represent the same such block
because of joins elsewhere in the three regions.

\paragraph{Cyclic orders.}
Take rims along the edges of the hexagonal cells of the triangular
lattice. For a radial cut, the cells with centers at distance at
most the cut radius form a polygonal disk at fine mesh. Indeed a
step in a nearest inward lattice direction decreases distance
until the center lies within a bounded number of mesh lengths of
the origin. The cells in this central patch are joined within the
cut for fine mesh. From an exterior center, steps outwards connect
to the common far exterior. Both sides are thus connected. Three
cells meet at each vertex, so the separating edges form disjoint
simple polygons, and connectedness on both sides leaves one polygon.

Choose a contact on the initial rim of $W$ for each of its ports,
and one on the final rim of $W'$ for each of its ports. Use short
stubs to midpoints of frontier edges. Within a band the distinct
components contain disjoint paths between any such choices at the
two rims. Simple traversing arcs in an annulus have the same
cyclic order at both rims up to orientation, as one sees by
cutting along one of them. This also proves independence of
the order from the choice among repeated contacts, by fixing
contacts on the other rim. The full relation on $E\sqcup E'$
has an annular drawing. In each open component take a tree
connecting the chosen contacts and omit components with no port.
The stubs let the trees meet the rims only at their terminals.

\paragraph{Preserving the two spaces.}
For any such annular relation let $U^{\rm rev}$ denote its update
in the reverse direction. One has
\begin{equation}\label{packets:reverse}
 \mathsf B_{E'}(Ux,y)=\mathsf B_E(x,U^{\rm rev}y).
\end{equation}
On basis records both sides test the same join of the two records
and the relation. A merger of distinct demands is irreversible,
and a class lost before reaching the other record cannot acquire
further connections there. Thus early rejection agrees with the
final verdict in either direction.

Glue the annular drawing to a genus at most $g$ drawing of the
input partition along the common rim. The remaining rim bounds
a surface of the same genus. Taking spanning trees in joined
components and pruning unused branches draws the output partition
there whenever the update succeeds. The same argument works in
reverse. Hence $U$ preserves $D$ from one list to the next, and
\eqref{packets:reverse} gives preservation of $A$ and $N$ as well.

\paragraph{The intermediate list.}
Let $P$ have one element for each of the $m$ blocks meeting both
lists, in the cyclic order of disjoint traversals. Form a relation
from $E$ to $P$ by keeping one opposite contact per such block
and deleting all other opposite contacts, including opposite-only
blocks. Keep all joins on $E$. Form a second relation from $P$ to
$E'$ by the reverse prescription, retaining all of $E'$.
Both relations have annular drawings by pruning the original one.
The representatives used on opposite rims agree in cyclic order
up to reversal, which preserves genus.

The update is the composition of the two updates. Indeed their
joined relation on the original ports is the full relation, and
a class lost during the first update has no access to the second.
The first update may already join distinct elements of $P$ through
the input partition. The second carries precisely these joins
to their entire sets of output contacts. This description includes
$m=0$, when the intermediate space has the one empty record.
Each half preserves $D,A,N$ by the preceding argument. For $m<p_h$
the whole intermediate space equals $D(P)$. For $m<2p_h$ its
annihilator $A(P)$ lies in $D^+(P)$ by
Proposition~\ref{packets:rank}. This proves both implications.
Keeping the radical in the second one allows for records that
vanish against every closure.

\subsection{Averaging over the gap}

Write $r(E)=\dim V(E)$ and $p=|E|$. For a single band of fixed
positive log width,
\begin{equation}\label{packets:tail}
 r(E)\le b_p^2 2^p,\qquad
 \mathbb P(|E|\ge n)\le C_w\ep^{-c_w n^2}.
\end{equation}
The first bound counts physical partitions, flag sets and demand
partitions. The second is the band estimate of
\cite[\S4.1, proof of Proposition~4.1]{Surface}, following
Aizenman \cite[\S3]{Aiz} and Gandolfi \cite[Lemma~5.4]{Gand}.
It applies to the induced graph with the two frontiers above,
uniformly for fine mesh at the band scale. In particular
$\mathbb E[(1+p)^b r(E)]$ stays bounded for each fixed $b$,
since $\log b_p=O(p\log(p+1))$. The same estimates apply to
the second band with width $w'$.

For fixed $W,W'$ let $P'$ denote the output projection
$I-\Pi_{D^+}$ and $P$ the input projection, either $I$ or $\Pi_A$
in \eqref{packets:operators}. By \eqref{packets:deterministic}
the projected block is
\[
 P'\,\mathbb E_\omega[\,\id_{\{m\ge i\}} U\,]\,P .
\]
Every configuration with $m\ge i$ has at least $i$ distinct
open crossing components in the gap alone. Indeed each through
block supplies a crossing there and a gap join of two of them
would identify the blocks. Choose simple open crosscuts. In
each sector between consecutive crosscuts, triangular-site
duality gives a closed crossing, since an open connection
between the two sides would join distinct components. With
both rims trimmed by a fixed log margin this forces $2i$
alternating arms in an annulus of ratio comparable to $\ep^t$.
Here and below the restriction of paths to a shorter annulus
uses the last inner exit before the first outer hit, so the
disjoint crossings keep their cyclic order.

Let $q_i(\epsilon,t)$ be the probability of these alternating
arms in the trimmed annulus. For large $t$,
\begin{equation}\label{packets:arms}
 \limsup_{\epsilon\downarrow0} q_i(\epsilon,t)
 \le C_i\ep^{-a(i)t}.
\end{equation}
We also use the matching liminf lower bound for an annulus of
ratio comparable to $\ep^t$ with fixed changes of the radii.
These are the fixed-ratio comparisons of \cite[\S3.3]{Disk}.
For clarity, Smirnov and Werner
\cite[\S4, (9), Remark~6 and (16)]{SW} give comparison for
circles at fixed ratio $R$ to a quantity
$b(R)=R^{-a(i)+o(1)}$ as $R$ grows. The separation, extension
and quasi-multiplicativity estimates of Nolin
\cite[Theorem~10 and Propositions~11 and 16]{Nolin} transfer the
comparison to box annuli with bounded changes of radius.
Taking the mesh limit first at radii in ratio $1:R:RR'$ gives
$b(RR')\asymp b(R)b(R')$ with constants uniform for large $R,R'$.
Iteration to $R^k$ and taking $k$th roots gives
$b(R)\asymp R^{-a(i)}$.

The independent gap law makes $q_i(\epsilon,t)$ a bound for
each entry of the truncated expectation \emph{before} the two
projections, since each entry of $U$ is zero or one.
The projections contract Hilbert--Schmidt norm. Integrating
the squared block norms against the independent band laws gives
\[
 \|L_i\|_{\HS}^2
 \le q_i(\epsilon,t)^2\,\mathbb E_W r(E)\,\mathbb E_{W'} r(E').
\]
Equations \eqref{packets:tail} and \eqref{packets:arms} prove
the upper estimate. For $i=p_h$ the same argument allows
$P'=I-\Pi_D$. The vanishing below the transmission threshold
holds configuration by configuration. The small factor above
that threshold comes from averaging over the gap.

\subsection{Tests with a positive contribution at full transmission}

To prove sharpness we choose signed records on exactly $i$ ports.
Their verdict will depend only on whether all $i$ blocks transmit
separately. This removes the need to select a preferred cyclic
shift or to estimate cancellations when a band has extra ports.

\paragraph{A dual array on $p_h$ ports.}
Put $p=p_h$ for the rest of the proof. Fix a partition $\pi_*$
on $p$ cyclic ports with $\gamma(\pi_*)\ge h$. On a cyclic
$p$-set $F$ define $d_F\in M_F$ by
\[
 \langle d_F,\zeta_q\rangle=
 \begin{cases}
 1 & \text{if $q$ is a rotation or reflection of $\pi_*$},\\
 0 & \text{otherwise}.
 \end{cases}
\]
The zeta basis makes this unambiguous. The array is nonzero,
invariant under the dihedral group and belongs to $Z_F^\perp$.
We transport it to every cyclic $p$-set using either orientation.

For $i=p$ take as input $u_i$ the unflagged physical partition
$\pi_*$, averaged over rotations and reflections. As final test
take $v_i$ with $y$-array supported on $S=F$, equal there to
$d_F$ times the unit array on the empty complement. Such lifts
exist by surjectivity of $y$, and averaging a lift over the
dihedral group preserves its array by equivariance. By
\eqref{packets:images} this test lies in $A(F)$. The coordinate
of the unflagged input at $S=\varnothing$ is the orbit average
of $\zeta_{\pi_*}$. Thus \eqref{packets:pairing} gives
$\mathsf B_F(u_i,v_i)=1$.

For $i=2p$ use the same vector $u_i=v_i$ at both ends of a
cyclic $i$-set $F$. Take a dihedrally invariant lift of
\[
  (y(v_i))_{S}=
   \begin{cases}
    d_S\otimes d_{F\setminus S} & |S|=p,\\
    0 & \text{otherwise}.
   \end{cases}
\]
This vector belongs to $A(F)$. The pairing with the complementary
subsets gives
\[
 \mathsf B_F(u_i,v_i)=\binom{2p}{p}\|d\|_2^4>0 ,
\]
where $\|d\|_2$ is the common array norm on $p$ ports.
For instance, when $h=1$ and $\pi_*=13|24$, the four nonzero
entries of $d$ are $+1$ on $13|24$ and on the discrete partition,
and $-1$ on $13|2|4$ and $1|3|24$. Summing over coarsenings of
any $q$ gives exactly the required dual values. On eight ports
the resulting self-pairing is $70\cdot16$.

For either choice let $\kappa_i$ be the positive pairing just
computed. For an annular relation between two lists of size $i$,
\begin{equation}\label{packets:verdict}
 \mathsf B_{F'}(Uu_i,v_i)=\kappa_i\,\id_{\{m=i\}} .
\end{equation}
Indeed $v_i$ kills $D^+(F')$ and in the second case $u_i$ lies
in $A(F)$. This proves vanishing for $m<i$ by
\eqref{packets:deterministic}, whose proof applied to any annular
drawing. For $m=i$ every block has one port at each end, so the
relation is a cyclic bijection up to reversal. Dihedral invariance
then gives \eqref{packets:verdict}.

\paragraph{Extra ports.}
For $F\subseteq E$ let $\iota_F^E$ extend a record by unflagged
singleton blocks on $E\setminus F$. It takes $A(F)$ into $A(E)$.
Indeed, in a pairing with a test in $D(E)$ one can first restrict
the test to $F$. A class missing $F$ must pass the loss check
before deletion, giving zero on failure. The remaining physical
partition is a restriction of the original one and hence has
genus at most $g$. This gives zero against $A(F)$.

Use the input and final test
\[
 f(W)=\sum_{\substack{F\subseteq E\\ |F|=i}}\iota_F^E u_i,
 \qquad
 v(W')=\sum_{\substack{F'\subseteq E'\\ |F'|=i}}\iota_{F'}^{E'} v_i .
\]
At the output apply the functional
$\ell_{W'}(z)=\mathsf B_{E'}(z,v(W'))$. It annihilates $D^+(E')$,
and $f(W)\in A(E)$ when $i=2p$. Thus both projections in the
applicable operator leave the scalar test unchanged.
Each fixed lift has bounded sum of absolute coefficients,
depending only on $h$. Since a basis verdict is zero or one,
\[
 \|f(W)\|\le C_h(1+|E|)^i,\qquad
 \|\ell_{W'}\|_*\le C_h(1+|E'|)^i\sqrt{r(E')}.
\]
For the second estimate, bound the functional on each output
basis record by the coefficient sum of $v(W')$ and then take the
Euclidean norm. Both bounds are uniformly square integrable by
\eqref{packets:tail}. In particular
$\ell(z)=\mathbb E_{W'}\ell_{W'}(z(W'))$ has bounded dual norm.

For a fixed realization and a fixed subset pair $F,F'$, first
form the full relation and then restrict it to $F\sqcup F'$.
This retains joins through omitted contacts. The unflagged
singletons on those contacts impose no constraints, so the
corresponding summand in $\ell_{W'}(Uf(W))$ is exactly the
verdict for the restricted relation. Pruning gives an annular
drawing and \eqref{packets:verdict} makes every summand
nonnegative. If at least $i$ distinct components cross the
whole union of the three regions, choose one port at each end
of each of $i$ such components. These subsets transmit
bijectively and contribute $\kappa_i$. Consequently
\[
 C\,\|L_i\|_{\mathrm{op}}\ \ge\ \ell(L_i f)
 \ \ge\ \kappa_i\,\mathbb P\bigl(
   \text{at least $i$ distinct components cross the union}\bigr).
\]

Take $2i$ alternating arms on a fixed-factor enlargement at
both rims of the union. The open arms cross all three regions.
The closed arms separate them throughout the union, with room
beyond its rims, so the open crossings belong to distinct
components there. Equivalently one can restrict the disjoint
arms by last exits and first hits, keeping their alternating order.
The enlarged ratio is a fixed multiple of $\ep^{w+t+w'}$.
The lower comparison following \eqref{packets:arms} therefore
gives the lower bound in \eqref{packets:norm}. At any fixed
$t>0$ disjoint corridors for the alternating colors give a
positive mesh liminf by the Russo--Seymour--Welsh bounds.
The functional also kills $D(E')$ in the one-sided case. This
completes the proof of Theorem~\ref{packets:threshold}.

\subsection{What the thresholds control}

Suppose the packet input norm and the dual norm of the output
functional stay bounded uniformly in mesh and large $t$, and
one replaces the
output by its projection onto formal genus at most $g$ records,
allowing the radical for the two-sided test. After averaging and
taking the mesh limit, the discarded scalar contribution is
$O(\ep^{-a(i)t})$ whenever the limit exists, with the same bound
in absolute limsup. Here $i=p_h$ for unrestricted input and
$i=2p_h$ for input in $A(E(W))$ at each band configuration.
Suppose the scalar difference has a finite expansion in
$\ep^{-\rho t+\ii\ell\theta}t^j$ through $\Re\rho\le L$ with
remainder $O(\ep^{-(L+\eta)t})$ for some $\eta>0$, uniformly in
any twist $\theta$. If $a(i)>L$, all its coefficients through
$L$ vanish. Take each Fourier coefficient in $\theta$ first,
assuming the same uniform bound on endpoint norms. At
the least surviving real order, division by its exponential and
highest polynomial power would leave a finite sum of distinct
oscillations tending to zero. Averaging against each conjugate
frequency forces all their coefficients to vanish.

An ordinary surface supplies a particular distribution of records
after averaging over its interior. Annihilating the coefficients
of every ordinary surface of genus at most $g$ gives no
configurationwise membership in $A(E(W))$ by this argument.
To obtain the same upper thresholds for the ordinary signed span
one would still have to realize sufficiently many weighted tests
at the given cutoff, or prove directly that ordinary surfaces of
the prescribed genus separate the remaining coefficient space.
\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}